\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[width=160mm,height=240mm,centering]{geometry}
\usepackage{enumitem}
\usepackage{booktabs,array}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,90,220}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,filecolor=linkblue]{hyperref}
\newcommand{\repo}{https://github.com/alonamit1729/planar-distance-sets}
\newcommand{\reporef}{main}
\newcommand{\gfile}[2]{\href{\repo/blob/\reporef/#1}{\texttt{#2}}}
\newcommand{\gdir}[2]{\href{\repo/tree/\reporef/#1}{\texttt{#2}}}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}

\newcommand{\ncE}{\operatorname{\mathsf{Ex}}}
\newcommand{\cO}{\mathcal O}

\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}

\newcommand{\cJ}{\mathcal J}

\newcommand{\cL}{\mathcal L}
\newcommand{\cN}{\mathcal N}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cR}{\mathcal R}

\newcommand{\cW}{\mathcal W}

\newcommand{\fM}{\mathfrak M}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\fc}{\mathfrak c}
\newcommand{\fd}{\mathfrak d}
\newcommand{\fe}{\mathfrak e}
\newcommand{\ff}{\mathfrak f}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fn}{\mathfrak n}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fP}{\mathfrak P}

\newcommand{\fJ}{\mathfrak J}

\newcommand{\fT}{\mathfrak T}

\newcommand{\tP}{\tau\mathfrak P}
\newcommand{\ha}{\widehat{\mathfrak a}}
\newcommand{\hn}{\widehat{\mathfrak n}_0}
\newcommand{\hnM}{\widehat{\mathfrak n}_{0,M}}

\newcommand{\bN}{\mathbf N}
\newcommand{\bQ}{\boldsymbol{\mathcal Q}}
\newcommand{\eps}{\varepsilon}

\newcommand{\sK}{\mathsf K}
\newcommand{\sB}{\mathsf B}
\newcommand{\sn}{\mathsf n}
\newcommand{\sa}{\mathsf a}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Leb}{\mathrm{Leb}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\covol}{\operatorname{covol}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\pos}{\operatorname{pos}}
\newcommand{\Ram}{\mathrm{Ram}}

\newcommand{\disc}{\operatorname{disc}}
\newcommand{\ctri}{c_{\triangle}}
\newcommand{\csq}{c_{\square}}
\newcommand{\conj}[1]{\overline{#1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\KR}{K_{\R}}
\newcommand{\FR}{F_{\R}}

\title{Arithmetic rigidity of planar sets\\ with few distinct distances}
\author{Alon Amit}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Conditionally on a recent unrefereed manuscript of Goel, which builds on one of Price
(or on one explicit hypothesis read from Price's manuscript alone), we prove the
conjecture of Erd\H{o}s and Fishburn for all sufficiently large $k$: every planar set with
exactly $k$ distinct distances and the largest possible number of points is similar to a
subset of the triangular lattice. In detail: a planar $n$-point set $P$ has at least
$c\,n/\sqrt{\log n}$ distinct distances according to a recent manuscript of Price, and by
a paper of Goel that builds on it every set with $D(P)\le C\,n/\sqrt{\log n}$ lies, up to
$\varepsilon n$ points, in a bounded box of algebraic integers of a number field $K$ from
a finite list. We determine the sharp constants attached to these fields.
Unconditionally: for every number field $K\subset\mathbb{C}$ that is stable under
complex conjugation and not real, every subset $S$ of positive density of a box of $K$
has $D(S)\ge(1-o(1))\,\kappa_K\,|S|/\sqrt{\log|S|}$, with an explicit constant
$\kappa_K$ that is attained. Together with the gap theorem of a companion paper,
$\kappa_K=c_\triangle=0.70449\ldots$ for $\mathbb{Q}(\sqrt{-3})$,
$\kappa_K=c_\square=0.97303\ldots$ for $\mathbb{Q}(i)$, and $\kappa_K\ge1.066$ for every
other field, this gives, conditionally on Goel's structure theorem: every sufficiently
large planar set with $D(P)\le c\,n/\sqrt{\log n}$, $c<c_\square$, is similar to a subset
of the triangular lattice, and no constant larger than $c_\square$ has this property; the
minimum number of distinct distances of $n$ points is
$(c_\triangle+o(1))\,n/\sqrt{\log n}$; and the statement on extremal sets above holds for
all large $k$. Conditionally on one explicit hypothesis read from the proofs in Price's
manuscript alone we obtain the same rigidity for $c<0.9\,c_\square=0.87573\ldots$\,, and
the same statement on extremal sets. The thresholds are ineffective. The conditional
results rest on unrefereed manuscripts. The proofs were produced by an AI model, Claude
Fable 5.2, and have been checked only by AI models; see the section AI Provenance.
\end{abstract}

\tableofcontents

\section{Introduction}\label{qr:sec:intro}

\subsection{The problem}\label{qr:sub:problem}

Identify the Euclidean plane with $\C$. For a finite set $P\subset\C$ with $n=|P|\ge2$
points let
\[
   D(P)=\#\{|x-y|:\ x,y\in P,\ x\ne y\}
\]
be the number of distinct distances that it determines. Erd\H{o}s \cite{erdos46}
observed in 1946 that a square piece of the integer lattice has
$D\le C\,n/\sqrt{\log n}$, because its squared distances are sums of two squares, and
asked whether every planar set has $D(P)\ge c\,n/\sqrt{\log n}$. Guth and Katz
\cite{guth-katz} proved $D(P)\ge c\,n/\log n$.

The inverse problem asks which sets have few distances. In its sharpest form it is due
to Erd\H{o}s and Fishburn \cite{erdos-fishburn}. For $k\ge1$ let
\[
   g_=(k)=\max\{|P|:\ P\subset\C\ \text{finite},\ D(P)=k\},\qquad
   g_\le(k)=\max\{|P|:\ P\subset\C\ \text{finite},\ D(P)\le k\},
\]
so that $g_\le(k)=\max_{j\le k}g_=(j)$. The function of Erd\H{o}s and Fishburn is
$g_=$, with exactly $k$ distances; $g_\le$ is the more convenient function, and where a
bare $g(k)$ occurs below it means $g_\le(k)$. Let $\omega=e^{2\pi i/3}$ and call $\Z[\omega]$ the
\emph{triangular lattice}. A \emph{similarity} is a map $z\mapsto az+b$ or
$z\mapsto a\bar z+b$ with $a\ne0$; the first kind is \emph{direct}. Erd\H{o}s and
Fishburn conjectured that for every $k\ge3$ some set with exactly $k$ distances and
$g_=(k)$ points is similar to a subset of the triangular lattice, and that for every
$k\ge7$ every such set is \cite[Conjecture~1]{erdos-fishburn}. Since $\Z[\omega]$ is
stable under complex conjugation, a set is similar to a subset of the triangular lattice
if and only if it is directly similar to one, so it does not matter here whether
reflections are allowed. See also \cite{balaji}, \cite{bao-yu}. The values
$g_=(1),\dots,g_=(7)=3,5,7,9,12,13,16$ are known (\cite{shinohara}, \cite{wei} for
$k=5,6$, \cite{amit-g7} for $k=7$), and for $k=2,3,4,6$ regular polygons are among the
extremal sets, so the restriction to large $k$ is necessary. For $k=7$ both extremal sets
are pieces of the triangular lattice \cite{amit-g7}, so the conjecture holds for $k=7$.

Define two constants
\begin{equation}\label{qr:eq:twoconstants}
  \ctri=\frac{2\sqrt3}{\pi}\,C_3=0.70449\ldots,\qquad
  \csq=\frac4\pi\,b=0.97303\ldots,
\end{equation}
where $C_3=0.638909\ldots$ is the constant in Bernays's theorem \cite{bernays} that the number
of integers up to $x$ of the form $u^2+uv+v^2$ is $(C_3+o(1))\,x/\sqrt{\log x}$, and
$b=2^{-1/2}\prod_{p\equiv3\,(4)}(1-p^{-2})^{-1/2}=0.764223\ldots$ is the
Landau--Ramanujan constant. They are the constants of the triangular and the square
lattice: if $P$ is the set of the $n$ points of the triangular lattice in a disc, then
$P$ determines $D(P)\sim\ctri\,n/\sqrt{\log n}$ distinct distances as $n\to\infty$, and the
same holds for $\Z[i]$ with $\csq$. Rigorous enclosures are
\begin{equation}\label{qr:eq:enclosures}
  0.70449843<\ctri<0.70449847,\qquad 0.97303977<\csq<0.97303983,
\end{equation}
so that $0.9\,\csq=0.87573\ldots$ and $\ctri/\csq=0.72401\ldots$\,; they are certified
in integer arithmetic by the script \gfile{arithmetic-rigidity/v3/anc/constants.py}{anc/constants.py}, which is the certificate
proposed in the referee report \cite{chatgpt-report} (Section~\ref{qr:sec:provenance}).
Thresholds below are stated in terms of $\ctri$ and $\csq$; decimals are given for
information only, rounded in the direction that keeps the statement true. Both
asymptotics, and the conjecture that
$\ctri\,n/\sqrt{\log n}$ is the asymptotic minimum of $D$ over all planar $n$-point
sets, are in Balaji et al.\ \cite[Section~4.3 and Conjecture~4.1]{balaji}; the constants
are $4/\pi$ times the ``Erd\H{o}s numbers'' of the two lattices computed by Moree and
Osburn \cite{moree-osburn}, who also proved that the hexagonal lattice has the smallest
such number among planar lattices. Erd\H{o}s and Fishburn \cite{erdos-fishburn} write
that their evidence ``suggests that'' the triangular lattice determines asymptotically
fewer distances than the square lattice, that is, $\ctri<\csq$, and observe from a table
of hexagonal and square arrays that for about equal $n$ the triangular lattice determines
about $26\%$ fewer distances; for the best dense subsets of the two lattices the
asymptotic proportion is $1-\ctri/\csq=27.6\%$ (Theorem~\ref{qr:thm:introB}).

\subsection{Two recent manuscripts}\label{qr:sub:manuscripts}

On 18 December 2026 two manuscripts were posted that change the problem. Neither is
refereed, and nothing in the present paper verifies them.

\emph{Price} \cite{Price} claims a proof of Erd\H{o}s's conjecture:
$D(P)\ge c\,n/\sqrt{\log n}$ for an unspecified constant $c>0$. The proof is by
contradiction and runs through arithmetic. Assuming $D(P)\sqrt{\log n}/n\to0$, it first
places $P$ in a number field of slowly growing degree, then places a positive proportion
of $P$ in a \emph{box}, a bounded region of an ideal lattice of a number field
(Definition~\ref{qr:def:box}), and then improves the box step by step until a sieve
bound contradicts the assumption.

\emph{Goel} \cite{Goel} runs the same machine with the density of distances held
constant. His Theorem~6.1 (quoted in full as Hypothesis~\ref{qr:hyp:G}) says: for every
$C\ge1$ there is a finite set $\mathcal K_C$ of non-real number fields, stable under
complex conjugation, such that for every $\varepsilon>0$ and every sufficiently large
$P$ with $D(P)\le C\,n/\sqrt{\log 2n}$, after a similarity all but $\varepsilon n$ points
of $P$ are algebraic integers of one field $K\in\mathcal K_C$, with all conjugates
bounded by $M_\varepsilon n^{1/[K:\Q]}$. He also proves that every point of $P$ lies in
$K$, that $P$ has a line with at least $c\sqrt n$ points and is covered by $O(\sqrt n)$
lines, and a converse: every such box of algebraic integers has $O(n/\sqrt{\log n})$
distances, so that for instance a bounded window of $\Z[\zeta_5]$ is near-optimal
although it is far from every lattice \cite[Theorems~4.10, 5.2, 7.1 and
Example~7.5]{Goel}. His results are stated up to constants; no field is singled out,
and his Example~7.5 shows that at the level of orders of magnitude none can be.

These structure theorems are due to Price and to Goel. Our Theorem~\ref{qr:thm:B2}
below, a weaker structure statement that we extracted from Price's manuscript
independently, overlaps with Goel's Theorem~6.1 and is superseded by it; we keep it
because it rests on Price's manuscript alone, and we make no claim of priority for it.

The main consequence of this paper therefore does not depend on Goel's manuscript.
If Hypothesis~\ref{qr:hyp:P} holds, that is, if three assertions of Price hold with the
constants that we read from his proofs, then the conjecture of Erd\H{o}s and Fishburn
holds for all sufficiently large $k$ even if Goel's Theorem~6.1 is not confirmed, with
weaker constants: rigidity holds for $c<0.9\,\csq$ instead of $c<\csq$
(Theorem~\ref{qr:thm:introC}), and Corollary~\ref{qr:cor:introE} holds for proportions
$\vartheta>\ctri/(0.9\,\csq)=0.80446\ldots$ instead of $\vartheta>\ctri/\csq=0.72401\ldots$\,.

\subsection{Results}\label{qr:sub:results}

The contribution of this paper is the constants. Each field $K$ has a sharp constant
$\kappa_K$, the numbers $\kappa_K$ have a gap above their two smallest values, and
this turns the structure theorems into rigidity statements.

Throughout, $K\subset\C$ denotes a number field that is stable under complex conjugation
and not contained in $\R$, and $F=K\cap\R$, so that $[K:F]=2$. The places of $F$ are of
three kinds: $e\ge1$ real places that become complex in $K$ (the \emph{Euclidean}
places; the inclusion $F\subset\R$ is one of them), $l$ real places that stay real in $K$
(the \emph{Lorentzian} places) and $s$ complex places; $(e,l,s)$ is the \emph{signature}
of $K$, and $K$ is a CM field exactly when $l=s=0$. For a fractional ideal $\fa$ of $K$
and positive radii $R=(R_\sigma)_\sigma$, one for each embedding $\sigma:K\to\C$ and
equal at complex conjugate embeddings, the \emph{model set}, or \emph{box}, is
\[
   M(\fa,R)=\{z\in\fa:\ |\sigma z|\le R_\sigma\ \text{for all embeddings}\ \sigma\}
   \subset K\subset\C .
\]
Let $d_F$ be the discriminant of $F$, $\fd$ the relative discriminant of $K/F$, $\Ram$
the set of finite primes of $F$ that ramify in $K$ and $r=|\Ram|$, $\chi$ the quadratic
Hecke character of $K/F$, $\rho_F$ the residue of $\zeta_F$ at $s=1$, and
\begin{equation}\label{qr:eq:kappaintro}
\begin{gathered}
  E=\prod_{\fp\in\Ram}\Bigl(1-\frac1{N\fp}\Bigr)^{-1}\prod_{\fp\ \mathrm{inert}}
  \Bigl(1-\frac1{N\fp^{2}}\Bigr)^{-1},\\
  \kappa_K\ =\ 2^{1-r}\Bigl(\frac2\pi\Bigr)^{e}\Bigl(\frac3\pi\Bigr)^{s}
  \sqrt{|d_F|\,N\fd}\;\sqrt{\frac{L(1,\chi)\,E}{\pi\,\rho_F}}\ .
\end{gathered}
\end{equation}
The Lorentzian places do not appear explicitly; they enter through $d_F$, $\rho_F$ and
$L(1,\chi)$. For a CM field we also write $c_K$ for $\kappa_K$.

\begin{theorem}[Theorem A: dense subsets of boxes]\label{qr:thm:introA}
Let $K\subset\C$ be a number field that is stable under complex conjugation and not
real, $\fa$ a fractional ideal of $K$, $\delta>0$ and $\tau>0$. There is
$n_1=n_1(K,[\fa],\delta,\tau)$, depending on $\fa$ only through its ideal class, such
that for all radii $R$ and all sets
\[
   S\subseteq M(\fa,R)\qquad\text{with}\qquad
   |S|\ \ge\ \max\Bigl(n_1,\ \delta\,\frac{\prod_\sigma R_\sigma}{N\fa}\Bigr)
\]
one has
\[
   D(S)\ \ge\ (1-\tau)\,\kappa_K\,\frac{|S|}{\sqrt{\log|S|}} .
\]
The constant $\kappa_K$ cannot be replaced by a larger one: for a CM field the full
model sets satisfy $D(M(\fa,R))=(\kappa_K+o(1))\,n/\sqrt{\log n}$ with $n=|M(\fa,R)|$,
and for every other field the diamond subsets $S^\diamond(\fa,R)\subseteq M(\fa,R)$ of
Proposition~\ref{nc:prop:D}, which have density $2^{-l}6^{-s}$ in $M(\fa,R)$, satisfy
$D(S^\diamond)=(\kappa_K+o(1))\,|S^\diamond|/\sqrt{\log|S^\diamond|}$. The number $n_1$
is not effective.
\end{theorem}

The quantity $\prod_\sigma R_\sigma/N\fa$ is, up to a factor depending only on $K$, the
volume of the window divided by the covolume of $\fa$, and for radii of comparable size
it is comparable to $|M(\fa,R)|$; so the hypothesis says that $S$ is large and has
density at least about $\delta$ in the box. No condition is put on the shape of $R$.
Theorem~\ref{qr:thm:introA} is unconditional. Its lower bound is
Theorem~\ref{nc:thm:main}, proved in Section~\ref{nc:sec:dense} for every signature,
the CM case $l=s=0$ included; the form in which the rigidity theorems use it is
Theorem~\ref{qr:thm:MSall}. The proof combines two companion papers. From \cite{norms}
it takes the count of relative norms by type and local class and the norm Kneser
inequality at all places; from \cite{circles} it takes the minor arc estimate for
exponential sums over the fibres of the norm map (\cite[Theorem~7.2]{circles}, a
statement about lattice points on almost all circles). It adds an equidistribution
theorem for the fibres (Proposition~\ref{nc:prop:F}), which uses Hecke's
Gr\"ossencharacters, and a compactness argument that makes the threshold ineffective.
The sharpness statement is the count of distances of model sets of CM fields
\cite{norms} and, for the other fields, Proposition~\ref{nc:prop:D}.

\begin{theorem}[Theorem B: the gap]\label{qr:thm:introB}
With $\ctri$ and $\csq$ as in \eqref{qr:eq:twoconstants},
\[
   \kappa_{\Q(\sqrt{-3})}=\ctri=0.70449\ldots,\qquad
   \kappa_{\Q(i)}=\csq=0.97303\ldots,
\]
and $\kappa_K\ge1.066$ for every other number field $K\subset\C$ that is stable under
complex conjugation and not real. More precisely $c_K\ge1.066$ for every CM field other
than these two, and $\kappa_K^2\ge1.307$ for every field that is not CM.
\end{theorem}

Theorem~\ref{qr:thm:introB} is unconditional as well and is proved in \cite{norms}
(Theorem~\ref{qr:thm:gap} below). For CM fields it rests on the class number formula,
Chevalley's formula for ambiguous classes and bounds of Louboutin, and for imaginary
quadratic fields it is due to Moree and Osburn \cite{moree-osburn}; for the other fields
it rests on sharp two-set inequalities for the maps $(x,y)\mapsto xy$ on $\R^2$ and
$(z_1,z_2)\mapsto z_1z_2$ on $\C^2$ and on a packing bound for the lattice of relative
units.

For a finite noncollinear set $P\subset\C$ let $K(P)$ be the field generated by the
ratios $(p-q)/(r-s)$ of differences of points of $P$ and their complex conjugates
(Definition~\ref{qr:def:fields}). It is invariant under similarities, and
\[
   K(P)=\Q(\sqrt{-3})\iff P\ \text{is similar to a subset of}\ \Z[\omega]
\]
(Proposition~\ref{qr:prop:quadratic}). So the conjectures of Erd\H{o}s and Fishburn are
statements about the field of an extremal set. The next two theorems are conditional.

\begin{theorem}[Theorem C: rigidity on Price's assertions]\label{qr:thm:introC}
Assume Hypothesis~\ref{qr:hyp:P}, which states three assertions of \cite{Price} with
the constants that we read from its proofs \textup{(}every $c_1<1$, every
$c_0<0.9$, every $\theta<1$\textup{)}. Let $c<0.9\,\csq$. Then there is $n_0=n_0(c)$
such that every planar set $P$ with $n\ge n_0$ points and
\[
   D(P)\ \le\ c\,\frac{n}{\sqrt{\log 2n}}
\]
has $K(P)=\Q(\sqrt{-3})$; equivalently, $P$ is similar to a subset of the triangular
lattice $\Z[\omega]$. Moreover, for every $c'<0.9$ there are constants
$T_*$ and $C$, depending only on $c$ and $c'$, such that for $n\ge n_0(c,c')$ there are
a similarity $\varphi$ with $\varphi(P)\subset\Q(\omega)$, an integer
$1\le M\le\exp(1.04\,e^{T_*})$ and a subset $S\subseteq P$ with $|S|\ge c'n$ for which
$\varphi(S)$ lies in a disc of the lattice $\frac1M\Z[\omega]$ that contains at most
$C\,n$ lattice points; and every $x\in P\setminus S$ has
$\varphi(x)\in\frac1m\Z[\omega]$ for an integer $1\le m\le C\,n^2$. The thresholds are
not effective.
\end{theorem}

Here $0.9\,\csq=0.87573\ldots$ by \eqref{qr:eq:enclosures}, so the theorem applies in
particular to every $c\le0.8757$. The number $0.9$ is the proportion of points that the
first box of \cite{Price} contains, by our reading of its proof
(Remark~\ref{qr:rem:readings}), and $\csq$ is the second smallest of the constants
$\kappa_K$. Theorem~\ref{qr:thm:introC} is Theorem~\ref{qr:thm:headline}.

\begin{theorem}[Theorem D: rigidity on Goel's structure theorem]\label{qr:thm:introD}
Assume Hypothesis~\ref{qr:hyp:G}, that is, Theorem~6.1 of Goel \cite{Goel}. Let
$c<\csq=0.97303\ldots$\,, the constant of the square lattice defined in
\eqref{qr:eq:twoconstants}. Then there is $n_0=n_0(c)$ such that every planar set $P$
with $n\ge n_0$ points and
\[
   D(P)\ \le\ c\,\frac{n}{\sqrt{\log 2n}}
\]
has $K(P)=\Q(\sqrt{-3})$; equivalently, $P$ is similar to a subset of the triangular
lattice $\Z[\omega]$. Moreover, for every $\varepsilon\in(0,\frac12]$ there are
$C=C(c,\varepsilon)$ and $n_0(c,\varepsilon)$ such that for $n\ge n_0(c,\varepsilon)$
there is a similarity $\varphi$ with $\varphi(P)\subset\Q(\omega)$ that maps all but at
most $\varepsilon n$ points of $P$ into a disc of $\Z[\omega]$ containing at most $C\,n$
lattice points. The constant $\csq$ cannot be replaced by a larger one: the sets
$\{z\in\Z[i]:|z|\le\varrho\}$ have $D\sim\csq\,n/\sqrt{\log n}$ and $K(P)=\Q(i)$, so
the conclusion fails for every $c>\csq$. The leading asymptotic alone does not decide
the case $c=\csq$.

More generally, on the same hypothesis, for every $c>0$ there is $n_0(c)$ such that
every planar set $P$ with $n\ge n_0(c)$ points and $D(P)\le c\,n/\sqrt{\log 2n}$ has a
number field $K(P)$ with
\[
   \kappa_{K(P)}\ \le\ c .
\]
In particular $K(P)$ is $\Q(\sqrt{-3})$ or $\Q(i)$ if $c<1.066$, and there is no such
set if $c<\ctri$: for every $\varepsilon>0$ and all $n\ge n_0(\varepsilon)$,
\[
   (\ctri-\varepsilon)\,\frac{n}{\sqrt{\log n}}\ \le\
   \min_{|P|=n}D(P)\ \le\ (\ctri+\varepsilon)\,\frac{n}{\sqrt{\log n}},
   \qquad\text{and}\qquad
   g_\le(k)=\Bigl(\frac1{\ctri}+o(1)\Bigr)\,k\sqrt{\log k},
\]
and $g_=(k)$ has the same asymptotic. The thresholds are not effective.
\end{theorem}

Theorem~\ref{qr:thm:introD} is proved in Section~\ref{qr:sub:goelmain}
(Theorems~\ref{qr:thm:goelmain} and~\ref{qr:thm:spectrum},
Corollary~\ref{qr:cor:sharpconstant}). Its last display is the conjecture of Balaji et
al.\ \cite[Conjecture~4.1]{balaji} on the asymptotic minimum of the number of distinct
distances, and it is conditional on Goel's theorem, which in turn rests on the methods of
Price's manuscript. In contrast with Theorem~\ref{qr:thm:introC} it needs no reading of
constants from \cite{Price}.

\begin{corollary}[Corollary E: the conjectures of Erd\H{o}s and Fishburn for large $k$]
\label{qr:cor:introE}
Assume Hypothesis~\ref{qr:hyp:G} and let $\vartheta>\ctri/\csq=0.72401\ldots$\,, for
example $\vartheta=0.7241$. There is $k_0=k_0(\vartheta)$ such that for every $k\ge k_0$
every planar set with at most $k$ distinct distances and at least $\vartheta\,g_=(k)$
points is similar to a subset of the triangular lattice $\Z[\omega]$. In particular, for
every $k\ge k_0$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item every planar set with exactly $k$ distinct distances and the largest possible
number $g_=(k)$ of points is similar to a subset of the triangular lattice;
\item every planar set with at most $k$ distinct distances and $g_\le(k)$ points is
similar to a subset of the triangular lattice;
\item $g_\le(k)$ and $g_=(k)$ are attained by subsets of the triangular lattice.
\end{enumerate}
The proportion $\ctri/\csq$ cannot be replaced by a smaller one. If
Hypothesis~\ref{qr:hyp:P} is assumed in place of Hypothesis~\ref{qr:hyp:G}, the same
statements hold for every $\vartheta>\ctri/(0.9\,\csq)=0.80446\ldots$\,, in particular
for every $\vartheta\ge0.805$. The threshold $k_0$ is not effective.
\end{corollary}

Statement (i) is the strong conjecture of Erd\H{o}s and Fishburn for all sufficiently
large $k$ \textup{(}the second part of \cite[Conjecture~1]{erdos-fishburn}\textup{)}, and it implies the first part of that
conjecture for these $k$. Corollary~\ref{qr:cor:introE} is proved in
Section~\ref{qr:sub:EF} (Corollaries~\ref{qr:cor:extremizers} and~\ref{qr:cor:exactk}).
It does not determine $g_=(k)$ or $g_\le(k)$ beyond the asymptotic of
Theorem~\ref{qr:thm:introD}, it does not show that $g_=(k)=g_\le(k)$, and it does not
say which subsets of the lattice are extremal (Section~\ref{qr:sub:gap}).

\subsection{What depends on what}\label{qr:sub:depends}

We separate three layers.
\begin{enumerate}[leftmargin=2.2em,itemsep=3pt]
\item \emph{Unconditional.} Theorems~\ref{qr:thm:introA} and~\ref{qr:thm:introB}, and
everything in Sections~\ref{qr:sec:fields}, \ref{qr:sec:constants}
and~\ref{nc:sec:dense}. These results use the two companion papers \cite{norms} and
\cite{circles}, which are unconditional, and classical theorems (Hecke, Delange,
Hasse, the analytic class number formula, Chevalley's formula, Louboutin's bounds, the
Brunn--Minkowski inequality). The rigidity theorems use two things from this layer:
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item \emph{the lower bound} of Theorem~\ref{qr:thm:introA} for every field. It is
Theorem~\ref{nc:thm:main}, whose proof cites from \cite{norms} the count of norms by
type and the norm Kneser inequality, and from \cite{circles} the minor arc estimate;
\item \emph{the gap.} For the exclusion of all fields other than $\Q(\sqrt{-3})$ one
needs $\kappa_K\ge\csq$ for them. This is Theorem~\ref{qr:thm:gap}, quoted from
\cite{norms}; for CM fields the weaker bound $c_K>1$, which suffices, has a short proof
there that needs no numerical tables.
\end{itemize}
They use sharpness only for $\Q(i)$ and $\Q(\sqrt{-3})$, where it is the classical count
of sums of two squares and of Loeschian numbers in a disc.
\item \emph{Conditional on Goel's Theorem~6.1} \cite{Goel}: Theorem~\ref{qr:thm:introD}
and Corollary~\ref{qr:cor:introE}. We use the statement of his theorem exactly as he
states it and nothing else from his paper. His proof applies and extends the arguments
of Price's manuscript; both are unrefereed, and we have not verified either.
\item \emph{Conditional on Hypothesis~\ref{qr:hyp:P}}, three assertions read from
Price's manuscript \cite{Price}: Theorem~\ref{qr:thm:introC} and the last sentence of
Corollary~\ref{qr:cor:introE}. The first assertion is stated in \cite{Price}. The
second and the third, with the constants we need, are not statements of \cite{Price},
and the Assertions A, B and C that are stated there do not imply them; they are what we
believe its proofs give (Remark~\ref{qr:rem:readings}). The hypothesis is one
self-contained statement in Section~\ref{qr:sub:hyp}.
\end{enumerate}
The implications from the hypotheses of layers 2 and 3 to the conclusions are proved
here in full. Layer 3 is logically weaker than layer 2 and is kept because it does not
depend on \cite{Goel}.

\emph{Credit.} The lower bound $D(P)\ge c\,n/\sqrt{\log n}$ and the passage from few
distances to number fields and boxes are due to Price \cite{Price}. The structure
theorem with a fixed constant, in the form that makes Theorem~\ref{qr:thm:introD}
possible, is due to Goel \cite{Goel}. The constants $\ctri$ and $\csq$ and the
conjecture that $\ctri$ is optimal are in \cite{balaji} and \cite{moree-osburn}. A
referee report on earlier drafts by ChatGPT \cite{chatgpt-report} led to the corrections
listed in Section~\ref{qr:sec:provenance}. The solution presented in this paper was
produced by an AI model; Section~\ref{qr:sec:provenance} says who did what. What we
claim is Theorem~\ref{qr:thm:introA}, which with \cite{norms} gives
Theorem~\ref{qr:thm:introB} its use here, and the deductions of
Theorems~\ref{qr:thm:introC} and~\ref{qr:thm:introD} and
Corollary~\ref{qr:cor:introE} from the stated hypotheses, subject to the remarks on
earlier work in Section~\ref{qr:sec:lit}.

\subsection{Why the constants decide}\label{qr:sub:why}

The saving of $\sqrt{\log n}$ over the number of difference vectors is a coincidence of
norms. In a box of a field $K$ the squared distance of two points $z,z'$ is, at the
identity embedding, the relative norm $N_{K/F}(z-z')$, and the relative norms are a
subset of the lattice $N_{K/F}\fa\subset F$ of relative density about
$\beta_K/\sqrt{\log}$, by a theorem of Landau's type \cite[Corollary~5.14]{norms}. So every
box has $D\le C_K\,n/\sqrt{\log n}$, for every field, as Goel's converse theorem also
shows; no argument that works at the level of orders of magnitude can distinguish the
triangular lattice from a window of $\Z[\zeta_5]$ or of a field that is not CM. What
distinguishes them is the constant: by Theorem~\ref{qr:thm:introA} a positive proportion
of $P$ inside a box of $K$ forces $D(P)\ge(\kappa_K-o(1))\cdot(\text{proportion})\cdot
n/\sqrt{\log n}$, and by Theorem~\ref{qr:thm:introB} the constants are well separated:
\[
   \ctri=0.70449\ldots\ <\ \csq=0.97303\ldots\ <\ 1.066\ \le\ \kappa_K
   \quad\text{for all other }K.
\]
The lower bound must hold for arbitrary subsets of positive density, since a set with
few distances is known to fill only a positive proportion of its box, and for these the
count of norms is not enough: a subset can avoid residue classes, or be concentrated on
a Bohr set. That subsets never do better than the extremal sets is the content of
Theorem~\ref{qr:thm:introA}; its proof (Section~\ref{nc:sec:dense}) combines a local
inequality of Kneser type for the norm map on difference sets \cite{norms} with minor
arc estimates for exponential sums over norm fibres \cite{circles}.

\subsection{Organisation and conventions}\label{qr:sub:org}

Section~\ref{qr:sec:fields} defines the fields of a configuration and proves that a
subset with more than $2D(P)$ points determines the field. Section~\ref{qr:sec:box}
treats boxes and model sets, states the hypotheses taken from \cite{Price} and
\cite{Goel}, and proves the structure theorem that follows from Price's assertions.
Section~\ref{qr:sec:constants} recalls the constants $\kappa_K$ and what we use from
\cite{norms}, and puts the dense-subset theorem in the form used later.
Section~\ref{nc:sec:dense} proves the dense-subset theorem. Section~\ref{qr:sec:main}
proves Theorems~\ref{qr:thm:introC} and~\ref{qr:thm:introD} and
Corollary~\ref{qr:cor:introE}. Section~\ref{qr:sec:lit} discusses earlier work and open
problems, and Section~\ref{qr:sec:provenance} says how the paper was produced and
checked.

Logarithms are natural. For a set $P$ of $n$ points we write $L=\log(2n)$ and
$W=\log L$. Norms of ideals written $N\fa$ without a subscript are absolute norms.
Complex conjugation is written $c$ or $z\mapsto\conj z$. A threshold is called
\emph{not effective} if the proof gives no way to compute it.
\section{Fields of a configuration}\label{qr:sec:fields}

In this section $P\subset\C$ is a finite set with $n\ge3$ points, and $c$ denotes complex
conjugation.

\subsection{Definitions and invariance}

For distinct $a,b\in P$ let $\varphi_{ab}(z)=(z-a)/(b-a)$, the direct similarity taking
$a$ to $0$ and $b$ to $1$.

\begin{definition}\label{qr:def:fields}
\begin{align*}
 k(P)&=\Q\Big(\frac{p-q}{r-s}:\ p,q,r,s\in P,\ r\ne s\Big), &
 K(P)&=k(P)\cdot c(k(P)),\\
 F(P)&=K(P)\cap\R, &
 E(P)&=\Q\Big(\frac{|p-q|^2}{|r-s|^2}:\ p,q,r,s\in P,\ r\ne s\Big).
\end{align*}
Here $k\cdot c(k)$ is the compositum inside $\C$. We call $k(P)$ the field of complex
ratios and $E(P)$ the field of squared-distance ratios.
\end{definition}

\begin{lemma}\label{qr:lem:invariance}
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=1pt]
\item $k(P)=\Q(\varphi_{ab}(P))$ for every pair $a\ne b$ in $P$.
\item $k(P)$ is invariant under direct similarities; a reflection replaces $k(P)$ by
$c(k(P))$.
\item $K(P)$, $F(P)$, $E(P)$ are invariant under all similarities.
\item $K(P)=\Q\big(\varphi_{ab}(P),c(\varphi_{ab}(P))\big)$ for every pair $a\ne b$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $\Q(\varphi_{ab}(P))\subseteq k(P)$ by definition. Conversely, with
$x_p=\varphi_{ab}(p)$ one has $(p-q)/(r-s)=(x_p-x_q)/(x_r-x_s)$. (ii) The map
$z\mapsto uz+t$ leaves every ratio unchanged, and $z\mapsto\bar z$ conjugates every ratio.
(iii) $K=k\cdot c(k)$ is symmetric in $k$ and $c(k)$. The field $E$ is generated by the
numbers $x\,c(x)$ with $x$ a complex ratio, and these are unchanged by both kinds of
similarity. $F=K\cap\R$. (iv) follows from (i).
\end{proof}

\begin{remark}
The field $k(P)$ need not be stable under conjugation: for
$P=\{0,1,\sqrt[3]{2}\,\omega\}$ the field $k(P)=\Q(\sqrt[3]2\,\omega)$ contains exactly
one root of $x^3-2$. Price proves that $\Q(P)$ is stable under conjugation when
$D(P)\le n/\sqrt L$ and $n$ is large \cite[Lemma~2.1]{Price}. We work with $K(P)$, which
is always stable.
\end{remark}

\subsection{Structure}

For a nondegenerate triangle $T$ with squared side lengths $a,b,c$ put
\[
   h(T)=2ab+2bc+2ca-a^2-b^2-c^2=16\,\mathrm{Area}(T)^2
\]
(Heron's formula). If the squared sides are taken relative to a unit segment of $P$, so
that $a,b,c\in E(P)$, we call $h(T)$ the normalized Heron number of $T$.

\begin{proposition}[Structure]\label{qr:prop:structure}
Let $P$ be noncollinear, normalized so that $0,1\in P$, let $z_0\in P$ be non-real,
$y_0=\im z_0$ and $q=y_0^2$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=1pt]
\item $\re z\in E(P)$ and $(\im z)(\im w)\in E(P)$ for all $z,w\in P$; in particular
$q\in E(P)$ and $q>0$.
\item $K(P)=E(P)(iy_0)=E(P)(\sqrt{-q})$, $[K(P):E(P)]=2$, and $F(P)=E(P)$.
\item Complex conjugation restricts to the nontrivial automorphism of $K(P)$ over
$F(P)$, and $P\subset F+F\sqrt{-q}$, where $F=F(P)$.
\item For every nondegenerate triangle $T$ with vertices in $P$, the normalized Heron
number $h(T)$ lies in $q\cdot(F^\times)^2$. Hence $K(P)=F(P)\big(\sqrt{-h(T)}\big)$ for
\emph{every} nondegenerate triangle $T$ of $P$.
\end{enumerate}
\end{proposition}
\begin{proof}
Write $E=E(P)$. (a) The numbers $|z|^2$ and $|z-1|^2$ are ratios to $|1-0|^2=1$, so they
lie in $E$, and
\begin{gather*}
  \re z=\tfrac12\big(|z|^2+1-|z-1|^2\big),\qquad (\im z)^2=|z|^2-(\re z)^2,\\
  |z-w|^2=|z|^2+|w|^2-2\re z\,\re w-2\im z\,\im w .
\end{gather*}
(b) For $z\in P$ we have $\im z=\big((\im z)\,y_0/q\big)\,y_0\in E\,y_0$, so
$z\in K':=E+E\,iy_0$. Since $(iy_0)^2=-q\in E$, $K'=E(iy_0)$ is a field; it is stable under
$c$ and contains $P$ and $c(P)$, so $K(P)\subseteq K'$. Conversely $E\subseteq K(P)$,
because each generator of $E$ is of the form $x\,c(x)$ with $x\in k(P)$, and
$iy_0=z_0-\re z_0\in K(P)$. So $K(P)=K'$. As $E\subset\R$ and $iy_0\notin\R$,
$[K(P):E]=2$, and an element $\alpha+\beta\,iy_0$ with $\alpha,\beta\in E$ is real if and
only if $\beta=0$. Hence $F(P)=E$. (c) restates (b). (d) For a triangle with vertices
$u,v,w\in K(P)$ the signed area is $\frac12\im\big((v-u)\,c(w-u)\big)$, and the imaginary
part of an element $\alpha+\beta\,iy_0$ of $K(P)$ is $\beta y_0$. So
$16\,\mathrm{Area}^2=4\beta^2q$ with $\beta\in F$, and $\beta\ne0$ by nondegeneracy.
\end{proof}

\begin{corollary}\label{qr:cor:CM}
$K(P)$ is a number field if and only if $F(P)$ is, and then $[K(P):\Q]=2[F(P):\Q]$. Let
$\rho$ be a real embedding of $F(P)$. The two extensions of $\rho$ to $K(P)$ are complex
if $\rho(q)>0$ and real if $\rho(q)<0$. Consequently $K(P)$ is a CM field if and only if
$F(P)$ is totally real and $q$ is totally positive.
\end{corollary}

The definition of $K(P)$ only says that $K(P)$ is non-real over the identity embedding of
$F(P)$; at the other real embeddings both cases can occur, and $F(P)$ may also have
complex places. This is the source of the signature $(e,l,s)$ of
Section~\ref{qr:sub:results}.

\subsection{The quadratic case}

\begin{proposition}[Quadratic fields and lattices]\label{qr:prop:quadratic}
For noncollinear $P$ the following are equivalent:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=1pt]
\item $F(P)=\Q$;
\item all ratios of squared distances of $P$ are rational;
\item $[K(P):\Q]=2$;
\item $P$ is similar to a subset of an imaginary quadratic field $\Q(\sqrt{-m})\subset\C$;
\item $P$ is similar to a subset of the lattice $\Z+\Z\sqrt{-m}$ for some squarefree
integer $m\ge1$.
\end{enumerate}
In that case $K(P)=\Q(\sqrt{-m})$, where $m$ is the squarefree part of the positive
rational number $h(T)$, for any nondegenerate triangle $T$ of $P$. In particular
\[
  P\ \text{is similar to a subset of}\ \Z[\omega]\iff K(P)=\Q(\sqrt{-3})
  \iff F(P)=\Q\ \text{and}\ h(T)\in3\,(\Q^\times)^2
\]
for one, equivalently every, nondegenerate triangle $T$ of $P$.
\end{proposition}
\begin{proof}
(i)$\Leftrightarrow$(ii) is $F=E$. (i)$\Rightarrow$(iii): $K=\Q(\sqrt{-q})$ with
$q\in\Q_{>0}$. (iii)$\Rightarrow$(i): $[K:F]=2$. (iii)$\Rightarrow$(iv): the normalized
$P$ lies in $K(P)$, which is an imaginary quadratic field because it is not real.
(iv)$\Rightarrow$(ii): squared distances inside $\Q(\sqrt{-m})$ are norms, hence rational,
and ratios are invariant under similarity. (iv)$\Rightarrow$(v): multiply a finite subset
of $\Q(\sqrt{-m})$ by a common denominator, which is a similarity. (v)$\Rightarrow$(iv) is
trivial. The statement on $m$ is Proposition~\ref{qr:prop:structure}(d). If
$K(P)=\Q(\sqrt{-3})$, the normalized $P$ is a finite subset of $\Q(\omega)$ and
$NP\subset\Z[\omega]$ for a suitable integer $N$. Conversely a noncollinear subset of
$\Z[\omega]$ has $K(P)\subseteq\Q(\omega)$, and $K(P)\ne\Q$.
\end{proof}

The equivalence of (ii) and (v) is classical in the theory of integral point sets, where
the number $m$ is called the characteristic of the set and the statement is attributed to
Kemnitz \cite{kemnitz}; we claim no novelty for it (Section~\ref{qr:sec:lit}).

If $P$ contains an equilateral triangle then $h(T)=3a^2$ for it. So a set with rational
ratios of squared distances that contains one equilateral triangle is similar to a
subset of $\Z[\omega]$.

\subsection{Field robustness}

\begin{theorem}[Field robustness]\label{qr:thm:robust}
Let $P\subset\C$ be finite and $S\subseteq P$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=1pt]
\item If $K(S)\ne K(P)$, then $|S|\le 2D(P)-D(S)+1$.
\item If $|S|>2D(P)$, then $S$ is noncollinear, $K(S)=K(P)$, $F(S)=F(P)$, and each
$x\in P\setminus S$ is the circumcentre of three points of $S$.
\end{enumerate}
\end{theorem}

For a collinear set $S$ we read $K(S)$ as the (real) field generated by the ratios of
differences, and $D(S)=0$ if $|S|\le1$.

\begin{proof}
(a) Suppose first that $S$ is collinear. Then $m$ collinear points determine at least
$m-1$ distances, so $|S|\le D(S)+1\le 2D(P)-D(S)+1$, because $D(S)\le D(P)$.

Now let $S$ be noncollinear, and normalize so that two points of $S$ are $0$ and $1$.
Then $S\subset K(S)$, the field $K(S)$ is stable under $c$, and for $s,s'\in S$ the number
$|s-s'|^2=(s-s')\,c(s-s')$ lies in $K(S)\cap\R=F(S)$. If every $x\in P$ were in $K(S)$ we
would have $K(P)\subseteq K(S)\subseteq K(P)$. So there is $x\in P$ with $x\notin K(S)$.

\emph{Claim.} If $s_1,s_2,s_3\in S$ are not collinear and the two numbers
$|x-s_i|^2-|x-s_1|^2$ $(i=2,3)$ lie in $K(S)$, then $x\in K(S)$. Indeed, subtracting the
expansions of $|x-s_i|^2$ and $|x-s_1|^2$ gives, for $i=2,3$,
\[
  c(s_1-s_i)\,x+(s_1-s_i)\,c(x)=|s_1|^2-|s_i|^2+\big(|x-s_i|^2-|x-s_1|^2\big),
\]
a linear system for $(x,c(x))$ with coefficients and right-hand sides in $K(S)$ and
determinant
$c(s_1-s_2)(s_1-s_3)-(s_1-s_2)\,c(s_1-s_3)=2i\,\im\big(c(s_1-s_2)(s_1-s_3)\big)\ne0$.

By the claim, the points $s\in S$ with $|x-s|^2\in F(S)$ are collinear; let $\lambda$ be
their number, so $\lambda\le D(S)+1$. Each of the other $|S|-\lambda$ points of $S$ has a
squared distance to $x$ outside $F(S)$; such a distance does not occur between two points
of $S$. By the claim again, at most two points of $S$ are at the same such distance from
$x$ (three points at equal distance from $x$ lie on a circle, hence are not collinear,
and the differences in the claim vanish). Therefore
\[
   D(P)\ \ge\ D(S)+\frac{|S|-\lambda}{2},\qquad\text{so}\qquad
   |S|\le 2D(P)-2D(S)+\lambda\le 2D(P)-D(S)+1 .
\]
(b) If $|S|>2D(P)$ then $S$ is not collinear, since a collinear $S$ has
$|S|\le D(S)+1\le D(P)+1\le2D(P)$. By (a), $K(S)=K(P)$, hence $F(S)=F(P)$. For
$x\in P\setminus S$, the more than $2D(P)$ distances from $x$ to $S$ take at most $D(P)$
values, so three points of $S$ are equidistant from $x$.
\end{proof}

\begin{remark}\label{qr:rem:pentagon}
The circumcentre statement in \textup{(b)} is false for $x\in S$ when $|S|=2D(P)+1$: for the
regular pentagon, $D=2$, $S=P$, and a vertex has only two other vertices at each
distance. Below the statement is used only for $x\in P\setminus S$. The bound in
\textup{(b)} is of the right order: a disc of $\Z[i]$ together with one point with a
transcendental coordinate has $D(P)\le(\frac12+o(1))\,n$ and a subset of $n-1$ points
with a different field.
\end{remark}
\section{Boxes, model sets, and the structure hypotheses}\label{qr:sec:box}

This section defines the boxes of \cite{Price} and the model sets of
Section~\ref{qr:sub:results}, shows that a set in a box of bounded parameter is a subset
of positive density of a model set, for every signature, and formulates precisely what
we assume from \cite{Price} and from \cite{Goel}. The only result of this section that
depends on a hypothesis is Theorem~\ref{qr:thm:B2}.

\subsection{Boxes}

\begin{definition}[Box; {\cite[Definition~1.1]{Price}}]\label{qr:def:box}
A \emph{box of parameter $T$ and degree $d$} for a finite set $S\subset\C$ consists of a
direct similarity $\varphi$, a subfield $K_0\subset\C$ of degree $d$ over $\Q$ that is
stable under complex conjugation, a nonzero fractional ideal $\fa$ of $K_0$, and positive
radii $R_\sigma$, one for each embedding $\sigma:K_0\to\C$, equal at complex conjugate
embeddings, such that
\[
   \log|\disc K_0|\le T,\qquad \prod_\sigma R_\sigma\le|S|\,e^T\,N\fa,
\]
and every $z\in\varphi(S)$ lies in $K_0$, satisfies $|\sigma z|\le R_\sigma$ for all
$\sigma$, and has an integer $1\le m_z\le e^T$ with $m_zz\in\fa$. Products over
embeddings include both members of each conjugate pair. Enlarging $T$ preserves all
conditions.
\end{definition}

\begin{definition}[Model set]\label{qr:def:modelset}
Let $K\subset\C$ be a number field stable under conjugation, $\fa$ a fractional ideal and
$R=(R_\sigma)_\sigma$ positive radii, equal at conjugate embeddings. The \emph{model set}
is
\[
   M(\fa,R)=\{z\in\fa:\ |\sigma z|\le R_\sigma\ \text{for all embeddings}\ \sigma\}
   \subset K\subset\C .
\]
It is a cut-and-project set: the lattice is the image of $\fa$ in $K\otimes\R$, the
physical space is the factor $\C$ of the identity embedding, and the window is a product
of intervals and discs in the remaining factors, cut by the disc of radius
$R_{\mathrm{id}}$ in the physical space.
\end{definition}

For $\alpha\in K^\times$ the map $z\mapsto\alpha z$ is a similarity of $\C$ and maps
$M(\fa,R)$ onto $M(\alpha\fa,(|\sigma\alpha|R_\sigma)_\sigma)$. In particular units of
$K$ change the shape of the radius vector without changing the similarity class, and
model sets of ideals in the same class are similar to each other after a change of radii.

\begin{lemma}[A box set is a dense subset of a model set]\label{qr:lem:boxdense}
Let $K_0\subset\C$ be a number field of degree $d$, stable under conjugation, and
$T\ge0$. Fix representatives $\fc_1,\dots,\fc_h$ of the ideal classes of $K_0$. There are
constants $C=C(K_0,T)$ and $n_1=n_1(K_0)$ such that every finite set $S$ with $|S|\ge n_1$
that admits a box of parameter $T$ with field $K_0$ is similar to a subset of a model set
$M(\fc_i,R')$ with $|M(\fc_i,R')|\le C\,|S|$.
\end{lemma}
\begin{proof}
Let $m$ be the least common multiple of the integers up to $e^T$. Then
$\varphi(S)\subseteq M(m^{-1}\fa,R)$. Write $m^{-1}\fa=\alpha\fc$ with $\fc=\fc_i$ and
$\alpha\in K_0^\times$; dividing by $\alpha$ gives a similar copy of $S$ inside
$M(\fc,R^{(1)})$, $R^{(1)}_\sigma=R_\sigma/|\sigma\alpha|$, and
\[
   \frac{\prod_\sigma R^{(1)}_\sigma}{N\fc}=\frac{\prod_\sigma R_\sigma}{N(m^{-1}\fa)}
   =\frac{m^d\prod_\sigma R_\sigma}{N\fa}\le m^de^T|S| .
\]
By Dirichlet's unit theorem there are a constant $\kappa=\kappa(K_0)$ and a unit
$\varepsilon$ such that $R'_\sigma=|\sigma\varepsilon|R^{(1)}_\sigma$ satisfies
$\varrho/\kappa\le R'_\sigma\le\kappa\varrho$ for all $\sigma$, where
$\varrho^d=\prod_\sigma R^{(1)}_\sigma=\prod_\sigma R'_\sigma$. Multiplying by
$\varepsilon$ we may replace $R^{(1)}$ by $R'$. View $\fc$ as a lattice in
$K_0\otimes\R=\R^{r_1}\times\C^{r_2}$, of covolume $2^{-r_2}\sqrt{|\disc K_0|}\,N\fc$, and
let $\delta$ be the diameter, in the norm $\max_v|x_v|$, of a fundamental parallelotope
$\Pi$. The translates $z+\Pi$, $z\in M(\fc,R')$, are disjoint and lie in the polydisc
with radii $R'_\sigma+\delta$. If $\varrho\ge\kappa\delta$, all $R'_\sigma\ge\delta$, that
polydisc has volume at most $2^d\cdot2^{r_1}\pi^{r_2}\prod_\sigma R'_\sigma$, and
$|M(\fc,R')|\le8^d\prod_\sigma R'_\sigma/N\fc\le8^dm^de^T|S|$. If
$\varrho<\kappa\delta$, then $M(\fc,R')$ is contained in the polydisc with all radii
$\kappa^2\delta$, which holds a number $C_2(\fc)$ of points of $\fc$ depending only on
$\fc$; this is excluded if $|S|>\max_iC_2(\fc_i)=:n_1-1$.
\end{proof}

\begin{lemma}[The field of a bounded box]\label{qr:lem:boxfield}
Let $K_0\subset\C$ be a number field stable under conjugation and $T\ge0$. There is
$n_2=n_2(K_0,T)$ such that every finite set $S\subset\C$ with $|S|\ge n_2$ that admits a
box of parameter $T$ with field $K_0$ satisfies $K(S)=K_0$.
\end{lemma}
\begin{proof}
We may replace $S$ by $\varphi(S)$, so that $S\subset K_0$. Fix $a\ne b$ in $S$ and let
$S'=\{(z-a)/(b-a):z\in S\}$, a normalized copy of $S$; then $S'\subset K':=K(S)$, and
$K'\subseteq K_0$ because $K_0$ is stable under conjugation. Let $k=[K_0:K']$ and let $m$
be the least common multiple of the integers up to $e^T$. Then $S'\subseteq\fa''$ with
$\fa''=m^{-1}(b-a)^{-1}\fa$, and $|\sigma z'|\le R''_\sigma:=2R_\sigma/|\sigma(b-a)|$ for
$z'\in S'$ and every embedding $\sigma$ of $K_0$. Moreover
\[
  \frac{\prod_\sigma R''_\sigma}{N\fa''}=\frac{2^dm^d\prod_\sigma R_\sigma}{N\fa}
  \le C_T\,|S|,\qquad C_T=2^dm^de^T,\quad d=[K_0:\Q].
\]
For $z\in K'$ the number $\sigma z$ depends only on the restriction $\sigma'$ of $\sigma$
to $K'$, and each embedding $\sigma'$ of $K'$ has $k$ extensions. So $S'$ lies in
$\fa'=\fa''\cap K'$, a fractional ideal of $K'$ (it contains $1\in S'$), and in the box
with radii $\rho_{\sigma'}=\min_{\sigma|\sigma'}R''_\sigma$. An ideal lattice of $K'$ has
at most $C_{K'}(1+\prod_{\sigma'}\rho_{\sigma'}/N\fa')$ points in such a box (reduce to a
fixed representative of the ideal class and balance the radii by a unit, as in the proof
of Lemma~\ref{qr:lem:boxdense}). Now
$\prod_{\sigma'}\rho_{\sigma'}^{\,k}\le\prod_\sigma R''_\sigma$, and
$(N_{K'}\fa')^k=N_{K_0}(\fa'\cO_{K_0})\ge N_{K_0}\fa''$ because
$\fa'\cO_{K_0}\subseteq\fa''$. Hence
\[
   |S|=|S'|\ \le\ C_{K'}\big(1+(C_T|S|)^{1/k}\big).
\]
If $k\ge2$ this bounds $|S|$ in terms of $K'$ and $T$. As $K_0$ has finitely many
subfields, $k=1$ once $|S|\ge n_2(K_0,T)$.
\end{proof}

For example, a disc of radius $R$ of the triangular lattice lies in ideals of
$\Q(\zeta_{12})$, but a box with that field needs the radius at the second pair of
embeddings to be at least of order $R$ as well, so $\prod_\sigma R_\sigma\gg R^4\gg|S|$:
it is not a box of bounded parameter. In Theorem~\ref{qr:thm:B2} below, Lemma~\ref{qr:lem:boxfield} upgrades
$K(P)=K(S)\subseteq K_0$ to $K(P)=K_0$ for large $n$.

In Theorem~\ref{qr:thm:introA} and in Definition~\ref{qr:def:MSstar} below the density
of a subset of a model set is measured by $\prod_\sigma R_\sigma/N\fa$. The next lemma
puts a box set in that form. It makes no assumption on the signature.

\begin{lemma}[A box set in the normalisation of the dense-subset theorems]
\label{qr:lem:boxMS}
Let $S\subset\C$ be a finite set that admits a box of parameter $T$, with similarity
$\varphi$, field $K_0$ of degree $d$, ideal $\fa$ and radii $R=(R_\sigma)_\sigma$. Let
$M=\operatorname{lcm}(1,\dots,\lfloor e^T\rfloor)$ and $\fa_1=M^{-1}\fa$. Then
$M\le\exp(1.04\,e^T)$,
\[
   \varphi(S)\subseteq M(\fa_1,R)\qquad\text{and}\qquad
   |S|\ \ge\ \delta'\,\frac{\prod_\sigma R_\sigma}{N\fa_1},\qquad \delta'=e^{-T}M^{-d}.
\]
\end{lemma}
\begin{proof}
For $z\in\varphi(S)$ the integer $m_z\le e^T$ divides $M$, so $Mz\in\fa$, that is,
$z\in\fa_1$; and $|\sigma z|\le R_\sigma$ for every embedding $\sigma$ of $K_0$, real or
complex. The radii of a box are equal at complex conjugate embeddings, as
Definition~\ref{qr:def:modelset} requires. So $\varphi(S)\subseteq M(\fa_1,R)$. Further
$N\fa_1=M^{-d}N\fa$, and the box condition $\prod_\sigma R_\sigma\le|S|e^TN\fa$ gives
$|S|\ge e^{-T}\prod_\sigma R_\sigma/N\fa=e^{-T}M^{-d}\prod_\sigma R_\sigma/N\fa_1$. The
bound for $M$ is $\log\operatorname{lcm}(1,\dots,m)=\psi(m)\le1.04\,m$
\cite{rosser-schoenfeld}.
\end{proof}

In terms of the signature $(e,l,s)$ of $K_0$: a Euclidean place of $F_0=K_0\cap\R$
carries one pair of complex conjugate embeddings of $K_0$ and one radius; a Lorentzian
place carries two real embeddings $\sigma$ and $\sigma\circ c$, with independent radii;
a complex place of $F_0$ carries two pairs of complex conjugate embeddings, with two
independent radii. So the window of $M(\fa,R)$ in $K_0\otimes\R=\C^e\times(\R^2)^l
\times(\C^2)^s$ is a product of $e$ discs, $l$ rectangles and $s$ bidiscs. This is the
window of Section~\ref{nc:sec:dense}.

\subsection{The assertions taken from Price's manuscript}\label{qr:sub:hyp}

Everything that Theorem~\ref{qr:thm:introC} takes from \cite{Price} is contained in the
following statement. Recall that $L=\log(2n)$ and $W=\log L$ for a set of $n$ points,
and that boxes are those of Definition~\ref{qr:def:box}.

\begin{hypothesis}[Price's assertions with the constants read from the proofs]
\label{qr:hyp:P}
There is a constant $\delta_0>0$ for which the following three assertions hold.
\begin{itemize}[leftmargin=3.4em,itemsep=2pt]
\item[\textup{(P1)}] \emph{Degree.} There is $n_A$ such that for every $n\ge n_A$ and
every $n$-point set $P\subset\C$ with $D(P)\le n/\sqrt L$, normalized so that
$0,1\in P$, the field $\Q(P)$ is a number field, stable under complex conjugation, of
degree at most $100W^2$.
\item[\textup{(P2)}] \emph{The first box.} For every $c_1<1$ and every $c_0<0.9$ there
are $\delta\in(0,\delta_0/3)$ and $n_1$ such that every set $P\subset\C$ with $n\ge n_1$
points and $D(P)\le c_1\,n/\sqrt L$ that lies, after a similarity, in a number field
that is stable under complex conjugation and of degree at most $100W^2$, has a subset
with at least $c_0n$ points that admits a box of parameter $L^\delta$ and degree at most
$100W^2$. Here $L$ and $W$ are those of $P$.
\item[\textup{(P3)}] \emph{Improving a box.} For every $\theta<1$ there are $C_0$ and
$T_\theta$ such that every finite set $P\subset\C$ with $n$ points and
$D(P)\le\theta\,n/\sqrt L$ that admits a box of parameter $T$ and degree
$d\le(\log T)^3$, where $T_\theta\le T\le L^{\delta_0}$, has a subset with at least
$n\,(1-C_0/(\log T)^4)$ points that admits a box of parameter $\sqrt T$ and degree at
most $(\log\sqrt T)^3$.
\end{itemize}
\end{hypothesis}

In the proofs it is convenient to name the constants. The next statement introduces
the three assertions with parameters; it is notation and adds nothing to
Hypothesis~\ref{qr:hyp:P}, which says: \textup{(A)} holds; for every $\theta<1$ there
are $C_0$ and $T_\theta$ for which \textup{(C$[\theta,\delta_0,C_0,T_\theta]$)} holds;
and for every $c_1<1$ and $c_0<0.9$ there is $\delta\in(0,\delta_0/3)$ for which
\textup{(B$'[c_1,c_0,\delta]$)} holds.

\begin{hypothesis}[The assertions with named constants]\label{qr:hyp:BC}
Let $c_1,c_0,\delta,\theta,\delta_0,C_0,T_\theta$ be positive constants.
\begin{itemize}[leftmargin=3.4em,itemsep=2pt]
\item[\textup{(A)}] There is $n_A$ such that for every $n\ge n_A$ and every $n$-point
set $P\subset\C$ with $D(P)\le n/\sqrt{L}$, normalized so that $0,1\in P$, the field
$\Q(P)$ is a number field, stable under complex conjugation, of degree at most $100W^2$.
\item[\textup{(B$'[c_1,c_0,\delta]$)}] There is $n_1$ such that every $P$ with $n\ge n_1$
points and $D(P)\le c_1\,n/\sqrt L$ that lies, after a similarity, in a conjugation-stable
number field of degree at most $100W^2$, has a subset of size at least $c_0n$ admitting a
box of parameter $L^\delta$ and degree at most $100W^2$ \textup{(}with $L$, $W$ of the
original size\textup{)}.
\item[\textup{(C$[\theta,\delta_0,C_0,T_\theta]$)}] If $D(P)\le\theta\,n/\sqrt L$ and $P$
admits a box of parameter $T$ and degree $d\le(\log T)^3$ with
$T_\theta\le T\le L^{\delta_0}$, then a subset of size at least $n(1-C_0/(\log T)^4)$
admits a box of parameter $\sqrt T$ and degree at most $(\log\sqrt T)^3$.
\end{itemize}
We write \textup{(C$_\theta$)} for \textup{(C$[\theta,\delta_0,C_0,T_\theta]$)} when the
other constants are understood.
\end{hypothesis}

\begin{remark}[What Hypothesis~\ref{qr:hyp:P} rests on in \cite{Price}]
\label{qr:rem:readings}
\emph{The stated assertions of \cite{Price} do not give these constants.} Assertion
(P1) is Assertion~A of \cite{Price} as stated there. The manuscript states its
Assertion~B only along sequences with $D(P)=o(n/\sqrt L)$, for every $\delta>0$, with a
subset of size $\gg_\delta n$, and it states its Assertion~C under the hypothesis
$D(P)\le n/(2\sqrt L)$, with $\delta_0=10^{-13}$. The literal Assertion~B implies
\textup{(B$'[c_1,c_0,\delta]$)} for some $c_1=c_1(\delta)>0$ and $c_0=c_0(\delta)>0$ by a
formal argument (otherwise sets $P_j$ with $D(P_j)\le n_j/(j\sqrt{L_j})$ and no such
subset would form a sequence contradicting it), but these constants are not explicit.
With them and with $\theta=\frac12$, Theorem~\ref{qr:thm:B2} below holds for
$c<\min(c_1,c_0/2)$, a range that may contain no sets at all, and no rigidity statement
follows. Even the truth of the final bound $D(P)\ge c\,n/\sqrt{\log n}$ of \cite{Price}
would leave this open. Hypothesis~\ref{qr:hyp:P} is therefore \emph{not} a statement of
\cite{Price}. It is our reading of what the proofs in \cite{Price} give when the losses
are followed: Assertion~B at every fixed $c_1<1$ with retention $c_0<0.9$, and
Assertion~C at every fixed $\theta<1$.

\emph{Where the margins come from.} The following account combines our own readings of
\cite{Price} with the independent reading in the referee report \cite{chatgpt-report}, which
examined the same passages and agrees with ours; section numbers are those of
\cite{Price}, version~1.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{\textup{(P2)}, the distance hypothesis \textup{(}Sections 18 and
21\textup{)}.} In the proof of Assertion~B the hypothesis on distances is used only in
the form $D(P')\le n'/\sqrt{L'}$ for the current set $P'$: in applications of the
Cauchy--Schwarz inequality over lengths, in the number of colours, and in the number of
points on a line. The successive large subsets still have $(1-o(1))n$ points, so at
each relabelling $D(P')\sqrt{L'}/n'\le c_1n/n'<1$ for large $n$ when $c_1<1$ is fixed.
The hypothesis $D(P)=o(n/\sqrt L)$ serves only to preserve the inequality under these
passages, and a fixed margin does that as well; in particular the bound for bad pairs
in Section~21 and the temporary allowance in the degree are not affected.
\item \emph{\textup{(P2)}, the retention $0.9$ \textup{(}Section 25\textup{)}.} With the
parameters $a=\delta/100$, $R=L^a$, $\eta=a/10^5$ of Section~25, the passing pairs have
density $(1+o(1))\omega$ on every product of two sets that are not too small, the
preliminary exceptional pairs cost $o(\omega n^2)$, and the pairs with more than
$10\,\eta W$ hits are discarded. By the estimate for the sum of the hits and Markov's
inequality the discarded pairs are at most $(\frac1{10}+o(1))\,\omega n^2$. So a
proportion at least $0.9-o(1)$ of the passing pairs is retained.
\item \emph{\textup{(P2)}, from retained pairs to points \textup{(}Section
22\textup{)}.} This is the step where a hidden constant could spoil the conclusion.
Proposition~22.1 of \cite{Price}, as stated, yields a subset of size $\gg n$; its
stronger alternative carries a further small-loss hypothesis. What is needed is the
following refinement, read from its proof: the retained passing pairs outside the
relation $E$ that the proof constructs number $o(\omega n^2)$; the relation $E$ is a
disjoint union of products of label classes; the products with one small side
contribute $o(\omega n^2)$; and on the other products the upper bound
$(1+o(1))\omega$ for the density of passing pairs holds uniformly, so that
\[
   (0.9-o(1))\,\omega n^2\ \le\ (1+o(1))\,\omega\,|E| ,
\]
with no error multiplied by the number of labels. A point with at least the average
number of partners in $E$ then has at least $(0.9-o(1))n$ partners, and these form the
set that is put in a box, of parameter within the allowance $L^\delta$. The leading
coefficient one in this passage, that is, the uniform density $(1+o(1))\omega$ on large
products, is essential: a bound $C\omega$ with $C>1$ would give $c_0=0.9/C$.
\item \emph{\textup{(P3)} \textup{(}Sections 28 to 32\textup{)}.} In the proof of
Assertion~C the hypothesis $D(P)\le n/(2\sqrt L)$ is used only as $D(P)\le n/\sqrt L$
for the current set. The reduction of the degree and the deletion leave
$n'\ge n(1-O((\log T)^{-12}))$ points, and the factor $2$ is consumed once, in the
relabelling after this deletion; for a fixed $\theta<1$ one has $\theta n/n'<1$ as soon
as $T\ge T_\theta$, and the rest of the argument is unchanged.
\end{enumerate}
\emph{Status.} These are assertions about the proofs of an unrefereed manuscript. Neither
we nor the referee verified the proof of \cite{Price}; the readings above say only that,
if the estimates in \cite{Price} are valid, they give the constants of
Hypothesis~\ref{qr:hyp:P}. Theorem~\ref{qr:thm:introC} is conditional on
Hypothesis~\ref{qr:hyp:P} as stated, and on nothing else from \cite{Price}.

\emph{Retention closer to one.} The cutoff $10\,\eta W$ in \textup{(b)} is tied to other
parameters of Section~25, so the constant $10$ cannot simply be enlarged. The referee
report \cite{chatgpt-report} proposes a retuning of those parameters that would give every
retention $c_0<1$, and hence Theorem~\ref{qr:thm:introC} for every $c<\csq$; we have not
verified this suggestion and do not use it. Goel's theorem
(Hypothesis~\ref{qr:hyp:G}), if correct, gives the same conclusion
(Theorem~\ref{qr:thm:introD}). Goel \cite{Goel} carries out versions of the steps above
in detail, with a constant $C\ge1$ in place of $c_1$ and $\theta$ (his
Propositions~3.9 and~4.5). The constants that he states for the first box (a proportion
$\frac15$ in his Proposition~3.9, and $\frac1{10}$ in the proof of his Theorem~4.10) are
introduced with the words ``one may take'' and are not optimised, so they neither
confirm nor contradict reading \textup{(b)}; he recovers the proportion $1-\varepsilon$
afterwards, in his Theorems~5.2 and~6.1.
\end{remark}

\subsection{The circumcentre lemma}

\begin{lemma}[Circumcentre lemma]\label{qr:lem:circum}
Let $K_0\subset\C$ be a number field of degree $d$ stable under complex conjugation
$\tau$, $\fa$ a fractional ideal, and $R_\sigma>0$ radii, equal at conjugate embeddings,
with $\prod_\sigma R_\sigma\le n\,e^TN\fa$. Let $s_1,s_2,s_3\in K_0$ be non-collinear points
with $|\sigma s_i|\le R_\sigma$ for all $\sigma$ and $m_is_i\in\fa$ for integers
$1\le m_i\le e^T$. Let $x\in\C$ be their circumcentre and $z=x-s_1$. Then $z\in K_0$, and
\[
   mz\in\fa\ \text{ for an integer }\ 1\le m\le8^de^{(6d+5)T}n^2,\qquad
   |\sigma z|\le2\cdot8^de^{(6d+2)T}n^2\,R_\sigma\ \text{ for all }\sigma .
\]
\end{lemma}
\begin{proof}
Put $a=s_2-s_1$, $b=s_3-s_1$. The conditions $|z|^2=|z-a|^2=|z-b|^2$ read
$z\,\tau(a)+\tau(z)\,a=a\,\tau(a)$ and the same with $b$, whence
\[
   z=\frac{a\,b\,\tau(a-b)}{\Delta},\qquad \Delta=\tau(a)\,b-a\,\tau(b)\ne0 .
\]
Let $M=m_1m_2m_3\le e^{3T}$, so $Ma,Mb\in\fa$, and let $\fb=\fa\,\tau(\fa)$, with
$N\fb=(N\fa)^2$. Then $M^3ab\,\tau(a-b)\in\fa\fb$ and $M^2\Delta\in\fb$, so
$(M^2\Delta)=\fb\fd$ with an integral ideal $\fd$, and $z\in M^{-1}\fa\fd^{-1}$, whence
$(M\,N\fd)\,z\in\fa$. For an embedding $\sigma$ we have
$|\sigma(\tau s)|=|(\sigma\tau)(s)|\le R_{\sigma\tau}$, hence
$|\sigma\Delta|\le8R_\sigma R_{\sigma\tau}$; and
$\prod_\sigma R_\sigma R_{\sigma\tau}=(\prod_\sigma R_\sigma)^2$ because
$\sigma\mapsto\sigma\tau$ permutes the embeddings. So
\[
  N\fd=\frac{M^{2d}\prod_\sigma|\sigma\Delta|}{(N\fa)^2}
  \le\frac{e^{6dT}8^d(\prod_\sigma R_\sigma)^2}{(N\fa)^2}\le8^de^{(6d+2)T}n^2 ,
\]
which gives $m=M\,N\fd\le8^de^{(6d+5)T}n^2$. For the sizes, $N\fd\ge1$ gives
$\prod_\sigma|\sigma\Delta|\ge M^{-2d}(N\fa)^2$, and dividing by the upper bounds at the
other embeddings,
\[
   |\sigma\Delta|\ \ge\ \frac{M^{-2d}(N\fa)^2\,R_\sigma R_{\sigma\tau}}
   {8^{d-1}(\prod_{\sigma'}R_{\sigma'})^2}\ \ge\
   8^{1-d}e^{-(6d+2)T}n^{-2}\,R_\sigma R_{\sigma\tau},
\]
while $|\sigma(ab\,\tau(a-b))|\le16R_\sigma^2R_{\sigma\tau}$. Divide.
\end{proof}

Note that $\sigma\tau$ is in general not the complex conjugate of $\sigma$ (it is, for CM
fields), so the bound for $\sigma(\tau s)$ must use $R_{\sigma\tau}$.

\subsection{Theorem B2}

\begin{theorem}[Bounded box and bounded degree]\label{qr:thm:B2}
Assume \textup{(A)}, \textup{(B$'[c_1,c_0,\delta]$)} and
\textup{(C$[\theta,\delta_0,C_0,T_\theta]$)} of Hypothesis~\ref{qr:hyp:BC}, with
$\delta<\delta_0/3$.
Let $0<c\le\min(c_1,1)$ with $c<\theta c_0$, and let $0<s\le1-c/(\theta c_0)$. Then there
are $T_*$, depending only on $s$, $C_0$, $T_\theta$, and $n_0$, such that every planar set
$P$ with $n\ge n_0$ points and $D(P)\le c\,n/\sqrt{\log 2n}$ satisfies:
\begin{enumerate}[leftmargin=2.2em,itemsep=2pt]
\item There is $S\subseteq P$ with $|S|\ge(1-s)\,c_0\,n$ that admits a box of parameter
$T_*$ and degree at most $(\log T_*)^3$; call its field $K_0$, its ideal $\fa$, its radii
$R_\sigma$ and its similarity $\varphi$.
\item $K(P)=K(S)$ is a subfield of $K_0$. Hence $[K(P):\Q]\le(\log T_*)^3$,
$|\disc K(P)|\le e^{T_*}$, and $K(P)$ belongs to a finite set of subfields of $\C$ that
depends only on $T_*$. Moreover $\varphi(P)\subset K_0$.
\item For every $x\in P\setminus S$ there is $s_1\in S$ such that
$z=\varphi(x)-\varphi(s_1)$ satisfies $mz\in\fa$ for an integer
$1\le m\le8^de^{(6d+5)T_*}n^2$ and
$|\sigma z|\le2\cdot8^de^{(6d+2)T_*}n^2R_\sigma$ for all $\sigma$, where $d=[K_0:\Q]$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Order of the choices.} The constants $c_1,c_0,\delta,\theta,\delta_0,C_0,T_\theta$,
$c$ and $s$ are fixed. First choose $T_*\ge\max(T_\theta,e)$ with
$\frac{16}{15}C_0/(\log T_*)^4\le s$; it depends on $s$, $C_0$ and $T_\theta$ only. Only
then is $n$ taken large: all conditions ``$n$ large'' below are of the form
$n\ge n_0(T_*,c_0,\delta,\delta_0)$. The field of the box varies with $P$ and with the
step of the iteration, and no uniformity in the field is needed, because
\textup{(B$'$)} and \textup{(C)} are assumed for all sets and all boxes with the stated
parameters.

\emph{Step 0.} Since $c\le1$, (A) puts $P$ in a conjugation-stable number field of degree
at most $100W^2$. Since $c\le c_1$, (B$'$) gives $P_0\subseteq P$ with
$n'_0=|P_0|\ge c_0n$ in a box of parameter $L^\delta$ and degree at most $100W^2$. Put
$T_0=(\log 2n'_0)^{\delta_0/2}$. For large $n$ we have $L^\delta\le T_0$ (because
$\delta<\delta_0/3$ and $n'_0\ge c_0n$), so the parameter may be enlarged to $T_0$; also
$100W^2\le(\log T_0)^3$ and $T_0>T_*$.

\emph{Step 1 (iteration).} Let $T_i=T_0^{2^{-i}}$ and let $j\ge1$ be the first index with
$T_j\le T_*$. We claim that for $0\le i\le j$ there is $P_i\subseteq P_0$ with a box of
parameter $T_i$ and degree at most $(\log T_i)^3$, and
\[
   n_i=|P_i|\ \ge\ n'_0\Big(1-\sum_{l<i}\frac{C_0}{(\log T_l)^4}\Big).
\]
For every $l<j$ we have $T_l>T_*$, and $\log T_{j-1-m}=2^m\log T_{j-1}>2^m\log T_*$, so
\[
   \sum_{l<j}\frac{C_0}{(\log T_l)^4}\le\frac{C_0}{(\log T_*)^4}\sum_{m\ge0}2^{-4m}
   =\frac{16}{15}\cdot\frac{C_0}{(\log T_*)^4}\le s .
\]
Hence $n_i\ge(1-s)n'_0\ge\alpha n$ throughout, where $\alpha=(1-s)c_0$; the hypothesis
on $s$ says $c/\alpha\le\theta$. Suppose the claim holds for some $i<j$,
and write $L_i=\log 2n_i\le L$. Then
\[
   D(P_i)\le D(P)\le\frac{c\,n}{\sqrt L}\le\frac{c}{c_0(1-s)}\cdot\frac{n_i}{\sqrt{L_i}}
   \le\theta\,\frac{n_i}{\sqrt{L_i}},
\]
the last step being the condition $s\le1-c/(\theta c_0)$. Also
$T_\theta\le T_*<T_i\le T_0=(\log 2n'_0)^{\delta_0/2}\le(\log 2n_i)^{\delta_0}$ for large
$n$, since $n_i\ge(1-s)n'_0$. So (C) applies to $P_i$ and yields $P_{i+1}$ with parameter
$\sqrt{T_i}=T_{i+1}$, degree at most $(\log T_{i+1})^3$ and
$n_{i+1}\ge n_i(1-C_0/(\log T_i)^4)$, which gives the claim for $i+1$ (the product of the
factors is at least one minus the sum). Put $S=P_j$. Its parameter $T_j\le T_*$ may be
enlarged to $T_*$, its degree is at most $(\log T_j)^3\le(\log T_*)^3$, and
$|S|\ge(1-s)c_0n$. This is 1.

\emph{Step 2.} $|S|\ge(1-s)c_0n\ge(c/\theta)n>2c\,n/\sqrt L\ge2D(P)$ as soon as
$\sqrt L>2\theta$. By Theorem~\ref{qr:thm:robust}(b), $K(P)=K(S)$. The field $K(S)$ is
generated by ratios of differences of points of $S$ and their conjugates
(Lemma~\ref{qr:lem:invariance}); computed in box coordinates these lie in $K_0$, which is
stable under conjugation. So $K(P)=K(S)\subseteq K_0$. For $x\in P$ and $a\ne b$ in $S$,
the ratio $(x-a)/(b-a)$ lies in $K(P)\subseteq K_0$ and is unchanged by $\varphi$, so
$\varphi(x)=\varphi(a)+\frac{x-a}{b-a}(\varphi(b)-\varphi(a))\in K_0$. For a subfield
$E\subseteq K_0$, $|\disc K_0|=|\disc E|^{[K_0:E]}\cdot N(\fd_{K_0/E})\ge|\disc E|$, so
$|\disc K(P)|\le e^{T_*}$, and by the Hermite--Minkowski theorem there are finitely many
number fields, hence finitely many subfields of $\C$, with discriminant bounded by
$e^{T_*}$. This is 2.

\emph{Step 3.} Let $x\in P\setminus S$. By Theorem~\ref{qr:thm:robust}(b), $x$ is the
circumcentre of three points of $S$; apply Lemma~\ref{qr:lem:circum} in box coordinates with
$T=T_*$ and $|S|\le n$.
\end{proof}

\begin{remark}\label{qr:rem:B2}
(1) $T_*\to\infty$ as $c\to\theta c_0$. The free parameter $s$ records that the subset
has proportion $(1-s)c_0$, not merely $c/\theta$.
(2) Hypothesis (A) can be weakened to any degree bound of the form $(\log L)^{O(1)}$ that
(B$'$) accepts. (3) Item~3 is weak: it gives, for the points outside $S$, denominators and
conjugates bounded by a power of $n$ instead of a constant. We do not see how to get a
bounded parameter for every point by an equidistance argument, because the circumcentre
formula divides by $\Delta$. (4) Goel's Theorem~5.2 \cite{Goel} is much stronger than item~3: it bounds the product of
the denominator and the height of every point by $O(\sqrt{\log n})$.
\end{remark}

\subsection{Goel's structure theorem}\label{qr:sub:goel}

We quote the theorem of \cite{Goel} that Theorem~\ref{qr:thm:introD} uses. In
\cite{Goel}, $L=\log(2n)$ as here, and the finite set $\mathcal K_C$ is introduced in
his Theorem~4.10.

\begin{hypothesis}[Theorem~6.1 of Goel \cite{Goel}, with the list of fields of his
Theorem~4.10]\label{qr:hyp:G}
For every $C\ge1$ there is a finite set $\mathcal K_C$ of number fields $K\subset\C$,
each stable under complex conjugation and not contained in $\R$, and for every $C\ge1$
and $\varepsilon\in(0,\frac12]$ there are $n_2=n_2(C,\varepsilon)$ and
$M_\varepsilon=M_\varepsilon(C)$ such that the following holds for $n\ge n_2$. If
$|P|=n$ and $D(P)\le C\,n/\sqrt{\log 2n}$, then there are a field $K\in\mathcal K_C$,
of degree $d=[K:\Q]$, and a direct similarity $\varphi$ of $\C$ such that at least
$(1-\varepsilon)n$ points $z$ of $P$ satisfy
\[
   \varphi(z)\in\cO_K\qquad\text{and}\qquad|\sigma\varphi(z)|\le M_\varepsilon\,n^{1/d}
   \quad\text{for every embedding }\sigma:K\to\C .
\]
\end{hypothesis}

Goel's statement adds that $K$ is the field of his Theorem~4.10 and does not depend on
$\varepsilon$; we do not need this. Three further results of \cite{Goel} are relevant
here, and none of them is used in our proofs. His Theorem~4.10(1) is the same statement
for a proportion $c_1(C)>0$ of the points. His Theorem~5.2 says that, in the coordinates
of Theorem~4.10, every point of $P$ lies in $K$; we obtain this from field robustness
(Theorem~\ref{qr:thm:robust}). His Theorem~7.1 is a converse: for every such $K$ and
$M\ge1$ the set $B_K(N,M)=\{x\in\cO_K:|\sigma x|\le MN^{1/d}\ \text{for all }\sigma\}$
has about $N$ points, and each of its subsets has $O_{K,M}(N/\sqrt{\log N})$ distances;
his Example~7.5 is the case $K=\Q(\zeta_5)$. In our notation $B_K(N,M)$ is the model set
$M(\cO_K,R)$ with all radii equal to $MN^{1/d}$, and the sharp form of his converse for
dense subsets is Theorem~\ref{qr:thm:introA}: such subsets have at least
$(\kappa_K-o(1))\,|S|/\sqrt{\log|S|}$ distances, and subsets of positive density with
$(\kappa_K+o(1))\,|S|/\sqrt{\log|S|}$ distances exist. For $\Q(\zeta_5)$ the constant is
$1.8085$ \cite[Table~1]{norms}.

\begin{lemma}[Goel's box is a dense subset of a model set]\label{qr:lem:goelbox}
Assume Hypothesis~\ref{qr:hyp:G}, and let $C\ge1$ and $\varepsilon\in(0,\frac12]$. Let
$P$ be a planar set with $n\ge n_2(C,\varepsilon)$ points and
$D(P)\le C\,n/\sqrt{\log 2n}$, and let $K$, $d$, $\varphi$ be as in the hypothesis and
$S\subseteq P$ the set of the points $z$ with the two displayed properties. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item $|S|\ge(1-\varepsilon)n$, and $\varphi(S)\subseteq M(\cO_K,R)$ with
$R_\sigma=M_\varepsilon n^{1/d}$ for all $\sigma$;
\item $|S|\ge\delta'\prod_\sigma R_\sigma/N\cO_K$ with
$\delta'=(1-\varepsilon)M_\varepsilon^{-d}$;
\item $S$ admits a box, in the sense of Definition~\ref{qr:def:box}, with field $K$,
ideal $\cO_K$, radii $R$, similarity $\varphi$, and parameter
$T=\max(\log|\disc K|,\ d\log M_\varepsilon+\log2)$.
\end{enumerate}
The triple $(K,\delta',T)$ belongs to a finite set that depends only on $C$ and
$\varepsilon$.
\end{lemma}
\begin{proof}
(a) is the hypothesis; the radii are all equal, in particular equal at conjugate
embeddings. (b) There are $d$ embeddings, so $\prod_\sigma R_\sigma=M_\varepsilon^dn$,
and $N\cO_K=1$; hence $\delta'\prod_\sigma R_\sigma=(1-\varepsilon)n\le|S|$. (c) The field
$K$ is stable under conjugation, the points of $\varphi(S)$ lie in $\cO_K$, so the
integers $m_z=1$ serve, and $\prod_\sigma R_\sigma=M_\varepsilon^dn\le2M_\varepsilon^d|S|
\le|S|e^T$ because $|S|\ge n/2$. Finally $K$ ranges over the finite set $\mathcal K_C$,
and $\delta'$ and $T$ are functions of $K$, $\varepsilon$ and $M_\varepsilon(C)$.
\end{proof}
\section{The constants \texorpdfstring{$\kappa_K$}{kappa K}}\label{qr:sec:constants}

In this section $K\subset\C$ is a number field that is stable under complex conjugation
and not real, of signature $(e,l,s)$, with $F=K\cap\R$, and $\fa$ is a fractional ideal
of $K$. We recall the constants of \cite{norms}, state what we use from that paper, and
put the dense-subset theorem of Section~\ref{nc:sec:dense} in the form in which
Section~\ref{qr:sec:main} uses it.

\subsection{The constant}\label{qr:sub:kappa}

With $r$, $\fd$, $\chi$, $E$, $\rho_F$ as in Section~\ref{qr:sub:results} let
\begin{equation}\label{qr:eq:mK}
  \beta_K=2^{1-r}\sqrt{\frac{L(1,\chi)\,E}{\pi\,\rho_F}},\qquad
  m_K=\beta_K\Big(\frac2\pi\Big)^{e}\Big(\frac12\Big)^{l}
  \Big(\frac1{2\pi}\Big)^{s}\sqrt{|d_F|\,N\fd},
\end{equation}
and
\begin{equation}\label{qr:eq:kappaK}
   \kappa_K\ =\ 2^l\,6^s\,m_K\ =\ \beta_K\Big(\frac2\pi\Big)^{e}\Big(\frac3\pi\Big)^{s}
   \sqrt{|d_F|\,N\fd}\ ,
\end{equation}
as in \cite[(2.1)]{norms}. This is the constant \eqref{qr:eq:kappaintro}.
For a CM field $l=s=0$, $e=g=[F:\Q]$, and we also write $c_K=\kappa_K=m_K$.

The number $\beta_K$ is the density of relative norms: among the elements of the lattice
$\fn_0=N_{K/F}\fa$ in a large cell of $\FR$, a proportion $(\beta_K+o(1))/\sqrt{\log x}$
are relative norms of elements of $\fa$, and these are equidistributed in residue classes
with respect to the local norm measures, independently of the signs at the Lorentzian
places and the arguments at the complex places. This is the count of norms by type
\cite[Theorem~5.1]{norms}, which we use in Section~\ref{nc:sec:dense}. For CM fields and boxes it is
a theorem of Landau's type: for $X\in\R^g_{>0}$ and $x=\prod_jX_j$ the number $A_\fa(X)$
of relative norms $N(z)$, $z\in\fa$, with $0<\sigma_j N(z)\le X_j$ for all $j$ satisfies
\begin{equation}\label{qr:eq:A}
  A_\fa(X)=(\beta_K+o(1))\,\frac{x}{\sqrt{d_F}\;N\fa\;\sqrt{\log x}}
\end{equation}
uniformly in $X$ \cite[Corollary~5.14]{norms}. For $g=1$ this is Bernays's theorem
\cite{bernays}. The geometric factors in \eqref{qr:eq:kappaK} are the sharp constants of
two-set inequalities for the norm map at the places of $F$: $4/\pi$ at a Euclidean place,
$1$ at a Lorentzian place and $6/\pi$ at a complex place \cite[Theorem~4.2]{norms}. The norm
Kneser inequality \cite[Theorem~4.8]{norms} combines them with the finite places.

\subsection{Model sets and diamonds}

The number of distances of a set $S\subset\fa$ is the number of relative norms of the
nonzero elements of $S-S$, by \eqref{nc:eq:DS}. So the counts of norms of differences in
\cite[Section~6]{norms} are counts of distances.

\begin{theorem}[Distances of model sets of CM fields; {\cite[Theorem~6.2]{norms}}]\label{qr:thm:B}
Let $K$ be a CM field of degree $2g$ and $\fa$ a fractional ideal.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=1pt]
\item Let $n=|M(\fa,R)|$. As $\prod_jR_j\to\infty$, uniformly in $R$,
\[
  n=(1+o(1))\,\frac{(2\pi)^g\prod_jR_j^2}{\sqrt{|d_K|}\,N\fa},\qquad
  D(M(\fa,R))=(c_K+o(1))\,\frac{n}{\sqrt{\log n}} .
\]
\item The same holds for the sets $M_t=\{z\in\fa:(\sigma_jz)_j\in t\cW\}$, $t\to\infty$, for
every compact convex window $\cW\subset\C^g$ with nonempty interior that is invariant under
$(w_j)\mapsto(e^{i\theta_j}w_j)$.
\end{enumerate}
\end{theorem}

For a field that is not CM the full box is not extremal. The diamond subsets
$S^\diamond(\fa,R)$ of Section~\ref{nc:sub:sharp} have density $2^{-l}6^{-s}$ in $M(\fa,R)$,
and by Proposition~\ref{nc:prop:D}
\[
   D(S^\diamond)=(\kappa_K+o(1))\frac{|S^\diamond|}{\sqrt{\log|S^\diamond|}},\qquad
   D(M(\fa,R))=(4^l16^sm_K+o(1))\frac{|M(\fa,R)|}{\sqrt{\log|M(\fa,R)|}};
\]
the upper bounds are \cite[Theorem~6.5]{norms} and the lower bounds come from
Section~\ref{nc:sec:dense}.

\subsection{The gap}\label{qr:sub:gap0}

\begin{theorem}[The gap; {\cite[Theorem~7.1]{norms}}]\label{qr:thm:gap}
Let $K\subset\C$ be a number field that is stable under complex conjugation and not
real.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item $\kappa_{\Q(\sqrt{-3})}=\ctri$ and $\kappa_{\Q(i)}=\csq$.
\item If $K$ is a CM field other than $\Q(\sqrt{-3})$ and $\Q(i)$, then
$\kappa_K=c_K\ge1.066$.
\item If $K$ is not a CM field, then $\kappa_K^2\ge1.307$, so $\kappa_K>1.143$.
\end{enumerate}
In particular Theorem~\ref{qr:thm:introB} holds, and $\kappa_K\ge\ctri$ for every $K$, with
equality only for $K=\Q(\sqrt{-3})$.
\end{theorem}

For imaginary quadratic fields, part (b) and the ranking of the fields are due to Moree
and Osburn \cite{moree-osburn}. The smallest value of $\kappa_K$ after $\csq$ that is known
is $c_{\Q(\sqrt{-7})}=1.2207$; values for other fields are tabulated in
\cite[Table~1]{norms}. The enclosures \eqref{qr:eq:enclosures} of
$\ctri$ and $\csq$ are certified by the script \gfile{arithmetic-rigidity/v3/anc/constants.py}{anc/constants.py}.

\subsection{The statement \texorpdfstring{$\mathrm{MS}^*$}{MS*}}

\begin{definition}\label{qr:def:MSstar}
Let $K_0\subset\C$ be a number field that is stable under complex conjugation and not
contained in $\R$, and let $\kappa>0$. \textbf{$\mathrm{MS}^*(K_0,\kappa)$} is the
statement: for every fractional ideal $\fa$ of $K_0$ and every $\delta'>0$ there is $n_1$
such that for all radii $(R_\sigma)_\sigma$, equal at conjugate embeddings, and all sets
\[
   S\subseteq M(\fa,R)\qquad\text{with}\qquad
   |S|\ \ge\ \max\Big(n_1,\ \delta'\,\frac{\prod_\sigma R_\sigma}{N\fa}\Big),
\]
one has $D(S)\ge\kappa\,|S|/\sqrt{\log|S|}$. \textbf{$\mathrm{MS}^*(\kappa_0)$} is the
statement that $\mathrm{MS}^*(K_0,\kappa_0)$ holds for every such field
$K_0\ne\Q(\sqrt{-3})$.
\end{definition}

The statement is invariant under $\fa\mapsto\alpha\fa$, $\alpha\in K_0^\times$, since
$z\mapsto\alpha z$ is a similarity and $\prod_\sigma|\sigma\alpha|R_\sigma/N(\alpha\fa)=
\prod_\sigma R_\sigma/N\fa$. So $n_1$ may be taken to depend only on $K_0$, the ideal
class of $\fa$, $\delta'$ and $\kappa$; we write $n_1(K_0,[\fa],\delta',\kappa)$.

\begin{theorem}[Dense subsets of model sets, all fields]\label{qr:thm:MSall}
Let $K_0\subset\C$ be a number field that is stable under complex conjugation and not
real. Then $\mathrm{MS}^*(K_0,\kappa)$ holds for every $\kappa<\kappa_{K_0}$, and it
fails for every $\kappa>\kappa_{K_0}$. In particular Theorem~\ref{qr:thm:introA} holds.
\end{theorem}

\begin{proof}
Let $\fa$, $\delta'$ and $\kappa<\kappa_{K_0}$ be given, and put
$\tau_0=1-\kappa/\kappa_{K_0}$. Theorem~\ref{nc:thm:main} gives
$D(S)\ge(1-\tau_0)\kappa_{K_0}|S|/\sqrt{\log|S|}$ for all $S\subseteq M(\fa,R)$ with
$|S|\ge\max(n_1,\delta\,\vol\sB(R)/\covol(\fa))$. Here
$\vol\sB(R)=\pi^{e+2s}4^l\prod_\sigma R_\sigma$ (a disc at each Euclidean place, two
intervals at each Lorentzian place, two discs at each complex place) and
$\covol(\fa)=2^{-e-2s}\sqrt{|d_{K_0}|}\,N\fa$. Apply the theorem with
$\delta=\delta'\sqrt{|d_{K_0}|}\,(2\pi)^{-e-2s}4^{-l}$.

\emph{Sharpness.} Let $\kappa>\kappa_{K_0}$ and take $\fa=\cO_{K_0}$ and all radii equal
to $\varrho\to\infty$. If $K_0$ is CM, then by Theorem~\ref{qr:thm:B}(a) the set
$S=M(\fa,R)$ has $|S|\sim(2\pi)^g\prod_\sigma R_\sigma/(\sqrt{|d_{K_0}|}N\fa)$ and
$D(S)=(c_{K_0}+o(1))\,|S|/\sqrt{\log|S|}<\kappa|S|/\sqrt{\log|S|}$ for large $\varrho$.
If $K_0$ is not CM, the diamond subsets $S^\diamond(\fa,R)$ of Proposition~\ref{nc:prop:D}
have $|S^\diamond|\sim2^{-l}6^{-s}|M(\fa,R)|$, hence at least a fixed positive multiple of
$\prod_\sigma R_\sigma/N\fa$ points, and
$D(S^\diamond)=(\kappa_{K_0}+o(1))\,|S^\diamond|/\sqrt{\log|S^\diamond|}$. In both cases
$\mathrm{MS}^*(K_0,\kappa)$ fails for a suitable $\delta'$.

\emph{Theorem~\ref{qr:thm:introA}.} Its first assertion is
$\mathrm{MS}^*(K,(1-\tau)\kappa_K)$ with $\delta'=\delta$, together with the remark after
Definition~\ref{qr:def:MSstar}; its second assertion was just proved for arbitrary
ideals $\fa$ and radii, by the same two references.
\end{proof}

\begin{corollary}\label{qr:cor:MSstarCM}
For every $\kappa_0<\csq$ the statement $\mathrm{MS}^*(\kappa_0)$ holds, and for every
$\kappa_0>\csq$ it fails.
\end{corollary}

\begin{proof}
By Theorem~\ref{qr:thm:gap}, $\kappa_{K_0}\ge\csq$ for every $K_0\ne\Q(\sqrt{-3})$, with
equality for $\Q(i)$; apply Theorem~\ref{qr:thm:MSall}.
\end{proof}
\section{Dense subsets of model sets}\label{nc:sec:dense}

This section proves the lower bound of Theorem~\ref{qr:thm:introA}. In the notation of
Section~\ref{qr:sec:constants} it reads as follows.

\begin{theorem}[Dense subsets, with the sharp constant]\label{nc:thm:main}
Let $K\subset\C$ be a number field, stable under complex conjugation and not real, of
signature $(e,l,s)$, let $\fa$ be a fractional ideal of $K$, $\delta>0$ and
$\tau_0\in(0,1)$. There is $n_1=n_1(K,[\fa],\delta,\tau_0)$, depending on $\fa$ only
through its ideal class, such that for all radii $R$ and all sets
\[
   S\subseteq M(\fa,R)\qquad\text{with}\qquad
   |S|\ \ge\ \max\Bigl(n_1,\ \delta\,\frac{\vol\sB(R)}{\covol(\fa)}\Bigr)
\]
one has
\[
   D(S)\ \ge\ (1-\tau_0)\,\kappa_K\,\frac{|S|}{\sqrt{\log|S|}} .
\]
The number $n_1$ is not effective.
\end{theorem}

Here $\sB(R)\subset\KR$ is the window of $M(\fa,R)$ and $\covol(\fa)$ the covolume of
$\fa$ in $\KR$ (Section~\ref{nc:sub:dset}); the quotient is asymptotic to $|M(\fa,R)|$ when
all $R_\sigma$ are large. No condition is put on the shape of $R$.

\subsection{The idea, for the Gaussian integers}\label{nc:sub:idea}

We explain the proof for $\cO=\Z[i]$, where $\kappa_{\Q(i)}=\csq$; the general case has the
same structure. Let $S\subset\Z[i]$ lie in the disc of radius $R$, with $|S|\ge\delta\pi
R^2$, and put $X=4R^2$. Let $\Phi_n=\{d\in\Z[i]:N(d)=n\}$ and $r(n)=|\Phi_n|$. A positive
integer $n$ is a squared distance of $S$ if and only if
\[
T_n:=\#\{(z,z')\in S^2:\ N(z-z')=n\}=\sum_{d\in\Phi_n}(1_S*1_{-S})(d)
=\int_{\C/\Z[i]}|\widehat{1_S}(\theta)|^2\,S_n(\theta)\,d\theta
\]
is positive, where $S_n(\theta)=\sum_{d\in\Phi_n}e(\re(\theta\conj d))$. Let $\cN(X)$ be the
number of sums of two squares up to $X$. We must show that $T_n>0$ for at least
$(|S|/\pi R^2-o(1))\,\cN(X)$ values of $n\le X$; by Landau's theorem this is the claim.

\emph{Smoothing.} Let $\mu$ be the uniform probability measure on the points of $M\Z[i]$
in a square of side $\eta R$, and $F=1_S*\mu$. Then $0\le F\le1$ and
$T_n=\sum_{d\in\Phi_n}(F*\tilde F)(d)+\int|\widehat{1_S}|^2(1-|\hat\mu|^2)S_n$. The factor
$1-|\hat\mu|^2$ lies in $[0,1]$, and it is small on the major arcs (frequencies close to
Gaussian rationals of small height) once $M$ is divisible by the small heights and $\eta$
is small.

\emph{Minor arcs.} Since $\int|\widehat{1_S}|^2=|S|$, a bound for $\sum_{n\le
X}|S_n(\theta)|/r(n)$ that is uniform in $\theta$ off the major arcs bounds the contribution
of the minor arcs. That bound is \cite[Theorem~7.2]{circles}: for every frequency away
from the rationals of small height, the lattice points on almost every circle of squared
radius at most $X$ are equidistributed against the additive character of that frequency.
Uniformity in $\theta$ is essential, because $|\widehat{1_S}|^2$ may be concentrated at a
single minor frequency.

\emph{Major arcs.} The main term $\sum_{d\in\Phi_n}(F*\tilde F)(d)$ involves only the
position $d/R$ and the class of $d$ modulo $M$. By Proposition~\ref{nc:prop:F}, for almost
all $n$ it is $r(n)$ times the integral of $F*\tilde F$ over the fibre of the norm map
through the \emph{type} $(n/R^2,\ n\bmod M^\infty)$ of $n$.

\emph{The norm Kneser inequality.} The set of types at which this fibre integral is
positive is the image of the difference set of $\{F>0\}$ under the norm map. The norm
Kneser inequality of \cite{norms} bounds its measure from below by $\frac4\pi$ times the
measure of $\{F>0\}$. The types of the integers $n\le X$ that are norms are
equidistributed \cite{norms}, and this gives the count.

\emph{The limit object.} The argument as described is circular: positivity of the fibre
integral must be quantified by a constant $c_0$, the smoothing parameters $(M,\eta)$ must
be chosen in terms of the accuracy $\eps$ of the minor arc bound, which must be smaller
than $c_0$, and $c_0$ depends on $(M,\eta)$. The example $S=\fa\cap\{|z|\le R\}$ with an
ideal $\fa$ shows that the dependence is real. We break the circle by a compactness
argument: along a sequence of counterexamples the measures
$R^{-2}\sum_{z\in S}\delta_{(z/R,z)}$ converge on $\C\times\prod_p\cO_p$ to $F\,dm$ with a
measurable $F$ with values in $[0,1]$. The constant $c_0$ is read off from $F$ before
$\eps$ is chosen, and it survives smoothing at every sufficiently fine level because the
smoothed functions converge to $F$ in $L^2$. The order of the choices is
\[
F\ \to\ c_0\ \to\ \eps\ \to\ (Q,\sK)\ \to\ k\ \to\ i ,
\]
where $k$ is the smoothing level and $i$ the index in the sequence. The price is that
the threshold $n_1$ is ineffective.

In a general field three things change. The units of relative norm $1$ form a group
$U^1$ of rank $l+s$, so the fibres $\Phi_\nu$ are infinite; they are counted modulo
$U^1$, and the fibre sums are truncated to a box. Types with a small coordinate at a
place that is not Euclidean are discarded, which costs a set of small measure. And the
equidistribution of the fibres takes place on a compact group built from the norm one
torus divided by $U^1$, against an infinite Haar measure on a product of circles and
hyperbolas.

\subsection{The setting}\label{nc:sub:dset}

We use the notation of \cite[Section~4]{circles}, which is also that of
\cite{norms}, and recall what is needed. $K$, $F=K\cap\R$ and the signature $(e,l,s)$ are
as in Section~\ref{qr:sub:results}; $g=[F:\Q]=e+l+2s$ and $k=l+s$. For each place $\rho$ of
$F$ that is not Euclidean we fix the two embeddings $\sigma_\rho,\sigma'_\rho$ of $K$ above
it; $\tau$ is complex conjugation, the nontrivial automorphism of $K/F$.

\paragraph{Boxes.} $\KR=K\otimes_\Q\R$ and $\FR=F\otimes_\Q\R=\R^{e+l}\times\C^s$, with
Lebesgue measure. For radii $R=(R_\sigma)_\sigma$, equal at complex conjugate embeddings,
$\sB(R)=\{w\in\KR:|w_\sigma|\le R_\sigma\ \forall\sigma\}$ and $M(\fa,R)=\fa\cap\sB(R)$.
Let $X_\rho(R)=R_{\sigma_\rho}^2$ at Euclidean places and $R_{\sigma_\rho}R_{\sigma'_\rho}$
at the others, $x(R)=\prod_\rho X_\rho^{n_\rho}$, and $\sB_c=\sB((c,\dots,c))$.
Radii are \emph{balanced} if $c_K^{-1}\varrho\le R_\sigma\le c_K\varrho$ for all $\sigma$,
$\varrho=x(R)^{1/2g}$; by Dirichlet's unit theorem every $R$ is $\epsilon R'$ with
$\epsilon\in\cO_K^\times$ and $R'$ balanced, where $\epsilon R=(|\sigma\epsilon|R_\sigma)$
\cite[Section~4.3]{circles}. Multiplication by $\epsilon$ is a
similarity of the plane, so it preserves $D$, and it maps $M(\fa,R)$ onto
$M(\fa,\epsilon R)$.

\paragraph{Norms and types.} $\bN\colon\KR\to\FR$ is the norm at infinity:
$\bN(w)_\rho=|w_{\sigma_\rho}|^2$ at Euclidean places and $w_{\sigma_\rho}w_{\sigma'_\rho}$
at the others. Let $\fT_c=\bN(\sB_{\sqrt c})$, and for $\eta_0>0$ let $\fT_c^{\eta_0}$ be
the set of $t\in\fT_c$ with $|t_\rho|\ge\eta_0$ at every place that is not Euclidean. Let
$\FR^\circ$ be the set of $t\in\FR$ with $t_\rho>0$ at Euclidean places and $t_\rho\ne0$
at the others. Let $\fn_0=N_{K/F}\fa$; for $\nu\in\fn_0\setminus\{0\}$ let
$\fm_\nu=\nu\fn_0^{-1}$. Put
\[
  \cN_\fa=\{N(y):\ y\in\fa,\ y\ne0\},\qquad\Phi_\nu=\{d\in\fa:\ N(d)=\nu\},
  \qquad r_*(\nu)=|\Phi_\nu/U^1|,
\]
where $U^1=\{u\in\cO_K^\times:u\,\tau u=1\}$. The type of $\nu\in F^\times$ at scale $R$ is
$t_R(\nu)=(\rho(\nu)/X_\rho)_\rho\in\FR$, so that $t_R(N(d))=\bN(d/R)$ with
$d/R=(d_\sigma/R_\sigma)_\sigma$. We write $\sa(x)=x/\sqrt{\log x}$. Since
$|z-z'|^2=\rho_1(N(z-z'))$ for the identity place $\rho_1$, which is injective on $F$,
\begin{equation}\label{nc:eq:DS}
   D(S)=\#\{\nu\in\cN_\fa:\ \nu=N(z-z')\ \text{for some}\ z,z'\in S\}\qquad(S\subset\fa\ \text{finite}).
\end{equation}
Also
\begin{equation}\label{nc:eq:covolratio}
   \frac{\covol(\fa)}{\covol(\fn_0)}=2^{-e-s}\sqrt{|d_F|\,N\fd}.
\end{equation}

\paragraph{Units and positions.} $U^1$ has rank $k$, and is a discrete cocompact subgroup
of $K^1_\R=\{w\in\KR:\bN(w)=1\}$ \cite[Lemma~4.1]{circles}. Its image $\Lambda$ under
$\pos(u)=(\log|\sigma_\rho u|)_{\rho\ \text{not Euclidean}}$ is a lattice in $\R^k$, and
$\pos$ is $w_K$-to-one on $U^1$. An element $w\in\KR$ with $\bN(w)\in\FR^\circ$ is
\emph{reduced} if its position $p(w)=(\log|w_{\sigma_\rho}|-\frac12\log|\bN(w)_\rho|)_\rho$
has sup-norm at most a fixed constant $C_\Lambda$; every orbit $wU^1$ contains a reduced
element, and for reduced $w$
\begin{equation}\label{nc:eq:reducedsize}
  e^{-C_\Lambda}\sqrt{|\bN(w)_\rho|}\ \le\ |w_{\sigma_\rho}|,\,|w_{\sigma'_\rho}|\ \le\
  e^{C_\Lambda}\sqrt{|\bN(w)_\rho|}\qquad(\rho\ \text{not Euclidean}).
\end{equation}
By the orbit count \cite[Lemma~4.2]{circles}, for $c\ge1$, radii $R$ and $\nu\in\cN_\fa$
with $t_R(\nu)\in\fT_{c^2}^{\eta_0}$,
\begin{equation}\label{nc:eq:Lc}
  \#\bigl(\Phi_\nu\cap\sB(cR)\bigr)\le L_c(\eta_0)\,r_*(\nu),\qquad
  L_c(\eta_0)=w_K\,C'_\Lambda\bigl(1+\log(c^2/\eta_0)\bigr)^k .
\end{equation}

\paragraph{Fibres as sets of ideals.} Let $K^1=\{s\in K:s\,\tau s=1\}$, $\cJ$ the group of
fractional ideals $\fJ$ of $K$ with $N_{K/F}\fJ=(1)$, $\cP^1=\{(s):s\in K^1\}$ and
$\cG=\cJ/\cP^1$, a finite group. For a split prime $\fp$ of $F$ we write
$\fp\cO_K=\fP\,\tP$. We use from \cite[Lemma~5.1]{circles}: $K^1=\{\tau u/u:u\in
K^\times\}$; $\cJ$ is free abelian on the ideals $\tP/\fP$; $U^1$ acts freely on $\Phi_\nu$,
and if $d_0\in\Phi_\nu$ and $(a_\fp,b_\fp)$ are the exponents of $\fP,\tP$ in $(d_0)\fa^{-1}$,
then $dU^1\mapsto(d/d_0)$ is a bijection from $\Phi_\nu/U^1$ onto the set of
$\fJ=\prod_\fp(\tP/\fP)^{k_\fp}\in\cP^1$ with $-b_\fp\le k_\fp\le a_\fp$.

\paragraph{Pairing and major arcs.} For $\theta,z\in\KR$ let $\ip\theta z=\Tr_{\KR/\R}(\theta
z)$ and $e(t)=e^{2\pi it}$; $\fa^*$ is the dual lattice of $\fa$ and $\T_\fa=\KR/\fa^*$, with
its Haar probability measure. For $t\in K$ let $\ff_\fa(t)=\{x\in\cO_K:xt\in\fa^*\}$; the
positive integer $n=N\ff_\fa(t)$ satisfies $nt\in\fa^*$. The major arcs
$\fM_\fa(Q,\sK;R)$ are the $\theta\in\KR$ with $|\theta_\sigma-\sigma(t)|\le\sK/R_\sigma$ for
all $\sigma$, for some $t\in K$ with $N\ff_\fa(t)\le Q$
\cite[(4.2)]{circles}.

\paragraph{Lattice points.} We use the count \cite[Lemma~6.5]{circles}: a fractional
ideal $\fb$ has a fundamental parallelepiped of diameter at most $C(N\fb)^{1/2g}$, and for
balanced $R$ and $x_0\in\KR$ the number of points of $x_0+\fb$ in a convex body
$R\cdot\mathsf D$, where $\mathsf D$ lies between two balls of fixed radii, is
$\vol(R\cdot\mathsf D)/\covol(\fb)+O(\varrho^{2g-1}(N\fb)^{1/2g}/\covol(\fb))$. (The lemma
is stated for boxes; its proof uses only that the points within $t$ of the boundary of
the body fill a volume $O(\varrho^{2g-1}t)$, which holds for such convex bodies.)

\paragraph{Classical theorems.} Besides those used in \cite{norms} and \cite{circles},
this section uses: Hecke's theorem on $L$-functions of Gr\"ossencharacters of $K$ with
arbitrary infinity type, and the prime ideal theorem for them, (H) of
\cite[Section~4.5]{circles}; Hilbert's Theorem~90 for quadratic field
extensions (H90); weak approximation for $K$ (WA); the fact that a continuous character of a
closed subgroup of a locally compact abelian group extends to the group (P); and the
Stone--Weierstrass theorem on compact abelian groups (SW): finite linear combinations of
continuous characters are dense in the continuous functions. For (H) see Neukirch
\cite[Ch.~VII, \S6, \S8]{neukirch} and Lang \cite[Ch.~XIV, XV]{lang-ant}.

\subsection{Local fibres}\label{nc:sub:localfibres}

For a finite prime $v$ of $F$ let $F_v$, $\cO_v$, $q_v$ be the completion, its ring of
integers and the order of its residue field, $K_v=K\otimes_FF_v$, $\cO_{K,v}=\cO_K\otimes\cO_v$,
$\fa_v=\fa\otimes\cO_v=\alpha_v\cO_{K,v}$, $\fn_{0,v}=\fn_0\otimes\cO_v=N(\alpha_v)\cO_v$, and
$\cO^1_{K,v}=\{s\in\cO_{K,v}^\times:N(s)=1\}$. Let $\sn_v$ be the Haar measure of
$\fn_{0,v}$ restricted to $N(\fa_v)$ and normalised to mass $1$, as in
\cite[Definition~2.2]{norms}. For an integer $M\ge1$ let
$\ha_M=\prod_{v\mid M}\fa_v$, $\hnM=\prod_{v\mid M}\fn_{0,v}$ and $\sn_M=\prod_{v\mid M}\sn_v$.

\begin{lemma}\label{cm:lem:local}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $N(\fa_v)\setminus\{0\}$ is open in $\fn_{0,v}$, and $\sn_v(\{0\})=0$.
\item For $\delta\in N(\fa_v)\setminus\{0\}$ the fibre $N^{-1}(\delta)\cap\fa_v$ is a
single orbit of $\cO^1_{K,v}$ if $v$ is inert or ramified. If $v$ is split it is the
union of $e+1$ orbits, $e=v(\delta\fn_{0,v}^{-1})$, namely the sets of
$\alpha_v(x_1,x_2)$ with $x_1x_2=\delta/N(\alpha_v)$ and
$(v(x_1),v(x_2))=(e-i,i)$, $0\le i\le e$; $\cO^1_{K,v}=\{(s,s^{-1})\}$ acts simply
transitively on each.
\end{enumerate}
\end{lemma}

\begin{proof}
Dividing by $\alpha_v$ identifies $(\fa_v,N,\sn_v)$ with a local factor
$(\cO_{K,v},N,\sn^{\cO}_v)$ in the sense of \cite[Section~3]{norms}, the norm
being multiplied by $N(\alpha_v)$. Both statements are \cite[Lemma~3.1]{norms}(d), (e).
\end{proof}

\subsection{The identity and the reduction}\label{nc:sub:identity}

For a finitely supported function $f$ on $\fa$ let
$\widehat f(\theta)=\sum_{z\in\fa}f(z)\,e(-\ip\theta z)$, a function on $\T_\fa$. Parseval's
identity reads $\int_{\T_\fa}|\widehat f|^2=\sum_z|f(z)|^2$, and for real $f$, with
$\tilde f(z)=f(-z)$, $(f*\tilde f)(d)=\int_{\T_\fa}|\widehat f(\theta)|^2e(\ip\theta
d)\,d\theta$ for $d\in\fa$. For radii $R$ and $\nu\in\cN_\fa$ the \emph{truncated fibre
sum} is
\[
   S^R_\nu(\theta)=\sum_{d\in\Phi_\nu\cap\sB(3R)}e(\ip\theta d)\qquad(\theta\in\KR)
\]
\cite[Section~7.1]{circles}. By \cite[Lemma~7.1]{circles}, if
$t_R(\nu)\in\fT_9^{\eta_0}$ then $|S^R_\nu(\theta)|\le L_3(\eta_0)\,r_*(\nu)$ for all
$\theta$.

\begin{lemma}[The identity]\label{nc:lem:ident}
Let $R$ be radii, $S\subseteq M(\fa,R)$ and $\nu\in\cN_\fa$. Then
\[
T_\nu:=\#\{(z,z')\in S^2:\ N(z-z')=\nu\}=\int_{\T_\fa}
|\widehat{1_S}(\theta)|^2\,S^R_\nu(\theta)\,d\theta,
\]
and $D(S)=\#\{\nu\in\cN_\fa:T_\nu>0\}$. If $T_\nu>0$ then $t_R(\nu)\in\fT_4$.
\end{lemma}

\begin{proof}
Let $f=1_S*1_{-S}$, so $f(d)=\#\{(z,z')\in S^2:z-z'=d\}$ and
$T_\nu=\sum_{d\in\Phi_\nu}f(d)$. Since $S\subseteq\sB(R)$, $f$ vanishes outside $\sB(2R)$,
so the sum may be restricted to $\Phi_\nu\cap\sB(3R)$; insert
$f(d)=\int|\widehat{1_S}|^2e(\ip\theta d)\,d\theta$. The statement on $D(S)$ is
\eqref{nc:eq:DS}. If $d=z-z'\in\sB(2R)$ then $t_R(N(d))=\bN(d/R)\in\bN(\sB_2)=\fT_4$.
\end{proof}

\begin{lemma}[Reduction]\label{nc:lem:red}
Let $R$ be radii, $x=x(R)$, $S\subseteq M(\fa,R)$, and let $\mu$ be a probability measure
on $\fa$ with finite support contained in $\sB(R/2)$; put $F_\mu=1_S*\mu$. Let
$\eta_0,\eps>0$ and $Q,\sK\ge1$ be such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $1-|\hat\mu(\theta)|^2\le\eps$ for all $\theta\in\fM_\fa(Q,\sK;R)$;
\item $\displaystyle\sum_{\nu\in\cN_\fa,\ t_R(\nu)\in\fT_9^{\eta_0}}\frac{|S^R_\nu(\theta)|}{r_*(\nu)}
\le\eps\,\sa(x)$ for all $\theta\in\KR\setminus\fM_\fa(Q,\sK;R)$.
\end{enumerate}
Then $0\le F_\mu\le1$, and for every $\nu\in\cN_\fa$ with $t_R(\nu)\in\fT_9^{\eta_0}$
\[
  T_\nu\ \ge\ \sum_{d\in\Phi_\nu}(F_\mu*\tilde F_\mu)(d)-\eps\,|S|\,L_3(\eta_0)\,r_*(\nu)-e_\nu,
\]
where $e_\nu\ge0$ and
$\sum_{\nu\in\cN_\fa,\ t_R(\nu)\in\fT_9^{\eta_0}}e_\nu/r_*(\nu)\le\eps\,|S|\,\sa(x)$.
\end{lemma}

\begin{proof}
The function $F_\mu*\tilde F_\mu=(1_S*1_{-S})*(\mu*\tilde\mu)$ is supported in
$S-S+\supp\mu-\supp\mu\subseteq\sB(3R)$; this is where the support of $\mu$ is used.
Its Fourier transform is $|\widehat{1_S}|^2|\hat\mu|^2$. Hence
$\sum_{d\in\Phi_\nu}(F_\mu*\tilde F_\mu)(d)=\int_{\T_\fa}|\widehat{1_S}|^2|\hat\mu|^2S^R_\nu$,
and by Lemma~\ref{nc:lem:ident}
\[
  T_\nu-\sum_{d\in\Phi_\nu}(F_\mu*\tilde F_\mu)(d)=\int_{\T_\fa}|\widehat{1_S}(\theta)|^2
  \bigl(1-|\hat\mu(\theta)|^2\bigr)S^R_\nu(\theta)\,d\theta .
\]
The set $\fM_\fa(Q,\sK;R)$ is invariant under $\fa^*$; let $\fM$ be its image in $\T_\fa$.
On $\fM$ the integrand is at most $\eps|\widehat{1_S}|^2L_3(\eta_0)r_*(\nu)$ in absolute
value by (i) and the bound for $S^R_\nu$, and $\int|\widehat{1_S}|^2=|S|$. Put
$e_\nu=\int_{\T_\fa\setminus\fM}|\widehat{1_S}|^2|S^R_\nu|$ (note $0\le1-|\hat\mu|^2\le1$);
by (ii) and Parseval, $\sum_\nu e_\nu/r_*(\nu)\le\eps\,\sa(x)\,|S|$.
\end{proof}

Hypothesis (ii) is Theorem~E \cite[Theorem~7.2]{circles}: for every $\eps>0$ and $\eta_0\in(0,1)$
there are $Q,\sK$ and $x_0$, depending on $K,\fa,\eps,\eta_0$ only, such that (ii) holds for
all radii $R$ with $x(R)\ge x_0$.
\subsection{The fibre measure}\label{nc:sub:fibre}

Let $\ha=\prod_v\fa_v$ (all finite places of $F$) with its Haar measure of mass $1$,
$\hn=\prod_v\fn_{0,v}$ with the probability measure $\sn=\prod_v\sn_v$, and
\[
  G=\KR\times\ha,\qquad m=\Leb\times\mathrm{Haar},\qquad\bN\colon G\to\FR\times\hn,\quad
  \bN(w,x)=\bigl(\bN(w),(N(x_v))_v\bigr).
\]
$\fa$ and $\fn_0$ are embedded diagonally in $\ha$ and $\hn$. A function on $G$ has
\emph{level $M$} if it is invariant under $\{0\}\times M\ha$; functions of level $M$ are
the functions on $\KR\times\fa/M\fa$. For $\nu\in\cN_\fa$, $d\in\Phi_\nu$ and radii $R$ we
have $\bN(d/R,d)=(t_R(\nu),\nu)$.

\paragraph{The measure on the norm one group.} On
$K^1_\R=\prod_\rho K^1_\rho$, with $K^1_\rho=\{w\in K_\rho:\bN_\rho(w)=1\}$ equal to $S^1$,
$\{(x,x^{-1}):x\in\R^\times\}$ or $\{(u,u^{-1}):u\in\C^\times\}$, let $\mathsf h_\rho$ be the
Haar measure $d\varphi/2\pi$, $dx/|x|$, respectively $d^2u/|u|^2$ (planar Lebesgue measure
divided by $|u|^2$), and
\[
   \mathrm{Haar}^1=\frac1{\cR}\prod_\rho\mathsf h_\rho,\qquad
   \cR=\frac{2^l(2\pi)^s\covol(\Lambda)}{w_K} .
\]
Then $\mathrm{Haar}^1$ gives mass $1$ to a fundamental domain of $U^1$ in $K^1_\R$.
Indeed, the image of $\prod_\rho\mathsf h_\rho$ under $\pos\colon K^1_\R\to\R^k$ is
$2^l(2\pi)^s$ times Lebesgue measure (at a Lorentzian place $x=\pm e^{p}$ and
$dx/|x|=dp$ on each of the two branches; at a complex place $u=e^{p+i\varphi}$ and
$d^2u/|u|^2=dp\,d\varphi$), $\pos(U^1)=\Lambda$, and the kernel $\mu_K$ of $\pos$ on $U^1$
has $w_K$ elements and acts freely.

\begin{definition}\label{nc:def:fibre}
Let $\FR^\bullet=\{t\in\FR:\ t_\rho\ge0\ (\rho\ \text{Euclidean}),\ t_\rho\ne0\
(\text{otherwise})\}$. For $t\in\FR^\bullet$ and a place $\rho$ let $\sigma_{\rho,t_\rho}$ be
the image of $\mathsf h_\rho$ under $\gamma\mapsto w_\rho\gamma$, for any $w_\rho\in K_\rho$
with $\bN_\rho(w_\rho)=t_\rho$ (the point mass at $0$ if $\rho$ is Euclidean and
$t_\rho=0$); it does not depend on $w_\rho$. Let
$\sigma_{\infty,t}=\cR^{-1}\prod_\rho\sigma_{\rho,t_\rho}$, a measure on the fibre
$\bN^{-1}(t)\subset\KR$. For $\delta_v\in N(\fa_v)\setminus\{0\}$ let $\sigma_{v,\delta_v}$
be the average, with equal weights, of the $\cO^1_{K,v}$-invariant probability measures on
the orbits of $\cO^1_{K,v}$ in $N^{-1}(\delta_v)\cap\fa_v$
\textup{(}Lemma~\ref{cm:lem:local}(b)\textup{)}. Let
$\cD_\Psi=\{(t,\delta)\in\FR^\bullet\times\hn:\ \delta_v\in N(\fa_v)\setminus\{0\}\ \forall v\}$.
For $(t,\delta)\in\cD_\Psi$ and a bounded Borel function $H\colon G\to\R$ that vanishes
outside $\sB_c\times\ha$ for some $c$, let
\[
  \sigma_{t,\delta}=\sigma_{\infty,t}\times\prod_v\sigma_{v,\delta_v},\qquad
  \Psi_H(t,\delta)=\int_GH\,d\sigma_{t,\delta}.
\]
\end{definition}

When $k\ge1$ the measure $\sigma_{\infty,t}$ is infinite: it is a Haar measure on a
product of circles, hyperbolas and complex hyperbolas. Boxes have finite measure: for
$c>0$ and $t\in\FR^\bullet$ with $t_\rho\le c^2$ at the Euclidean places,
\begin{equation}\label{nc:eq:sigmabox}
  \sigma_{\infty,t}(\sB_c)=\frac{w_K}{\covol(\Lambda)}\prod_{\rho\ \text{not Euclidean}}
  \log^+\frac{c^2}{|t_\rho|},
\end{equation}
because $\{x\in\R^\times:|x|\le c,\ |t_\rho/x|\le c\}$ has $dx/|x|$-measure
$2\log^+(c^2/|t_\rho|)$ and the corresponding subset of $\C^\times$ has measure
$2\pi\log^+(c^2/|t_\rho|)$. The complement of $\cD_\Psi$ in $\FR^\bullet\times\supp\sn$ is a
null set for $\Leb\times\sn$, by Lemma~\ref{cm:lem:local}(a); and $\Psi_H(t,\delta)=0$ if
$H$ vanishes outside $\sB_c\times\ha$ and $t\notin\fT_{c^2}$.

\begin{lemma}\label{nc:lem:fibreprops}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $(t,\delta)\in\cD_\Psi$ the support of $\sigma_{t,\delta}$ is the whole fibre
$\bN^{-1}(t,\delta)$.
\item Let $\eta_0\in(0,1)$ and
$\Lambda_3(\eta_0)=\frac{w_K}{\covol(\Lambda)}\bigl(\log\frac9{\eta_0}\bigr)^k$. If $H,H'$
vanish outside $\sB_3\times\ha$ and $|t_\rho|\ge\eta_0$ at all places $\rho$ that are not
Euclidean, then $|\Psi_H(t,\delta)-\Psi_{H'}(t,\delta)|\le\Lambda_3(\eta_0)\,\|H-H'\|_\infty$.
\item If $H$ has level $M$ and is continuous with compact support, then
$\Psi_H(t,\delta)$ depends only on $t$ and $(\delta_v)_{v\mid M}$, and it is continuous on
\[
  \Omega_M=\{(t,\delta)\in\FR^\bullet\times\hnM:\ \delta_v\in N(\fa_v)\setminus\{0\}\
  \forall v\mid M\}.
\]
\item If $H$ is bounded, uniformly continuous and vanishes outside $\sB_c\times\ha$, then
$\Psi_H$ is measurable on $\cD_\Psi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At an infinite place $\sigma_{\rho,t_\rho}$ is a Haar measure transported to the
torsor $\bN_\rho^{-1}(t_\rho)$ of $K^1_\rho$, or the point mass on a one-point fibre. At a
finite place $\sigma_{v,\delta_v}$ charges each orbit of the finitely many that make up
the fibre (Lemma~\ref{cm:lem:local}(b)) with a Haar measure, which has full support on it.

(b) $|\Psi_H-\Psi_{H'}|\le\|H-H'\|_\infty\,\sigma_{\infty,t}(\sB_3)$, the finite part being a
probability measure; use \eqref{nc:eq:sigmabox}.

(c) Since $H$ has level $M$, only the images of the $\sigma_{v,\delta_v}$, $v\mid M$, in
$\fa_v/M\fa_v$ matter, and the measures at $v\nmid M$ are probability measures; so
$\Psi_H$ depends only on $t$ and $(\delta_v)_{v\mid M}$. If $v\mid M$ and
$\delta'_v/\delta_v=N(u)$ with $u\in1+M\cO_{K,v}$, then multiplication by $u$ maps
$N^{-1}(\delta_v)\cap\fa_v$ onto $N^{-1}(\delta'_v)\cap\fa_v$, orbit to orbit, commutes
with $\cO^1_{K,v}$, and is the identity on $\fa_v/M\fa_v$; so $\sigma_{v,\delta_v}$ and
$\sigma_{v,\delta'_v}$ have the same image in $\fa_v/M\fa_v$. The group $N(1+M\cO_{K,v})$
is open in $\cO_v^\times$, as the image of a compact open subgroup under a homomorphism with
open image. Hence $\Psi_H$ is locally constant in $(\delta_v)_{v\mid M}$ on $\Omega_M$.
For the dependence on $t$, fix $\delta$ and let $t_0\in\FR^\bullet$. Choose $\eta>0$ with
$|t_{0,\rho}|>2\eta$ at the places that are not Euclidean, and $c$ with $H=0$ outside
$\sB_c\times\ha$. For $t$ near $t_0$ parametrise the fibre by $w_t(\varphi,x,u)$ with
coordinates $\sqrt{t_\rho}\,e^{i\varphi_\rho}$, $(x_\rho,t_\rho/x_\rho)$,
$(u_\rho,t_\rho/u_\rho)$. Then $\Psi_H(t,\delta)$ is the integral of a function of
$(t;\varphi,x,u)$ against
$\cR^{-1}\prod d\varphi_\rho/2\pi\prod dx_\rho/|x_\rho|\prod d^2u_\rho/|u_\rho|^2$; the
function is jointly continuous and vanishes unless $\eta/c\le|x_\rho|,|u_\rho|\le c$ for
all $\rho$, a fixed compact domain of finite measure. So the integral is continuous in
$t$, uniformly for $\delta$ in each of the finitely many classes that matter.

(d) Let $M_k=k!$ and let $H^{(k)}(w,a)$ be the average of $H(w,\cdot)$ over the coset
$a+M_k\ha$. It is continuous of level $M_k$ with compact support in $\sB_c\times\ha$, and
$\|H^{(k)}-H\|_\infty\to0$ because $H$ is uniformly continuous and the groups $M_k\ha$
form a neighbourhood base of $0$ in $\ha$. As in (b),
$|\Psi_{H^{(k)}}-\Psi_H|\le\|H^{(k)}-H\|_\infty\,\sigma_{\infty,t}(\sB_c)\to0$ pointwise on
$\cD_\Psi$, and each $\Psi_{H^{(k)}}$ is continuous on $\cD_\Psi$ by (c).
\end{proof}

\subsection{The norm Kneser inequality for measurable functions}

For real $F,F'\in L^2(G)$ put $(F\star\tilde F)(d)=\int_GF(u)F(u-d)\,dm(u)$. This function
is uniformly continuous on $G$, and
\begin{equation}\label{cm:eq:starcont}
  \|F\star\tilde F-F'\star\tilde F'\|_\infty\le\|F-F'\|_2\,(\|F\|_2+\|F'\|_2).
\end{equation}
If $F$ vanishes outside $\sB_c\times\ha$, then $F\star\tilde F$ vanishes outside
$\sB_{2c}\times\ha$. Let
\[
  c_\infty=\Bigl(\frac4\pi\Bigr)^e\Bigl(\frac6\pi\Bigr)^s
\]
be the constant of the norm Kneser inequality with all infinite places
\cite[Theorem~4.8]{norms}: for every nonempty set $X\subseteq\KR\times\ha_M$ of level $M$
with compact windows, that is $X=\bigcup_{a\in\fa/M\fa}W_a\times(a+M\ha_M)$ with compact
$W_a\subseteq\KR$, the set $\bN(X-X)$ is compact and
$(\Leb\times\sn_M)(\bN(X-X))\ge c_\infty\,m(X)$.

\begin{proposition}[Proposition N]\label{nc:prop:N}
Let $F\colon G\to[0,1]$ be measurable and zero outside $\sB_c\times\ha$ for some $c$, and
$H=F\star\tilde F$. Then
\[
  (\Leb\times\sn)\bigl\{(t,\delta)\in\cD_\Psi:\ \Psi_H(t,\delta)>0\bigr\}\ \ge\
  c_\infty\,m(\{F>0\})\ \ge\ c_\infty\int_GF\,dm .
\]
\end{proposition}

\begin{proof}
Let $\tau>0$, $A=\{F\ge\tau\}$, $M_k=k!$, and for $x=(w,a)\in G$ let
$U_k(x)=\{w'\in\KR:|w'-w|<2^{-k}\}\times(a+M_k\ha)$.

\emph{Density points.} The sets $U_k(x)$ form a neighbourhood base at $x$. If
$U_k(x)\cap U_j(y)\ne\emptyset$ with $j\ge k$, then $U_j(y)$ is contained in
$\{|w'-w|<3\cdot2^{-k}\}\times(a+M_k\ha)$, of measure $3^{2g}m(U_k(x))$. With this
engulfing property the weak type $(1,1)$ inequality for the maximal function and
Lebesgue's differentiation theorem follow in the standard way (Vitali's covering
argument), so the set $A^*$ of density points of $A$ has $m(A\setminus A^*)=0$. If
$x,y\in A^*$ and $d=x-y$, then for large $k$ more than half of $U_k(x)$ lies in $A$ and
more than half of $U_k(y)=U_k(x)-d$ lies in $A$, so $m(A\cap(A+d))>0$ and
\begin{equation}\label{cm:eq:Hpos}
   H(d)\ge\tau^2\,m\bigl(A\cap(A+d)\bigr)>0\qquad(d\in A^*-A^*).
\end{equation}

\emph{Compact exhaustion.} Choose a compact $Z\subseteq A^*$ with $m(Z)\ge m(A)-\tau$ and
let $Z_j=Z+(\{0\}\times M_j\ha)$. The sets $Z_j$ are compact, they decrease to $Z$, and
$Z_j$ is the preimage in $G$ of a set of level $M_j$ with compact windows in
$\KR\times\ha_{M_j}$ (the window $W_a$ is the compact set
$\{w:(w,a')\in Z\ \text{for some}\ a'\in a+M_j\ha\}$). The image $\bN(Z_j-Z_j)$ is the
product of its projection to $\FR\times\widehat{\mathfrak n}_{0,M_j}$ with
$\prod_{v\nmid M_j}N(\fa_v)$, and $\sn_v(N(\fa_v))=1$. So by \cite[Theorem~4.8]{norms},
$(\Leb\times\sn)(\bN(Z_j-Z_j))\ge c_\infty m(Z_j)\ge c_\infty m(Z)$. The compact sets
$\bN(Z_j-Z_j)$ decrease to $\bN(Z-Z)$, hence
$(\Leb\times\sn)(\bN(Z-Z))\ge c_\infty(m(A)-\tau)$.

\emph{Fibre averages.} Let $(t,\delta)\in\bN(Z-Z)\cap\cD_\Psi$; this excludes a null set,
namely the points with some $\delta_v=0$ or with $t_\rho=0$ at a place $\rho$ that is not
Euclidean. There is $d\in Z-Z$ in the fibre $\bN^{-1}(t,\delta)$, $H(d)>0$ by
\eqref{cm:eq:Hpos}, $H$ is continuous and nonnegative, and $\sigma_{t,\delta}$ charges every
neighbourhood of $d$ (Lemma~\ref{nc:lem:fibreprops}(a)). So $\Psi_H(t,\delta)>0$. Let
$\tau\to0$.
\end{proof}
\subsection{Equidistribution of the fibres}\label{nc:sub:F}

\begin{proposition}[Proposition F]\label{nc:prop:F}
Let $M\ge1$, let $H\colon\KR\times\fa/M\fa\to\R$ be continuous and zero outside
$\sB_3\times\fa/M\fa$, and let $\eps>0$, $\eta_0\in(0,1)$. There is a set
$\cE=\cE(M,H,\eps,\eta_0)\subseteq\cN_\fa$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item whether $\nu$ belongs to $\cE$ depends only on the ideal $\fm_\nu$;
\item $\#\{\nu\in\cE:\ t_R(\nu)\in\fT_9\}=o\bigl(\sa(x)\bigr)$ as $x=x(R)\to\infty$,
uniformly in the radii $R$;
\item for all radii $R$ and all $\nu\in\cN_\fa\setminus\cE$ with $t_R(\nu)\in\fT_9^{\eta_0}$
\[
  \Bigl|\frac1{r_*(\nu)}\sum_{d\in\Phi_\nu}H\bigl(d/R,\ d\bmod M\fa\bigr)
  -\Psi_H\bigl(t_R(\nu),\nu\bigr)\Bigr|\le\eps .
\]
\end{enumerate}
\end{proposition}

The sum runs over the whole infinite fibre; it has finitely many nonzero terms because
$H$ has compact support. For a CM field ($k=0$) the fibre is finite, $r_*(\nu)=r(\nu)/w_K$,
and the statement is a form of Hecke's equidistribution theorem for the lattice points on
the fibres, jointly in direction and residue class.

\begin{proof}
Let $\Sigma_M$ be the set of primes of $F$ dividing $M$, $K^1_v$ the group of elements
of $K_v$ of norm $1$, and $K^{1,(M)}=\{s\in K^1:\ s\in\cO_{K,v}^\times\ \forall v\in\Sigma_M\}$;
it contains $U^1$.

\emph{Step 1: the group.} Let
\begin{gather*}
  \Gamma_f=\prod_{v\in\Sigma_M}\cO^1_{K,v}\big/\bigl(\cO^1_{K,v}\cap(1+M\cO_{K,v})\bigr),
  \qquad\Gamma^+=K^1_\R\times\Gamma_f,\\
  \kappa\colon K^{1,(M)}\to\Gamma^+,\qquad\kappa(s)=\bigl((\sigma s)_\sigma,\ (s\bmod M)_v\bigr).
\end{gather*}
$\Gamma_f$ is finite and $\Gamma^+$ is a locally compact abelian group. Since $U^1$ is
discrete in $K^1_\R$ with compact quotient and $\Gamma_f$ is finite, $\kappa(U^1)$ is a
discrete subgroup of $\Gamma^+$ with compact quotient
\[
   \Gamma_{\rm nc}=\Gamma^+/\kappa(U^1),
\]
a compact abelian group. Let $\gamma^+$ be the product of $\mathrm{Haar}^1$
(Section~\ref{nc:sub:fibre}) and the uniform probability measure of $\Gamma_f$. A
fundamental domain of $\kappa(U^1)$ in $\Gamma^+$ is $\mathsf D\times\Gamma_f$ with
$\mathsf D$ a measurable fundamental domain of $U^1$ in $K^1_\R$, so it has
$\gamma^+$-measure $1$. The Haar probability measure of $\Gamma_{\rm nc}$ is the image,
under the quotient map, of the restriction of $\gamma^+$ to $\mathsf D\times\Gamma_f$:
this image has mass $1$, and it is invariant because $\gamma^+$ is invariant and every
translate of $\mathsf D\times\Gamma_f$ is again a fundamental domain. The translates
$(\mathsf D\times\Gamma_f)\kappa(u)$, $u\in U^1$, are disjoint and cover $\Gamma^+$.
Summing the integrals of $h_0$ over these translates we get, for every continuous function
$h$ on $\Gamma^+$ of the form $h(\gamma)=\sum_{u\in U^1}h_0(\gamma\kappa(u))$ with $h_0$
continuous of compact support,
\begin{equation}\label{nc:eq:unfold}
   \int_{\Gamma_{\rm nc}}h=\int_{\Gamma^+}h_0\,d\gamma^+ .
\end{equation}
\emph{Claim: $\kappa$ has dense image in $\Gamma^+$; and for every choice of integers
$(k_v)$ at the split $v\in\Sigma_M$ there is $s\in K^1$ with valuations $(-k_v,k_v)$ at
$(\fP_v,\tau\fP_v)$.} Let $\mathsf T=K^1_\R\times\prod_{v\in\Sigma_M}K^1_v$. The map
$u\mapsto\tau u/u$ maps $K^\times$ into $K^1$ and
$\KR^\times\times\prod_{v\in\Sigma_M}K_v^\times$ \emph{onto} $\mathsf T$, continuously: at a
Euclidean place every $e^{i\varphi}$ is $\bar u/u$; at a factor $\R^2$, $\C^2$ or
$F_v\times F_v$, where $\tau$ exchanges the coordinates, $(t,t^{-1})=\tau u/u$ with
$u=(1,t)$; for a field $K_v$ this is (H90). By (WA) for $K$, $K^\times$ is dense in the
source, so $K^1$ is dense in $\mathsf T$. The subgroup
$\mathsf T_0=K^1_\R\times\prod_v\cO^1_{K,v}$ is open in $\mathsf T$, the intersection of a
dense subgroup with an open subgroup is dense in the latter,
$K^1\cap\mathsf T_0=K^{1,(M)}$, and $\Gamma^+$ is a quotient of $\mathsf T_0$. The second
claim holds because the set of elements of $\mathsf T$ with prescribed valuations at the
split $v$ is open and not empty.

\emph{Step 2: the fibre as a set of ideals with a condition on a class.} Let
$\cJ^{(M)}\subseteq\cJ$ be the subgroup of ideals prime to $M$ (free on the $\tP/\fP$,
$\fp$ split, $\fp\nmid M$), $\cP^{1,(M)}=\{(s):s\in K^{1,(M)}\}$ and
$\cG^{(M)}=\cJ^{(M)}/\cP^{1,(M)}$. If $\fJ\in\cJ^{(M)}$ equals $(s)$ with $s\in K^1$, then $s$
is a unit at every $v\in\Sigma_M$; so $\cP^{1,(M)}=\cP^1\cap\cJ^{(M)}$, and $\cG^{(M)}$ embeds
in $\cG$ and is finite. The map $s\mapsto(s)$ induces an isomorphism
$K^{1,(M)}/U^1\cong\cP^{1,(M)}$, since $(s)$ determines $s$ up to $\cO_K^\times\cap K^1=U^1$.

Fix $\nu\in\cN_\fa$ and $d_0\in\Phi_\nu$. For $d\in\Phi_\nu$ and a split $\fp$ let
$i_\fp(d)\in[0,e_\fp]$, $e_\fp=v_\fp(\fm_\nu)$, be the exponent of $\tP$ in $(d)\fa^{-1}$
(the exponent of $\fP$ is $e_\fp-i_\fp$). The \emph{pattern} of $d$ is
$\pi(d)=(i_\fp(d))_{\fp\mid M\ \mathrm{split}}$; there are
$n_\pi=\prod_{\fp\mid M\ \mathrm{split}}(e_\fp+1)$ possible patterns. Let $\Phi^\pi_\nu$ be the
set of $d\in\Phi_\nu$ with pattern $\pi$, a union of orbits of $U^1$, and let
$\mathrm{Box}'=\prod_{\fp\nmid M\ \mathrm{split}}[0,e_\fp]$ and
$\fJ'(i')=\prod_{\fp\nmid M}(\tP/\fP)^{i_\fp}\in\cJ^{(M)}$ for $i'\in\mathrm{Box}'$.

\emph{Claim: for every pattern $\pi$ there is a class $g_\pi\in\cG^{(M)}$ such that
$dU^1\mapsto(i_\fp(d))_{\fp\nmid M}$ is a bijection from $\Phi^\pi_\nu/U^1$ onto
$\{i'\in\mathrm{Box}':[\fJ'(i')]=g_\pi\}$.} By Step~1 there is $s_\pi\in K^1$ whose
valuations at the split $v\in\Sigma_M$ are such that $d_0s_\pi$ has pattern $\pi$. By the
description of $K^1$ in Section~\ref{nc:sub:dset},
$(s_\pi)=\prod_{\fp\mid M}(\tP/\fP)^{\pi_\fp-i_\fp(d_0)}\cdot\mathfrak L_\pi$ with
$\mathfrak L_\pi\in\cJ^{(M)}$. An element $d\in K$ lies in $\Phi^\pi_\nu$ if and only if
$d=d_0s_\pi s'$ with $s'\in K^1$ a unit at $\Sigma_M$, that is, $s'\in K^{1,(M)}$, and
$(d)\fa^{-1}$ integral; then $(s')=\fJ'(i'(d))\,\fJ'(i'(d_0))^{-1}\mathfrak L_\pi^{-1}$. So
the condition is $i'(d)\in\mathrm{Box}'$ and
$\fJ'(i'(d))\in\fJ'(i'(d_0))\mathfrak L_\pi\cP^{1,(M)}$; put
$g_\pi=[\fJ'(i'(d_0))\mathfrak L_\pi]$. Conversely each such $i'$ comes from an $s'$, unique
up to $U^1$. This proves the claim. Moreover, if $d_\pi\in\Phi^\pi_\nu$, the elements of
$\Phi^\pi_\nu$ are the $d_\pi s'$ with $s'\in K^{1,(M)}$ and
$(s')=\fJ'(i'(d_\pi s'))\fJ'(i'(d_\pi))^{-1}$.

For a character $\psi$ of $\cJ^{(M)}$ and a split $\fp\nmid M$ dividing $\fm_\nu$ let
$E_\fp(\psi)=(e_\fp+1)^{-1}\sum_{i=0}^{e_\fp}\psi(\tP/\fP)^i$. By orthogonality of the
characters $\chi$ of the finite group $\cG^{(M)}$ (regarded as characters of $\cJ^{(M)}$
trivial on $\cP^{1,(M)}$), for every character $\tilde\xi$ of $\cJ^{(M)}$,
\begin{equation}\label{nc:eq:orth}
  \sum_{\substack{i'\in\mathrm{Box}'\\ [\fJ'(i')]=g_\pi}}\tilde\xi(\fJ'(i'))=
  \frac{|\mathrm{Box}'|}{|\cG^{(M)}|}\sum_\chi\overline\chi(g_\pi)
  \prod_{\fp\nmid M,\ \fp\mid\fm_\nu}E_\fp(\chi\tilde\xi).
\end{equation}

\emph{Step 3: Hecke characters.} Let $\psi$ be a character of $\cJ^{(M)}$ for which there
is a continuous character $\xi=(\xi_\infty,\xi_f)$ of $\Gamma^+$ with
$\psi((s))=\xi(\kappa(s))$ for all $s\in K^{1,(M)}$. (Characters trivial on $\cP^{1,(M)}$
are of this kind, with $\xi=1$.) For fractional ideals $\fc$ of $K$ prime to $M$ put
$\psi'(\fc)=\psi(\tau\fc/\fc)$. For $\alpha\in\cO_K$ prime to $M$ we have
$\tau\alpha/\alpha\in K^{1,(M)}$ and
\[
  \psi'((\alpha))=\xi_\infty\bigl(\tau\alpha/\alpha\bigr)\,\xi_f\bigl(\tau\alpha/\alpha\bmod M\bigr).
\]
The first factor is the value at $\alpha$ of the continuous character
$u\mapsto\xi_\infty(\tau u/u)$ of $\KR^\times$; at the places that are not Euclidean it
may have factors $|u_\sigma/u_{\sigma'}|^{iy}$, signs, and their complex analogues, which
(H) allows. The second factor depends only on $\alpha$ modulo $M$ (if
$\alpha\equiv\alpha'$ modulo $M\cO_K$, both prime to $M$, then $\beta=\alpha'/\alpha\in1+M\cO_{K,v}$
for $v\mid M$, and $\tau\beta/\beta\in\cO^1_{K,v}\cap(1+M\cO_{K,v})$) and is a character of
$(\cO_K/M)^\times$. So $\psi'$ is a Gr\"ossencharacter of $K$ modulo $M$ in the sense of
(H). It satisfies $\psi'(\tau\fc)=\overline{\psi'(\fc)}$ and $N\tau\fc=N\fc$; so if
$\psi'=N^{it}$ on the ideals prime to $M$, then $N\fc^{\,2it}=1$ for all such $\fc$,
hence $t=0$ (take prime ideals above two different rational primes), $\psi'=1$, and
$\psi=1$ because $\fc\mapsto\tau\fc/\fc$ maps the ideals prime to $M$ onto $\cJ^{(M)}$.
So if $\psi\ne1$, the prime ideal theorem in (H) gives
$\sum_{N\fP\le y,\,\fP\nmid M}\psi'(\fP)=o(y/\log y)$. The prime ideals of $K$ of norm at
most $y$ that do not lie above a split prime of $F$ number $O(\sqrt y)$, and the others
come in pairs $\fP,\tP$ above the split primes $\fp$ with $N\fp\le y$, with
$\psi'(\fP)+\psi'(\tP)=2\re\psi(\tP/\fP)$. So
\[
  \sum_{\fp\ \mathrm{split},\ \fp\nmid M,\ N\fp\le y}\re\psi(\tP/\fP)=o\Bigl(\frac y{\log y}\Bigr),
  \qquad\#\{\fp\ \mathrm{split}:N\fp\le y\}\sim\frac{y}{2\log y}.
\]
Let $\cP_\psi$ be the set of split primes $\fp\nmid M$ with $\re\psi(\tP/\fP)\le\frac12$.
Since $\re\psi>\frac12$ off $\cP_\psi$ and $\re\psi\ge-1$ on it, $\cP_\psi$ contains at least
$(\frac16-o(1))\,y/\log y$ primes of norm at most $y$, and by partial summation
\begin{equation}\label{nc:eq:Ppsi}
  \sum_{\fp\in\cP_\psi,\ N\fp\le y}\frac1{N\fp}\ \ge\ \frac17\log\log y-C_\psi .
\end{equation}
For $\fp\in\cP_\psi$ dividing $\fm_\nu$ write $\psi(\tP/\fP)=e^{i\alpha}$,
$\frac\pi3\le|\alpha|\le\pi$. If $e_\fp=1$ then $|E_\fp(\psi)|=|\cos(\alpha/2)|\le\sqrt3/2$;
if $e_\fp\ge2$ then
$|E_\fp(\psi)|\le\bigl((e_\fp+1)\sin(|\alpha|/2)\bigr)^{-1}\le\frac23$. In all cases
\begin{equation}\label{nc:eq:Ebound}
   |E_\fp(\psi)|\le\frac{\sqrt3}2\quad(\fp\in\cP_\psi,\ \fp\mid\fm_\nu),\qquad
   |E_\fp(\psi)|\le1\quad\text{always}.
\end{equation}

\emph{Step 4: periodisation, and the characters that occur.} For
$\mathsf x=(w,c)\in\KR\times\fa/M\fa$ with $\bN(w)\in\FR^\bullet$ put
\[
  H^\natural(w,c)=\sum_{u\in U^1}H(wu,\,cu),\qquad
  h_{\mathsf x}(\gamma)=H^\natural(w\gamma_\infty,\,c\gamma_f)\quad
  (\gamma=(\gamma_\infty,\gamma_f)\in\Gamma^+).
\]
Here $cu$ is the action of the unit $u$ on $\fa/M\fa$, and $c\gamma_f$ is the class in
$\fa/M\fa=\prod_{v\mid M}\fa_v/M\fa_v$ of $c\tilde\gamma_f$ for any lift
$\tilde\gamma_f\in\prod_v\cO^1_{K,v}$ (well defined, because
$\fa_v(1+M\cO_{K,v})\subseteq\fa_v+M\fa_v$ coset by coset). The sum is finite: $H$
vanishes unless $wu\in\sB_3$, and by the orbit count at most
$w_K\,C'_\Lambda\prod_\rho(1+\log^+(9/|\bN(w)_\rho|))$ elements $u$ qualify. Since
$\bN(w\gamma_\infty)=\bN(w)$, the same bound holds for all $\gamma$. By construction
$h_{\mathsf x}(\gamma\kappa(u))=h_{\mathsf x}(\gamma)$ for $u\in U^1$. Let
$\mathsf D\subset K^1_\R$ be a compact set that meets every coset of $U^1$. If
$\mathcal K\subset\{w:\bN(w)\in\FR^\bullet\}$ is compact, then $\mathcal K\mathsf D$ is
compact, the set $U_0$ of $u\in U^1$ with $\mathcal K\mathsf Du\cap\sB_3\ne\emptyset$ is
finite ($\pos(u)$ is bounded on it), and on $\mathcal K\mathsf D\times\fa/M\fa$ the function
$H^\natural$ is the sum over $u\in U_0$ of the uniformly continuous functions
$(w,c)\mapsto H(wu,cu)$. Consequently $h_{\mathsf x}$ is a continuous function on
$\Gamma_{\rm nc}$, and $\mathsf x\mapsto h_{\mathsf x}$ is continuous from
$\mathcal K\times\fa/M\fa$ to $C(\Gamma_{\rm nc})$ with the supremum norm, because
$\sup_\gamma|h_{(w,c)}-h_{(w',c)}|$ is a supremum over $\gamma_\infty\in\mathsf D$, and
$|w\gamma_\infty-w'\gamma_\infty|\le C_{\mathsf D}|w-w'|$ there.

Let
\[
  Z_0=\bigl\{(w,c)\in\KR\times\fa/M\fa:\ \bN(w)\in\fT_9^{\eta_0}\cap\FR^\bullet,\
  w\ \text{reduced}\bigr\}.
\]
It is compact: by \eqref{nc:eq:reducedsize} it is closed and bounded. So
$\{h_{\mathsf x}:\mathsf x\in Z_0\}$ is a compact subset of $C(\Gamma_{\rm nc})$. By (SW)
the finite linear combinations of characters of $\Gamma_{\rm nc}$ are dense in
$C(\Gamma_{\rm nc})$. Cover the family by finitely many balls of radius $\eps/8$ with
centres $h_{\mathsf x_j}$, and choose trigonometric polynomials $q_j$ with
$\|q_j-h_{\mathsf x_j}\|_\infty\le\eps/8$. Let $\Xi_0$ be the finite set of characters of
$\Gamma_{\rm nc}$ occurring in the $q_j$, together with $1$, and $C_H$ the largest
absolute value of a coefficient. Then for every $\mathsf x\in Z_0$ there is
$q=\sum_{\xi\in\Xi_0}c_\xi\xi$ with
\begin{equation}\label{nc:eq:approx}
  \|h_{\mathsf x}-q\|_\infty\le\frac\eps4,\qquad|c_\xi|\le C_H,\qquad
  \Bigl|c_1-\int_{\Gamma_{\rm nc}}h_{\mathsf x}\Bigr|\le\frac\eps4 .
\end{equation}
The set $\Xi_0$ and $C_H$ depend on $M$, $H$, $\eps$ and $\eta_0$. The characters of
$\Gamma_{\rm nc}$ are the continuous characters $\xi$ of $\Gamma^+$ that are trivial on
$\kappa(U^1)$. For such $\xi$ the character $\xi\circ\kappa$ of $K^{1,(M)}$ factors through
$K^{1,(M)}/U^1\cong\cP^{1,(M)}$; choose an extension $\tilde\xi$ of the resulting character
of $\cP^{1,(M)}$ to $\cJ^{(M)}$ by (P), with $\tilde\xi=1$ for $\xi=1$. Let
\[
  \Psi=\bigl\{\chi\tilde\xi:\ \chi\in\widehat{\cG^{(M)}},\ \xi\in\Xi_0,\
  (\chi,\xi)\ne(1,1)\bigr\},
\]
a finite set of characters of $\cJ^{(M)}$, each of the kind considered in Step~3.
\emph{Each $\psi=\chi\tilde\xi\in\Psi$ is nontrivial:} if $\xi\ne1$ then $\xi\circ\kappa$
is not trivial because $\kappa$ has dense image (Step~1), so $\tilde\xi$ is not trivial on
$\cP^{1,(M)}$, where $\chi$ is trivial; if $\xi=1$ then $\chi\ne1$.

Let $k_1\ge1$ be an integer, chosen in Step~6. Call $\nu\in\cN_\fa$ \emph{typical} if for
every $\psi\in\Psi$ at least $k_1$ primes of $\cP_\psi$ divide $\fm_\nu$, and let $\cE$ be
the set of $\nu$ that are not typical. This gives (i). Put
$\eta=|\cG^{(M)}|(\sqrt3/2)^{k_1}$ and assume $\eta\le\frac12$.

\emph{Step 5: consequences for typical $\nu$.} Let $\nu$ be typical. Apply
\eqref{nc:eq:orth} with $\tilde\xi=1$: by \eqref{nc:eq:Ebound} every term with $\chi\ne1$
is at most $(\sqrt3/2)^{k_1}$ in absolute value, so for every pattern $\pi$
\begin{equation}\label{nc:eq:patterns}
  |\Phi^\pi_\nu/U^1|=\frac{|\mathrm{Box}'|}{|\cG^{(M)}|}(1+\vartheta_\pi\eta),\quad
  |\vartheta_\pi|\le1;\qquad\text{hence}\quad
  \Bigl|\frac{|\Phi^\pi_\nu/U^1|}{r_*(\nu)}-\frac1{n_\pi}\Bigr|\le\frac{4\eta}{n_\pi} .
\end{equation}
In particular every pattern occurs. Fix $d_\pi\in\Phi^\pi_\nu$. For $\xi\in\Xi_0$ and
$d=d_\pi s'\in\Phi^\pi_\nu$ the number
$\xi(\kappa(s'))=\tilde\xi(\fJ'(i'(d)))\,\overline{\tilde\xi(\fJ'(i'(d_\pi)))}$ depends only
on the orbit $dU^1$, and by \eqref{nc:eq:orth} for $\tilde\xi$ and for $1$, and
\eqref{nc:eq:Ebound} (all $\chi\tilde\xi$ lie in $\Psi$): for $1\ne\xi\in\Xi_0$,
\begin{equation}\label{nc:eq:xiavg}
  \Bigl|\frac1{|\Phi^\pi_\nu/U^1|}\sum_{d_\pi s'U^1\in\Phi^\pi_\nu/U^1}\xi(\kappa(s'))\Bigr|
  \le\frac\eta{1-\eta}\le2\eta .
\end{equation}

\emph{Step 6: comparison with Haar measure.} Let $R$ be radii and $\nu$ typical with
$t=t_R(\nu)\in\fT_9^{\eta_0}$. The group $U^1$ preserves patterns, and
$p(du/R)=p(d/R)+\pos(u)$; so for each pattern we can choose $d_\pi\in\Phi^\pi_\nu$ with
$d_\pi/R$ reduced. Then $\mathsf x_\pi:=(d_\pi/R,\ d_\pi\bmod M\fa)$ lies in $Z_0$, because
$\bN(d_\pi/R)=t$. For $d=d_\pi s'\in\Phi^\pi_\nu$, $s'\in K^{1,(M)}$, we have
$d/R=(d_\pi/R)\cdot(\sigma s')_\sigma$ and $d\equiv d_\pi\cdot(s'\bmod M)$ modulo $M\fa$.
The set of admissible $s'$ is stable under $U^1$. Summing first over the orbit,
\[
  \sum_{d\in\Phi^\pi_\nu}H(d/R,\ d\bmod M\fa)=\sum_{d_\pi s'U^1\in\Phi^\pi_\nu/U^1}
  h_{\mathsf x_\pi}\bigl(\kappa(s')\bigr).
\]
Take $q$ as in \eqref{nc:eq:approx} for $\mathsf x=\mathsf x_\pi$. By \eqref{nc:eq:xiavg},
\[
  \Bigl|\frac1{|\Phi^\pi_\nu/U^1|}\sum_{d\in\Phi^\pi_\nu}H(d/R,d\bmod M\fa)
  -\int_{\Gamma_{\rm nc}}h_{\mathsf x_\pi}\Bigr|\le\frac\eps4+2\eta\,|\Xi_0|\,C_H+\frac\eps4 .
\]
By \eqref{nc:eq:unfold} with $h_0(\gamma)=H((d_\pi/R)\gamma_\infty,\ d_\pi\gamma_f)$,
\[
  I_\pi:=\int_{\Gamma_{\rm nc}}h_{\mathsf x_\pi}=\int_{K^1_\R}\int_{\Gamma_f}
  H\bigl((d_\pi/R)\gamma_\infty,\ d_\pi\gamma_f\bigr)\,d\gamma_f\,d\mathrm{Haar}^1(\gamma_\infty).
\]
This is the integral of $H$ with respect to the product of $\sigma_{\infty,t}$
(Definition~\ref{nc:def:fibre}; $\bN(d_\pi/R)=t\in\FR^\circ$) and the image in $\fa/M\fa$ of
the product over $v\mid M$ of the invariant probability measures on the orbits
$d_\pi\cO^1_{K,v}\subseteq N^{-1}(\nu)\cap\fa_v$. At a split $v\mid M$ the orbit of $d_\pi$
is the one with valuations $(e_\fp-\pi_\fp,\pi_\fp)$, so the patterns correspond
bijectively to the choices of one orbit at each split $v\mid M$; at inert and ramified
$v$ there is one orbit (Lemma~\ref{cm:lem:local}(b)). Therefore the average of the $I_\pi$
over all patterns, with equal weights, is $\Psi_H(t,\nu)$ ($H$ has level $M$). Moreover
$|I_\pi|\le\Lambda_3(\eta_0)\|H\|_\infty$ by \eqref{nc:eq:sigmabox}. Combining with
\eqref{nc:eq:patterns},
\[
  \Bigl|\frac1{r_*(\nu)}\sum_{d\in\Phi_\nu}H(d/R,d\bmod M\fa)-\Psi_H(t,\nu)\Bigr|\le
  \frac\eps2+2\eta\,|\Xi_0|\,C_H+4\eta\,\Lambda_3(\eta_0)\,\|H\|_\infty\le\eps,
\]
if $k_1$ is chosen so large that
$\eta\,(2|\Xi_0|C_H+4\Lambda_3(\eta_0)\|H\|_\infty)\le\eps/2$. This is (iii).

\emph{Step 7: the exceptional set is small.} We use the sieve of \cite{circles}. Let
$\gamma_1,Y_0$ be given by Lemma~R \cite[Lemma~6.8]{circles} for $\eps_1=\frac12$, let $R$ be
radii with $x=x(R)\ge Y_0$ and $z=x^{\gamma_1}$, and let $c_1$ and the radii $R'$ be those
of the counting lemma \cite[Lemma~6.10]{circles}, for which $x(R')=C_5x$ and
$\fT_9\subseteq\fT_{c_1}$. For $y\in\fa\setminus\{0\}$ let $\mathsf p^z(y)$ be the number of
split primes of norm at most $z$ dividing $\fm_{N(y)}$. Fix $\psi\in\Psi$, let
$\mathsf p^z_\psi(y)$ be the number of primes of $\cP_\psi$ of norm at most $z$ dividing
$\fm_{N(y)}$, and let $\cE_\psi$ be the set of $\nu$ such that fewer than $k_1$ primes of
$\cP_\psi$ divide $\fm_\nu$. Then $1_{\cE_\psi}(N(y))\le2^{k_1-\mathsf p^z_\psi(y)}$, and the
counting lemma gives
\[
  \#\{\nu\in\cE_\psi:\ t_R(\nu)\in\fT_9\}\le2^{|\cG|^2}\sum_{0\ne y\in\fa\cap\sB(R')}
  2^{-\mathsf p^z(y)}\,2^{k_1-\mathsf p^z_\psi(y)}=2^{|\cG|^2}2^{k_1}\sum_y\ncE\rho_{\bQ_\psi}(y),
\]
where $\rho_\cQ(y)=1$ if no prime of $\cQ$ divides $\fm_{N(y)}$ and $0$ otherwise
\cite[Section~6]{circles}, and the random set $\bQ_\psi$ contains the primes of
$\cP_\psi$ of norm at most $z$ with probability $\frac34$ and the other split primes of norm
at most $z$ with probability $\frac12$, independently. By
\cite[(6.5)]{circles} with $\fe=(1)$ and $Y=R'$, for each realisation of
$\bQ_\psi$ the inner sum is at most $\frac32V_{\bQ_\psi}\vol\sB(R')/\covol(\fa)$, where
$V_\cQ=\prod_{\fp\in\cQ}(1-1/N\fp)^2$. Taking expectations, the factor of a split prime
$\fp$ of norm at most $z$ in $\ncE V_{\bQ_\psi}$ is $1-\frac1{N\fp}+\frac1{2N\fp^2}$ if
$\fp\notin\cP_\psi$ and $1-\frac3{2N\fp}+\frac3{4N\fp^2}$ if $\fp\in\cP_\psi$. By the second
part of \cite[(5.1)]{circles} and \eqref{nc:eq:Ppsi},
\[
  \ncE V_{\bQ_\psi}\le C\,(\log z)^{-1/2}\exp\Bigl(-\frac12\sum_{\fp\in\cP_\psi,\ N\fp\le z}\frac1{N\fp}\Bigr)
  \le C_\psi\,(\log z)^{-1/2-1/14}.
\]
So the left side is at most $C_{\psi,k_1}\,x\,(\log x)^{-1/2-1/14}$, which is $o(\sa(x))$,
uniformly in $R$. Sum over
the finitely many $\psi\in\Psi$. This is (ii).
\end{proof}

\begin{remark}\label{nc:rem:Fremarks}
(1) The test functions live on $\KR\times\fa/M\fa$ and have compact support; periodising
over $U^1$ moves them to the compact group $\Gamma_{\rm nc}$, which is built from the
torus $\R^k/\Lambda$ of positions, the angles and signs, and the finite part, glued along
$U^1$. The limit is the infinite Haar measure on the fibre, normalised by $\cR$.
(2) The constants $\Xi_0$, $C_H$, $k_1$ depend on $\eta_0$. This is why, in
Section~\ref{nc:sub:proof}, $\eta_0$ is fixed before $\eps$ and before the level $k$ of the
smoothing. (3) Compactness of the family $\{h_{\mathsf x}\}$ needs both restrictions:
$H=0$ outside $\sB_3$, and $|t_\rho|\ge\eta_0$. Without the second the number of terms of
$H^\natural$ is unbounded.
\end{remark}
\subsection{The limit theorem}\label{nc:sub:proof}

\emph{Reductions.} For $\alpha\in K^\times$ the map $z\mapsto\alpha z$ is a similarity of the
plane that maps $M(\fa,R)$ onto $M(\alpha\fa,(|\sigma\alpha|R_\sigma)_\sigma)$ and leaves
$\vol\sB(R)/\covol(\fa)$ unchanged. So the statements of Theorem~\ref{nc:thm:main} for
$\fa$ and for $\alpha\fa$ are equivalent, and $n_1$ depends on the class of $\fa$ only. By
Section~\ref{nc:sub:dset} we may also assume $R$ balanced, with $\varrho=x(R)^{1/2g}$. Let
\[
   W_R:=\frac{x(R)}{\covol(\fa)},\qquad\text{so that}\qquad
   \frac{\vol\sB(R)}{\covol(\fa)}=\vol(\sB_1)\,W_R .
\]
For balanced $R$ the lattice point count gives $|M(\fa,R)|=\vol(\sB_1)W_R\,(1+O(1/\varrho))$
once $\varrho\ge C$, and $|M(\fa,R)|\le C(1+W_R)$ always. The hypothesis of
Theorem~\ref{nc:thm:main} reads $|S|\ge\max(n_1,\delta\vol(\sB_1)W_R)$, and $|S|\ge n_1$
forces $W_R\ge n_1/C-1$.

\begin{proposition}\label{nc:prop:limit}
Let $R^{(i)}$ be balanced radii with $x_i=x(R^{(i)})\to\infty$, $W_i=x_i/\covol(\fa)$, and
let $S_i\subseteq M(\fa,R^{(i)})$. Suppose that the measures
\[
   \lambda_i=\frac1{W_i}\sum_{z\in S_i}\delta_{(z/R^{(i)},\,z)}
\]
on the compact set $\sB_1\times\ha\subset G$ converge weakly to a measure $\lambda$. Then
$\lambda=F\,dm$ with a measurable $F\colon G\to[0,1]$ that vanishes outside
$\sB_1\times\ha$, $\int_GF\,dm=\lim_i|S_i|/W_i$, and
\[
  \liminf_{i\to\infty}\frac{D(S_i)}{\sa(x_i)}\ \ge\ \frac{\beta_K}{\covol(\fn_0)}\,
  (\Leb\times\sn)\bigl\{(t,\delta)\in\cD_\Psi:\ \Psi_{F\star\tilde F}(t,\delta)>0\bigr\}.
\]
\end{proposition}

The order of the choices in the proof is: the limit function $F$; the constants $c_0$
and $\eta_0$; $\eps$; $(Q,\sK)$; the smoothing level $k$; the index $i$.

\begin{proof}
\emph{Step 0: the limit object.} Let $I\subset\KR=\R^{2g}$ be a box with sides at most
$6$ parallel to the real coordinate axes, $M\ge1$ and $a\in\fa/M\fa$. The points $z\in\fa$
with $z/R^{(i)}\in I$ and $z\equiv a$ modulo $M\fa$ are the points of a coset of the lattice
$M\fa$ in the box $R^{(i)}I$, whose sides are comparable to $\varrho_i=x_i^{1/2g}$ times
those of $I$. Attaching to each of them a fundamental cell of $M\fa$, of diameter at most
$CM$, we get
\begin{equation}\label{nc:eq:boxcount}
  \lambda_i\bigl(I\times(a+M\ha)\bigr)\le\frac{\vol\bigl(R^{(i)}I+\text{ball of radius}\ CM\bigr)}
  {W_i\,M^{2g}\covol(\fa)}\le m\bigl(I\times(a+M\ha)\bigr)+O_M(\varrho_i^{-1}).
\end{equation}
Hence $\lambda(\mathcal U)\le m(\mathcal U)$ for every product $\mathcal U$ of an open box
and a coset $a+M\ha$. Every open subset of $G$ is a countable disjoint union of products of
half-open boxes and such cosets, each contained in an open product set of measure
arbitrarily close to its own, so $\lambda\le m$ on Borel sets by outer regularity. So
$\lambda=F\,dm$ with $0\le F\le1$ and $F=0$ outside $\sB_1\times\ha$; the total masses
converge, $\int F\,dm=\lim|S_i|/W_i$. Let $H=F\star\tilde F$; it is uniformly continuous,
nonnegative, and zero outside $\sB_2\times\ha$. Let
\[
   \mathfrak m:=(\Leb\times\sn)\{\Psi_H>0\}.
\]
It is finite, because $\Psi_H(t,\delta)=0$ unless $t\in\fT_4$. If $\mathfrak m=0$ there
is nothing to prove.

\emph{Step 1: smoothing at level $k$.} For $k\ge1$ let $\eta_k=2^{-k}$, $M_k=k!$,
$B_k=[-\eta_k/2,\eta_k/2]^{2g}\times M_k\ha$, a symmetric neighbourhood of $0$ in $G$ of
measure $\eta_k^{2g}M_k^{-2g}$, and
\[
   F_k(\mathsf x)=\frac{\lambda(\mathsf x-B_k)}{m(B_k)},\qquad H_k=F_k\star\tilde F_k .
\]
Then $0\le F_k\le1$ (because $\lambda\le m$), $F_k$ has level $M_k$, is Lipschitz in $w$
with constant $4g/\eta_k$, and vanishes outside $\sB_{1+\eta_k}\times\ha$; so $H_k$ is a
continuous function on $\KR\times\fa/M_k\fa$ that vanishes outside
$\sB_{2+2\eta_k}\times\ha\subseteq\sB_3\times\ha$. The sets $B_k$ form a neighbourhood base
at $0$, so $F_k\to F$ in $L^2(m)$ and, by \eqref{cm:eq:starcont},
\begin{equation}\label{nc:eq:Hk}
   \|H_k-H\|_\infty\to0\qquad(k\to\infty).
\end{equation}
On the side of the lattice let $\mu_{i,k}$ be the uniform probability measure on
$B_{i,k}=\{u\in M_k\fa:\ u/R^{(i)}\in[-\eta_k/2,\eta_k/2]^{2g}\}$ and
$F_{i,k}=1_{S_i}*\mu_{i,k}$. The support of $\mu_{i,k}$ lies in
$\sB(\eta_kR^{(i)})\subseteq\sB(R^{(i)}/2)$. For $z\in\fa$ and $\mathsf x=(z/R^{(i)},z)$ we
have $\#(S_i\cap(z-B_{i,k}))=W_i\lambda_i(\mathsf x-B_k)$ (note $\fa\cap M_k\ha=M_k\fa$), and
$|B_{i,k}|=W_i\,m(B_k)(1+o(1))$ as $i\to\infty$ by the cell count used for
\eqref{nc:eq:boxcount}. So $F_{i,k}(z)=(1+o(1))\lambda_i(\mathsf x-B_k)/m(B_k)$.

\begin{lemma}\label{nc:lem:transfer}
For fixed $k$, as $i\to\infty$,
\[
  \sup_{z\in\fa}\bigl|F_{i,k}(z)-F_k(z/R^{(i)},z)\bigr|\to0,\qquad
  \sup_{d\in\fa}\bigl|W_i^{-1}(F_{i,k}*\tilde F_{i,k})(d)-H_k(d/R^{(i)},d)\bigr|\to0 .
\]
\end{lemma}

\begin{proof}
For $\mathsf x=(w,a)$ the numbers $\lambda_i(\mathsf x-B_k)$, $\lambda(\mathsf x-B_k)$
depend on $w$ and on $a$ modulo $M_k$ and vanish unless $w\in\sB_{1+\eta_k}$. For fixed
$\mathsf x$ the boundary of $\mathsf x-B_k$ is $m$-null, hence $\lambda$-null, so
$\lambda_i(\mathsf x-B_k)\to\lambda(\mathsf x-B_k)$. The symmetric difference of
$(w,a)-B_k$ and $(w',a)-B_k$ is contained in $4g$ boxes with one side $|w-w'|$ and the
others at most $\eta_k$, times the coset; by \eqref{nc:eq:boxcount},
$|\lambda_i((w,a)-B_k)-\lambda_i((w',a)-B_k)|\le C_k(|w-w'|+\varrho_i^{-1})$. Pointwise
convergence on a finite net and this bound give uniform convergence: the first
statement. For the second, $(F_{i,k}*\tilde F_{i,k})(d)=\sum_{u\in\fa}F_{i,k}(u)F_{i,k}(u-d)$
has $O(W_i)$ nonzero terms, so by the first statement it equals
\[
  \sum_{a\in\fa/M_k\fa}\ \sum_{u\in\fa,\ u\equiv a}g_{a,d}(u/R^{(i)})+o(W_i),\qquad
  g_{a,d}(w)=F_k(w,a)\,F_k(w-d/R^{(i)},a-d),
\]
uniformly in $d$. The functions $g_{a,d}$ are supported in $\sB_{1+\eta_k}$ and Lipschitz
with constant $8g/\eta_k$, uniformly in $d$. The points $u/R^{(i)}$, $u\equiv a$, form a
coset of a lattice with cells of volume $M_k^{2g}/W_i$ and diameter $O_k(\varrho_i^{-1})$
(the balance of $R^{(i)}$), so the inner sum is a Riemann sum:
$\sum_{u\equiv a}g_{a,d}(u/R^{(i)})=W_iM_k^{-2g}\int_{\KR}g_{a,d}+O_k(W_i/\varrho_i)$.
Finally $H_k(d/R^{(i)},d)=\sum_aM_k^{-2g}\int_{\KR}g_{a,d}(w)\,dw$ by the definition of
$\star$.
\end{proof}

So, for fixed $k$,
\begin{equation}\label{nc:eq:transfer}
  \sup_{d\in\fa}\bigl|W_i^{-1}(F_{i,k}*\tilde F_{i,k})(d)-H_k(d/R^{(i)},d)\bigr|\to0
  \qquad(i\to\infty).
\end{equation}

\emph{Step 2: the parameters.} Let $c''>0$. The set $\{\Psi_H>0\}\subseteq\cD_\Psi$ is the
increasing union, as $c_0\to0$ and $\eta_0\to0$, of the sets
\[
  V=V(c_0,\eta_0)=\bigl\{(t,\delta)\in\cD_\Psi:\ \Psi_H(t,\delta)>3c_0,\ |t_\rho|\ge2\eta_0\
  \text{at every place $\rho$ that is not Euclidean}\bigr\}.
\]
So there are $c_0>0$ and $\eta_0\in(0,1)$, depending on $F$ and $c''$ only, with
\begin{equation}\label{nc:eq:c0}
   (\Leb\times\sn)(V)\ \ge\ \mathfrak m-c'' .
\end{equation}
Let
\[
   \eps=\min\Bigl(\frac12,\ \frac{c_0}{4\vol(\sB_1)\,L_3(\eta_0)},\ \frac{c_0\,c''}{2\vol(\sB_1)}\Bigr),
\]
and let $Q,\sK,x_0$ be given by Theorem~E \cite[Theorem~7.2]{circles} for $\eps$ and $\eta_0$. Fix
$k\ge1$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Lambda_3(\eta_0)\,\|H_k-H\|_\infty\le c_0$ \textup{(}possible by
\eqref{nc:eq:Hk}; $\Lambda_3$ is decreasing in $\eta_0$, so this bound also serves where
$|t_\rho|\ge2\eta_0$\textup{)};
\item $k\ge Q$, so that every positive integer $n\le Q$ divides $M_k=k!$;
\item $4\pi g\,\sK\,\eta_k\le\eps/2$.
\end{enumerate}
From now on $k$ is fixed, $M=M_k$, and for each $i$ we write $R=R^{(i)}$, $x=x_i$,
$S=S_i$, $W=W_i$, $\mu=\mu_{i,k}$.

We verify hypothesis (i) of Lemma~\ref{nc:lem:red}. Let $\theta=t+\xi\in\fM_\fa(Q,\sK;R)$
with $n:=N\ff_\fa(t)\le Q$ and $|\xi_\sigma|\le\sK/R_\sigma$ for all $\sigma$, and let
$u\in B_{i,k}$, $u=Mt'$ with $t'\in\fa$. By (ii), $n\mid M$; since $nt\in\fa^*$, also
$Mt\in\fa^*$ and $\ip tu=\ip{Mt}{t'}\in\Z$. Also $|u_\sigma|\le\eta_kR_\sigma$ (at a real
place $|u_\sigma|\le\eta_kR_\sigma/2$; at a complex place each of the two real coordinates is
at most $\eta_kR_\sigma/2$ in absolute value), so
$|\ip\xi u|\le\sum_\sigma n_\sigma|\xi_\sigma||u_\sigma|\le2g\,\sK\eta_k$. Hence
$|1-e(-\ip\theta u)|\le4\pi g\sK\eta_k\le\eps/2$ on the support of $\mu$,
$|1-\hat\mu(\theta)|\le\eps/2$, and $0\le1-|\hat\mu(\theta)|^2\le\eps$. Hypothesis (ii) of
Lemma~\ref{nc:lem:red} holds by Theorem~E as soon as $x\ge x_0$.

\emph{Step 3: most norms of the right type are distances.} Let $i$ be large. By
Lemma~\ref{nc:lem:red}, for every $\nu\in\cN_\fa$ with $t_R(\nu)\in\fT_9^{\eta_0}$,
\[
  T_\nu\ge\sum_{d\in\Phi_\nu}(F_{i,k}*\tilde F_{i,k})(d)-\eps|S|L_3(\eta_0)r_*(\nu)-e_\nu,
  \qquad\sum_{t_R(\nu)\in\fT_9^{\eta_0}}\frac{e_\nu}{r_*(\nu)}\le\eps|S|\,\sa(x).
\]
Recall $|S|\le(\vol(\sB_1)+o(1))W$.
\begin{itemize}[leftmargin=2em]
\item $\eps|S|L_3(\eta_0)r_*(\nu)\le(1+o(1))\frac{c_0}4Wr_*(\nu)\le\frac{c_0}2Wr_*(\nu)$.
\item By Markov's inequality, $e_\nu\le c_0Wr_*(\nu)$ for all $\nu$ with
$t_R(\nu)\in\fT_9^{\eta_0}$ outside a set of at most
$\eps|S|\sa(x)/(c_0W)\le(1+o(1))\frac{c''}2\sa(x)\le c''\sa(x)$ norms.
\item Both functions in \eqref{nc:eq:transfer} vanish for $d\notin\sB(3R)$. So by
\eqref{nc:eq:transfer} and \eqref{nc:eq:Lc},
\[
  \sum_{d\in\Phi_\nu}(F_{i,k}*\tilde F_{i,k})(d)\ge W\sum_{d\in\Phi_\nu}H_k(d/R,d)
  -o(W)\,L_3(\eta_0)\,r_*(\nu).
\]
By Proposition~\ref{nc:prop:F} applied to $H_k$ (continuous, of level $M$, zero outside
$\sB_3$) with accuracy $c_0/8$ and with $\eta_0$: for all $\nu$ with
$t_R(\nu)\in\fT_9^{\eta_0}$ outside a set $\cE$ containing $o(\sa(x))$ norms with type in
$\fT_9$, the right side is at least
$W\,r_*(\nu)\bigl(\Psi_{H_k}(t_R(\nu),\nu)-\frac{c_0}4\bigr)$ for large $i$.
\end{itemize}
Let
\[
  V^\circ_k=\bigl\{(t,\delta)\in\Omega_M:\ t\in\FR^\circ,\ \ |t_\rho|<5\ \ \forall\rho,\ \
  |t_\rho|>\eta_0\ \ \forall\rho\ \text{not Euclidean},\ \ \Psi_{H_k}(t,\delta)>2c_0\bigr\},
\]
with $\Omega_M$ as in Lemma~\ref{nc:lem:fibreprops}(c). If $\nu$ is in neither exceptional
set and $(t_R(\nu),\nu)\in V^\circ_k$, then $t_R(\nu)\in\fT_9^{\eta_0}$ and
\[
  T_\nu\ \ge\ W\,r_*(\nu)\Bigl(2c_0-\frac{c_0}4-\frac{c_0}2-c_0\Bigr)=\frac{c_0}4\,W\,r_*(\nu)>0,
\]
so $\nu$ is a squared distance of $S$ (Lemma~\ref{nc:lem:ident}).

It remains to count the norms with type in $V^\circ_k$. The set $V^\circ_k$ is bounded,
and it is open in $\FR^\circ\times\hnM$: the set $N(\fa_v)\setminus\{0\}$ is open in
$\fn_{0,v}$ (Lemma~\ref{cm:lem:local}(a)) and $\Psi_{H_k}$ is continuous on $\Omega_M$
(Lemma~\ref{nc:lem:fibreprops}(c)). Let $(t,\delta)\in V$ with $t\in\FR^\circ$; this
excludes a null set of $V$. Then $|t_\rho|\le4$ for all $\rho$, because $H$ vanishes
outside $\sB_2\times\ha$; and by (i) and Lemma~\ref{nc:lem:fibreprops}(b) (both $H$ and
$H_k$ vanish outside $\sB_3\times\ha$, and $|t_\rho|\ge2\eta_0\ge\eta_0$),
$\Psi_{H_k}(t,\delta)\ge\Psi_H(t,\delta)-c_0>2c_0$. Since $\Psi_{H_k}$ depends on
$(\delta_v)_{v\mid M}$ only, the point $(t,(\delta_v)_{v\mid M})$ lies in $V^\circ_k$. As
$\sn_M$ is the image of $\sn$, we get
$(\Leb\times\sn_M)(V^\circ_k)\ge(\Leb\times\sn)(V)\ge\mathfrak m-c''$ by \eqref{nc:eq:c0}.
By the lemma on types of norms \cite[Lemma~5.11]{norms}, which is a consequence of the count
of norms by type \cite[Theorem~5.1]{norms} (the radii are balanced),
\[
  \#\{\nu\in\cN_\fa:\ (t_R(\nu),\nu)\in V^\circ_k\}\ \ge\
  \Bigl(\frac{\beta_K}{\covol(\fn_0)}(\mathfrak m-c'')-o(1)\Bigr)\sa(x).
\]
Removing the two exceptional sets,
\[
  D(S_i)\ \ge\ \Bigl(\frac{\beta_K}{\covol(\fn_0)}(\mathfrak m-c'')-c''-o(1)\Bigr)\sa(x_i)
  \qquad(i\to\infty).
\]
Since $c''>0$ was arbitrary, the proposition follows.
\end{proof}

\subsection{Proof of Theorem~\ref{nc:thm:main}}

Suppose that the theorem fails for some $K$, $\fa$, $\delta$, $\tau_0$. By the
reductions there are balanced radii $R^{(i)}$ and sets $S_i\subseteq M(\fa,R^{(i)})$ with
$|S_i|\to\infty$, hence $x_i=x(R^{(i)})\to\infty$, and
\begin{equation}\label{nc:eq:counter}
  |S_i|\ge\delta\,\vol(\sB_1)\,W_i,\qquad
  D(S_i)<(1-\tau_0)\,\kappa_K\,\frac{|S_i|}{\sqrt{\log|S_i|}} .
\end{equation}
The total masses $|S_i|/W_i$ of the measures $\lambda_i$ of
Proposition~\ref{nc:prop:limit} are bounded by $\vol(\sB_1)+o(1)$. Passing to a
subsequence, $\lambda_i\to\lambda=F\,dm$ weakly and
$|S_i|/W_i\to\vol(\sB_1)\,\delta_\infty$ with $\delta_\infty\ge\delta$; so
$\int F\,dm=\vol(\sB_1)\delta_\infty$. By Proposition~\ref{nc:prop:N},
$(\Leb\times\sn)\{\Psi_{F\star\tilde F}>0\}\ge c_\infty\vol(\sB_1)\delta_\infty$, and by
Proposition~\ref{nc:prop:limit}
\[
  \liminf_i\frac{D(S_i)}{\sa(x_i)}\ \ge\ \frac{\beta_K}{\covol(\fn_0)}\,c_\infty\,
  \vol(\sB_1)\,\delta_\infty .
\]
On the other hand $|S_i|\sim\vol(\sB_1)\delta_\infty\,x_i/\covol(\fa)$ with
$\delta_\infty>0$, so $\log|S_i|\sim\log x_i$ and
$|S_i|/\sqrt{\log|S_i|}\sim\vol(\sB_1)\delta_\infty\,\sa(x_i)/\covol(\fa)$. With
\eqref{nc:eq:covolratio} and \eqref{qr:eq:kappaK},
\[
\begin{aligned}
  \liminf_i\frac{D(S_i)\sqrt{\log|S_i|}}{|S_i|}\ &\ge\ \beta_K\,c_\infty\,
  \frac{\covol(\fa)}{\covol(\fn_0)}=\beta_K\Bigl(\frac4\pi\Bigr)^e\Bigl(\frac6\pi\Bigr)^{s}
  2^{-e-s}\sqrt{|d_F|N\fd}\\
  &=\beta_K\Bigl(\frac2\pi\Bigr)^e\Bigl(\frac3\pi\Bigr)^{s}\sqrt{|d_F|N\fd}=\kappa_K .
\end{aligned}
\]
This contradicts \eqref{nc:eq:counter}, and proves Theorem~\ref{nc:thm:main}. \qed

\begin{remark}[Ineffectivity]\label{nc:rem:ineff}
The threshold $n_1$ comes from a compactness argument and from the count of norms by type,
Theorem~E and Proposition~\ref{nc:prop:F}, none of which has a rate here. The count of
norms approaches its asymptotic value slowly \cite[Section~8]{norms},
so $n_1$ cannot be small and numerical tests of the constant are uninformative.
\end{remark}

\subsection{Sharpness: diamonds and full boxes}\label{nc:sub:sharp}

For a place $\rho$ of $F$ that is not Euclidean let $\sigma_\rho,\sigma'_\rho$ be the two
embeddings above it, and let
\[
  S^\diamond(\fa,R)=\Bigl\{z\in M(\fa,R):\
  \frac{|\sigma_\rho z|}{R_{\sigma_\rho}}+\frac{|\sigma'_\rho z|}{R_{\sigma'_\rho}}\le1\
  \text{at every place $\rho$ of $F$ that is not Euclidean}\Bigr\}.
\]
For a CM field $S^\diamond(\fa,R)=M(\fa,R)$.

\begin{proposition}[Diamonds are extremal]\label{nc:prop:D}
Let $K$ be as in Theorem~\ref{nc:thm:main}. As $x(R)\to\infty$, uniformly in $R$:
$|S^\diamond|\sim2^{-l}6^{-s}\,|M(\fa,R)|$,
\[
  D(S^\diamond)=\bigl(\kappa_K+o(1)\bigr)\frac{|S^\diamond|}{\sqrt{\log|S^\diamond|}},
  \qquad
  D(M(\fa,R))=\bigl(4^l16^s\,m_K+o(1)\bigr)\frac{|M(\fa,R)|}{\sqrt{\log|M(\fa,R)|}} .
\]
Consequently the sharp constant
$\kappa^{\rm sub}_K=\inf_{\delta>0}\liminf\,\min\{D(S)\sqrt{\log|S|}/|S|\}$ \textup{(}the
minimum over $S\subseteq M(\fa,R)$ with $|S|\ge\delta\vol\sB(R)/\covol(\fa)$, the lower
limit as $x(R)\to\infty$\textup{)} is $\kappa^{\rm sub}_K=\kappa_K=2^l6^s\,m_K$. When $l+s\ge1$
it is smaller than the constant $4^l16^sm_K=2^l(8/3)^s\kappa_K$ of the full box.
\end{proposition}

\begin{proof}
The cardinalities and the upper bounds
$D(S^\diamond)\le(\kappa_K+o(1))|S^\diamond|/\sqrt{\log|S^\diamond|}$ and
$D(M(\fa,R))\le(4^l16^sm_K+o(1))|M(\fa,R)|/\sqrt{\log|M(\fa,R)|}$ are \cite[Theorem~6.5]{norms}:
$D(S)$ is the number of norms of nonzero differences of $S$, by \eqref{nc:eq:DS}, and these
are counted by type with the count of norms by type. All quantities are unchanged when $R$
is replaced by $\epsilon R$, $\epsilon\in\cO_K^\times$, so we may take $R$ balanced.

\emph{Lower bound for the diamond.} For large $x(R)$ the sets $S^\diamond(\fa,R)$ satisfy
the hypothesis of Theorem~\ref{nc:thm:main} with $\delta=\frac12\,2^{-l}6^{-s}$, for every
$R$, because $\vol(R\cdot\mathsf D^\diamond)=2^{-l}6^{-s}\vol\sB(R)$ for the window
$\mathsf D^\diamond$ of the diamond. So for every $\tau_0\in(0,1)$,
$D(S^\diamond)\ge(1-\tau_0)\kappa_K|S^\diamond|/\sqrt{\log|S^\diamond|}$ once
$|S^\diamond|\ge n_1(K,[\fa],\delta,\tau_0)$.

\emph{Lower bound for the full box.} Let $R^{(i)}$ be balanced with $x_i\to\infty$ and
$S_i=M(\fa,R^{(i)})$. For every box $I$ and coset $a+M\ha$ the lattice point count gives
$\lambda_i(I\times(a+M\ha))\to m((I\cap\sB_1)\times(a+M\ha))$; so $\lambda_i\to F\,dm$ with
$F$ the indicator function of $\sB_1\times\ha$. Then $H=F\star\tilde F$ is
$H(w,a)=\Leb(\sB_1\cap(\sB_1+w))$, which is positive exactly when $|w_\sigma|<2$ for all
$\sigma$. Let $(t,\delta)\in\cD_\Psi$ with $|t_\rho|<4$ for all $\rho$. The fibre
$\bN^{-1}(t)$ contains a point $w$ with $|w_{\sigma_\rho}|=|w_{\sigma'_\rho}|=\sqrt{|t_\rho|}<2$;
$H$ is positive and continuous there, and $\sigma_{t,\delta}$ charges every neighbourhood of
$(w,y)$ for $y$ in the finite part of the fibre (Lemma~\ref{nc:lem:fibreprops}(a)). So
$\Psi_H(t,\delta)>0$, and $(\Leb\times\sn)\{\Psi_H>0\}\ge\vol\fT_4=4^g2^l\pi^s$. By
Proposition~\ref{nc:prop:limit}, $\liminf D(S_i)/\sa(x_i)\ge\vol(\fT_4)\,\beta_K/\covol(\fn_0)$,
which is the upper bound.

\emph{The sharp constant.} $\kappa^{\rm sub}_K\ge\kappa_K$ is Theorem~\ref{nc:thm:main}. For
$\delta<2^{-l}6^{-s}$ the sets $S^\diamond(\fa,R)$ are admissible when $x(R)$ is large, so
$\kappa^{\rm sub}_K\le\kappa_K$.
\end{proof}

\begin{remark}[On the sharp constant]\label{nc:rem:sharp}
(1) In a CM field discs are extremal for the Euclidean two-set inequality, and for this
reason the full model set has the extremal constant. Boxes are not extremal for the
hyperbolic norm: the full box has $4^l16^sm_K$, while the diamond, a subset of positive
density, has $2^l6^sm_K$, and by Theorem~\ref{nc:thm:main} no dense subset has less.
(2) The diamond is not the only extremal window. The problem at a Lorentzian place is
invariant under $(x,y)\mapsto(ax,y/a)$, and correspondingly $S^\diamond(\fa,R)$ attains the
constant for every shape of $R$. We do not classify the limit functions $F$ of
Proposition~\ref{nc:prop:limit} that attain $\kappa_K$.
\end{remark}
\section{Proofs of the rigidity theorems}\label{qr:sec:main}

We prove Theorems~\ref{qr:thm:introC} and~\ref{qr:thm:introD} and
Corollary~\ref{qr:cor:introE}. The arithmetic input is the same in all of them: the
statement $\mathrm{MS}^*(K_0,\kappa)$ for $\kappa<\kappa_{K_0}$
(Theorem~\ref{qr:thm:MSall}) and the gap (Theorem~\ref{qr:thm:gap}). The structural
input is Theorem~\ref{qr:thm:B2} in Section~\ref{qr:sub:pricemain} and
Hypothesis~\ref{qr:hyp:G} in Section~\ref{qr:sub:goelmain}.

\subsection{Rigidity on Price's assertions}\label{qr:sub:pricemain}

\begin{theorem}[Conditional main theorem]\label{qr:thm:main}
Assume \textup{(A)}, \textup{(B$'[c_1,c_0,\delta]$)} and
\textup{(C$[\theta,\delta_0,C_0,T_\theta]$)} of Hypothesis~\ref{qr:hyp:BC}, with
$\delta<\delta_0/3$, and let $\kappa_0>0$ be such that $\mathrm{MS}^*(\kappa_0)$ of
Definition~\ref{qr:def:MSstar} holds. Let
\[
   0<c\le\min(c_1,1),\qquad c<c_0\,\min(\theta,\kappa_0).
\]
Then there are $n_0$, $T_*$ and $s\in(0,1)$ such that every planar set $P$ with
$n\ge n_0$ points and $D(P)\le c\,n/\sqrt{\log 2n}$ satisfies:
\begin{enumerate}[leftmargin=2.2em,itemsep=2pt]
\item $K(P)=\Q(\sqrt{-3})$; equivalently, $P$ is similar to a subset of the triangular
lattice $\Z[\omega]$.
\item There are a similarity $\varphi$ with $\varphi(P)\subset\Q(\omega)$, an integer
$1\le M\le\exp(1.04\,e^{T_*})$, a radius $R$ and a subset $S\subseteq P$ with
$|S|\ge(1-s)c_0n$ such that $\varphi(S)$ lies in the disc $\{|z|\le R\}$ of the lattice
$\frac1M\Z[\omega]$, and this disc contains at most $C(T_*)\,n$ lattice points. So a
positive proportion of $P$ is a subset of bounded density of a lattice disc.
\item Every $x\in P\setminus S$ has $\varphi(x)\in\frac1m\Z[\omega]$ with
$m\le C(T_*)\,n^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
Choose $s\in(0,1)$ with $s\le1-c/(\theta c_0)$ and $c<\kappa_0(1-s)c_0$; this is possible
because $c<\theta c_0$ and $c<\kappa_0c_0$. Let $T_*$ and $n_0'$ be given by
Theorem~\ref{qr:thm:B2} for $c$ and $s$, and let $n\ge n_0'$. By that theorem there is
$S\subseteq P$ with $|S|\ge(1-s)c_0n$ that admits a box of parameter $T_*$ with a field
$K_0$, an ideal $\fa$, radii $R_\sigma$ and a similarity $\varphi$; moreover
$K(P)=K(S)\subseteq K_0$ and $\varphi(P)\subset K_0$. The field $K_0$ is stable under
conjugation by the definition of a box. It is not real: $\varphi(S)\subset K_0$, and
$S$ is not collinear, since a collinear set of $|S|$ points has at least
$|S|-1>D(P)$ distances for large $n$. By the Hermite--Minkowski theorem $K_0$ belongs to
a finite set $\cL(T_*)$ of subfields of $\C$, because $\log|\disc K_0|\le T_*$: there
are finitely many number fields of bounded discriminant, and each has finitely many
embeddings in $\C$. The set $\cL(T_*)$ is determined before $n$ is taken large.

\emph{The box set is a dense subset of a model set.} By Lemma~\ref{qr:lem:boxMS}, with
$M=\operatorname{lcm}(1,\dots,\lfloor e^{T_*}\rfloor)\le\exp(1.04\,e^{T_*})$,
$\fa_1=M^{-1}\fa$ and $d=[K_0:\Q]$,
\[
  \varphi(S)\subseteq M(\fa_1,R)\qquad\text{and}\qquad
  |S|\ \ge\ \delta'\,\frac{\prod_\sigma R_\sigma}{N\fa_1},\qquad \delta'=e^{-T_*}M^{-d}>0 .
\]
Since $d\le(\log T_*)^3$, the number $\delta'$ is bounded below in terms of $T_*$ alone.
The ideal class of $\fa_1$ is one of the $h_{K_0}$ classes of a field $K_0\in\cL(T_*)$.
Let $n_1^*$ be the maximum of the numbers $n_1(K_0,[\fa_1],\delta',\kappa_0)$ of
$\mathrm{MS}^*(K_0,\kappa_0)$ over these finitely many data: the fields of $\cL(T_*)$
other than $\Q(\sqrt{-3})$ that are not real, their ideal classes, and the finitely many
values of $\delta'=e^{-T_*}M^{-d}$, $d\le(\log T_*)^3$ (a smaller $\delta'$ is a weaker
hypothesis on $S$, so one may also take the smallest of them).

\emph{Contradiction unless $K_0=\Q(\sqrt{-3})$.} Suppose $K_0\ne\Q(\sqrt{-3})$ and
$n\ge\max(n_0',\,n_1^*/((1-s)c_0))$, so that $|S|\ge n_1^*$. By
$\mathrm{MS}^*(K_0,\kappa_0)$, by the monotonicity of $t/\sqrt{\log t}$ for $t\ge2$, and
by the choice of $s$,
\[
  D(P)\ \ge\ D(S)\ \ge\ \kappa_0\frac{|S|}{\sqrt{\log|S|}}\ \ge\
  \kappa_0(1-s)c_0\,\frac{n}{\sqrt{\log n}}\ >\ c\,\frac{n}{\sqrt{\log 2n}}\ \ge\ D(P),
\]
which is absurd. Hence $K_0=\Q(\sqrt{-3})$. The field $K(P)\subseteq K_0$ is not real, so
$K(P)=\Q(\sqrt{-3})$, and item~1 follows from Proposition~\ref{qr:prop:quadratic}.

\emph{Items 2 and 3.} $\fa_1$ is a fractional ideal of the principal ideal domain
$\Z[\omega]$; after composing $\varphi$ with a multiplication by an element of
$\Q(\omega)$ we may assume $\fa_1=\frac1M\Z[\omega]$. The two radii of the box are equal,
$R_\sigma=R$, the model set $M(\fa_1,R)$ is the disc of radius $R$ of the lattice
$\frac1M\Z[\omega]$, and the number of its points is at most
$C\,(1+R^2/N\fa_1)\le C'|S|/\delta'$. Item~3 is item~3 of Theorem~\ref{qr:thm:B2}.

\end{proof}

\begin{remark}\label{qr:rem:mainremarks}
(1) The proof does not use Lemma~\ref{qr:lem:boxfield}. By that lemma $K(S)=K_0$ for large
$n$, so the hypothesis $\mathrm{MS}^*(K_0,\cdot)$ is used only for $K_0=K(P)$, and
``$K_0$ is a CM field'' is a property of $P$. This is what makes the next corollary
meaningful. (2) Item~1 is a statement about the field. Items 2 and 3 are statements
about the position of $P$ in the lattice; item~3 is weak, as in Theorem~\ref{qr:thm:B2}.
(3) If $\mathrm{MS}^*(K_0,\kappa_0)$ is known only for the fields $K_0$ in a family
$\mathcal F$ of fields, the same proof gives that the box field $K_0$ is
$\Q(\sqrt{-3})$ or is not in $\mathcal F$; since $K_0=K(P)$ for large $n$ by
Lemma~\ref{qr:lem:boxfield}, applied to the finitely many fields of $\cL(T_*)$, the
conclusion is: $K(P)=\Q(\sqrt{-3})$ or $K(P)\notin\mathcal F$.
\end{remark}

\begin{corollary}[The CM case]\label{qr:cor:CMcase}
Assume \textup{(A)}, \textup{(B$'[c_1,c_0,\delta]$)} and
\textup{(C$[\theta,\delta_0,C_0,T_\theta]$)} of Hypothesis~\ref{qr:hyp:BC}, with
$\delta<\delta_0/3$. Let $0<c\le\min(c_1,1)$ and $c<c_0\min(\theta,\csq)$. Then every
sufficiently large planar set $P$ with $D(P)\le c\,n/\sqrt{\log 2n}$ has
\[
   K(P)=\Q(\sqrt{-3})\qquad\text{or}\qquad K(P)\ \text{is not a CM field}.
\]
\end{corollary}
\begin{proof}
By Corollary~\ref{qr:cor:MSstarCM}, $\mathrm{MS}^*(K_0,\kappa_0)$ holds for every
$\kappa_0<\csq$ and every CM field $K_0\ne\Q(\sqrt{-3})$. Choose $\kappa_0$ with
$c<c_0\kappa_0$ and apply Remark~\ref{qr:rem:mainremarks}(3) with $\mathcal F$ the family
of CM fields other than $\Q(\sqrt{-3})$.
\end{proof}

The next theorem has no exceptional fields; it uses Theorem~\ref{nc:thm:main} for all
fields, through Theorem~\ref{qr:thm:MSall}. It is Theorem~\ref{qr:thm:introC}.

\begin{theorem}[Theorem C]\label{qr:thm:headline}
Assume Hypothesis~\ref{qr:hyp:P}, and let $c<0.9\,\csq$ \textup{(}by
\eqref{qr:eq:enclosures}, $0.9\,\csq=0.87573\ldots$\,, so every $c\le0.8757$ is
allowed\textup{)}. There is $n_0=n_0(c)$ such that
every planar set $P$ with $n\ge n_0$ points and
\[
   D(P)\ \le\ c\,\frac{n}{\sqrt{\log 2n}}
\]
has $K(P)=\Q(\sqrt{-3})$; equivalently, $P$ is similar to a subset of the triangular
lattice $\Z[\omega]$.

Moreover, let $c'$ be any number with $c'<0.9$. There are constants $T_*$ and $C$,
depending only on $c$ and $c'$, such that for $n\ge n_0(c,c')$ there are a similarity
$\varphi$ with $\varphi(P)\subset\Q(\omega)$, an integer $1\le M\le\exp(1.04\,e^{T_*})$
and a subset $S\subseteq P$ with $|S|\ge c'n$ for which $\varphi(S)$ lies in a disc of
the lattice $\frac1M\Z[\omega]$ that contains at most $C\,n$ lattice points; and every
$x\in P\setminus S$ has $\varphi(x)\in\frac1m\Z[\omega]$ for an integer
$1\le m\le C\,n^2$. The thresholds are not effective.
\end{theorem}

\begin{proof}
We may assume $c>0$. \emph{The constants.} Since $c<0.9\,\csq$ and $\csq<1$ we can
choose, in this order, numbers $\kappa_0$, $\alpha$, $c_0$, $\theta$, $c_1$ with
\begin{equation}\label{qr:eq:constants}
   \kappa_0<\csq,\qquad \frac{c}{\kappa_0}<\alpha<c_0<0.9,\qquad
   \frac c\alpha<\theta<1,\qquad c<c_1<1 ,
\end{equation}
so that $c<\alpha\min(\theta,\kappa_0)$. \textup{(}For instance, for every
$c\le0.8755$: $\kappa_0=0.9730$, $\alpha=0.89995$, $c_0=0.89999$, $\theta=0.99$,
$c_1=0.95$, since $0.9730\cdot0.89995=0.87565\ldots$\,.\textup{)} By
Hypothesis~\ref{qr:hyp:P} there are $\delta_0$, $C_0$, $T_\theta$ and
$\delta<\delta_0/3$ such that \textup{(A)}, \textup{(B$'[c_1,c_0,\delta]$)} and
\textup{(C$[\theta,\delta_0,C_0,T_\theta]$)} hold. Put $s=1-\alpha/c_0\in(0,1)$, so that
$(1-s)c_0=\alpha$, $s\le1-c/(\theta c_0)$ and $c<\kappa_0(1-s)c_0$; this $s$ is an
admissible choice in the proof of Theorem~\ref{qr:thm:main}. After the constants, the
number $T_*$ is chosen \textup{(}in Theorem~\ref{qr:thm:B2}, in terms of $s$, $C_0$,
$T_\theta$\textup{)}, then the finite list $\cL(T_*)$ of fields and the thresholds of
$\mathrm{MS}^*$ for them, and only then is $n$ taken large. The statement
$\mathrm{MS}^*(\kappa_0)$ holds: for every number field $K_0\subset\C$ that is stable
under conjugation, not real and different from $\Q(\sqrt{-3})$ we have
$\kappa_{K_0}\ge\csq>\kappa_0$ by Theorem~\ref{qr:thm:gap}, and then
$\mathrm{MS}^*(K_0,\kappa_0)$ holds by Theorem~\ref{qr:thm:MSall}. So all hypotheses of
Theorem~\ref{qr:thm:main} hold, with $0<c\le\min(c_1,1)$ and
$c<c_0\min(\theta,\kappa_0)$, and its item~1 is the first assertion.

\emph{The second paragraph.} Let $c'<0.9$. Make the choices
\eqref{qr:eq:constants} with the additional requirement $\alpha>c'$, that is,
\[
   \max\Bigl(c',\frac c{\kappa_0}\Bigr)<\alpha<c_0<0.9 ,
\]
which is possible because $c/\kappa_0<0.9$ for $\kappa_0<\csq$ close to $\csq$. With
$s=1-\alpha/c_0$ as above, the set $S$ of Theorem~\ref{qr:thm:main} has
$|S|\ge(1-s)c_0n=\alpha n\ge c'n$. Items 2 and 3 of that theorem, with this
$s$ and with $C$ the larger of the constants that occur, are the assertion. In item~3
the integer is $m=m_1M$, where $m_1\le8^de^{(6d+5)T_*}n^2$ is the integer of
Theorem~\ref{qr:thm:B2}, item~3, with $d=2$: after the normalisation
$\fa_1=\frac1M\Z[\omega]$ one has $\fa=\Z[\omega]$, the point $\varphi(s_1)$ lies in
$\frac1M\Z[\omega]$, and $m_1(\varphi(x)-\varphi(s_1))\in\Z[\omega]$.
\end{proof}

\begin{remark}[The numbers]\label{qr:rem:thresholds}
(1) The proof needs $c<c_0\kappa_0$ with $c_0<0.9$ and $\kappa_0$ below the constants
$\kappa_K$ of all fields other than $\Q(\sqrt{-3})$. The smallest of these is
$\csq=0.97303\ldots$\,, so the admissible range is $c<0.9\,\csq=0.87573\ldots$\,; it
contains every $c\le0.8757$. The number $0.9$ is a reading
of \cite{Price} (Remark~\ref{qr:rem:readings}(b)). The number $\theta$ is not binding,
since every $\theta<1$ is allowed. The binding field is $\Q(i)$; the fields that are not
CM play no role in the constant, but they must be excluded, and this needs
$\kappa_K\ge\csq$ for them, which Theorem~\ref{qr:thm:gap}(c) gives with a margin of a
factor $1.38$ in $\kappa_K^2$.

(2) For $c<0.9\,\ctri=0.63404\ldots$ the theorem is true and, by Remark~\ref{qr:rem:lower},
empty for large $n$. For $K_0=\Q(\sqrt{-3})$ the proof yields no contradiction, as it
must be: discs of $\Z[\omega]$ satisfy the hypothesis for every $c>\ctri$.

(3) What is not claimed. The lattice $\frac1M\Z[\omega]$ is similar to $\Z[\omega]$, so
the second paragraph says that $S$ has density at least $c'/C$ in a disc of a triangular
lattice. Nothing of this kind is claimed for $P$ as a whole. The lattice
$\frac1m\Z[\omega]$ of a point outside $S$ depends on the point and may be finer by a
factor of order $n^2$; so the similarity that maps all of $P$ into $\Z[\omega]$, which
exists because $P$ is finite and $\varphi(P)\subset\Q(\omega)$, may place $P$ very
sparsely.
\end{remark}

\begin{remark}[A lower bound on the same hypothesis]\label{qr:rem:lower}
Assume Hypothesis~\ref{qr:hyp:P}. Then for every $\varepsilon>0$ every sufficiently
large planar set has
\[
   D(P)\ \ge\ (0.9\,\ctri-\varepsilon)\,\frac{n}{\sqrt{\log n}},\qquad
   0.9\,\ctri=0.63404\ldots .
\]
Indeed, fix $c$ with $0.9\,\ctri<c<0.9\,\csq$, and let $c'<0.9$ be given.
If $D(P)>c\,n/\sqrt{\log 2n}$ there is nothing to prove for large $n$. Otherwise the
proof of Theorem~\ref{qr:thm:headline} gives a subset $S$ with $|S|\ge c'n$ and
$|S|\ge\delta'\prod_\sigma R_\sigma/N\fa_1$ inside a model set $M(\fa_1,R)$ of
$\Q(\sqrt{-3})$, with $\delta'>0$ depending only on $c$ and $c'$. By
$\mathrm{MS}^*(\Q(\sqrt{-3}),\kappa)$, which holds for every $\kappa<\ctri$
(Theorem~\ref{qr:thm:MSall}),
$D(P)\ge D(S)\ge\kappa\,c'\,n/\sqrt{\log n}$ for large $n$; let $\kappa\to\ctri$ and
$c'\to0.9$. The loss against the conjectured value $\ctri$ is the factor $0.9$, which
comes from the points outside the box. On Goel's theorem there is no loss
(Corollary~\ref{qr:cor:sharpconstant}).
\end{remark}

\subsection{Rigidity on Goel's structure theorem}\label{qr:sub:goelmain}

Goel's Theorem~6.1 places all but $\varepsilon n$ points in a box with a field from a
finite list, for every $\varepsilon>0$. This removes the factor $0.9$ of the previous
subsection, and it makes the constant $\kappa_{K(P)}$ a lower bound for
$D(P)\sqrt{\log n}/n$, up to $o(1)$, for every set with $O(n/\sqrt{\log n})$ distances.

\begin{theorem}[The constant of the field of a set with few distances]
\label{qr:thm:spectrum}
Assume Hypothesis~\ref{qr:hyp:G}, and let $c>0$. There is $n_0=n_0(c)$ such that for
every planar set $P$ with $n\ge n_0$ points and
\[
   D(P)\ \le\ c\,\frac{n}{\sqrt{\log 2n}}
\]
the field $K(P)$ is a number field, stable under complex conjugation and not real, with
\[
   \kappa_{K(P)}\ \le\ c .
\]
Moreover $K(P)$ belongs to the finite set $\mathcal K_{\max(c,1)}$ of
Hypothesis~\ref{qr:hyp:G}, and for every $\varepsilon\in(0,\frac12]$ and
$n\ge n_0(c,\varepsilon)$ the field $K$ and the similarity $\varphi$ that
Hypothesis~\ref{qr:hyp:G} provides for $P$, $C=\max(c,1)$ and $\varepsilon$ satisfy
$K=K(P)$ and $\varphi(P)\subset K(P)$.
\end{theorem}

\begin{proof}
Put $C=\max(c,1)$, so that $D(P)\le C\,n/\sqrt{\log 2n}$, and let $\mathcal K_C$ be the
finite set of fields of Hypothesis~\ref{qr:hyp:G}.

\emph{Step 1: the field of Goel's box is $K(P)$.} Let $\varepsilon\in(0,\frac12]$ and
$n\ge n_2(C,\varepsilon)$, and let $K\in\mathcal K_C$, $\varphi$ and $S\subseteq P$ be
as in Lemma~\ref{qr:lem:goelbox}. By part (c) of that lemma $S$ admits a box with field
$K$ and a parameter $T$, where the pair $(K,T)$ belongs to a finite set determined by
$C$ and $\varepsilon$. By Lemma~\ref{qr:lem:boxfield}, $K(S)=K$ as soon as $|S|$ exceeds
the largest of the finitely many numbers $n_2(K,T)$ of that lemma; since
$|S|\ge n/2$, this holds for $n\ge n_3(C,\varepsilon)$. Next, $2D(P)\le
2C\,n/\sqrt{\log 2n}<n/2\le|S|$ as soon as $\log 2n>16C^2$, and then
Theorem~\ref{qr:thm:robust}(b) gives $K(S)=K(P)$. So $K(P)=K$ for
$n\ge n_0(c,\varepsilon)$. In particular $K(P)$ is a number field, stable under
conjugation and not real, and $K(P)\in\mathcal K_C$. Finally $\varphi(P)\subset K$: fix
two points $a\ne b$ of $S$; for $z\in P$,
\[
   \frac{\varphi(z)-\varphi(a)}{\varphi(b)-\varphi(a)}=\frac{z-a}{b-a}\in K(P)=K,
\]
because $\varphi$ is a direct similarity, and $\varphi(a),\varphi(b)\in K$.

\emph{Step 2: the constant.} Let $\mathcal K'$ be the set of the fields
$K\in\mathcal K_C$ with $\kappa_K>c$. It is finite, so there is $\eta\in(0,\frac12]$ with
\[
   (1-\eta)^2\,\kappa_K\ >\ c\qquad\text{for all }K\in\mathcal K' .
\]
Apply Step 1 with $\varepsilon=\eta$. By Lemma~\ref{qr:lem:goelbox}(a),(b),
$\varphi(S)\subseteq M(\cO_K,R)$ and $|S|\ge\delta'\prod_\sigma R_\sigma/N\cO_K$, where
$(K,\delta')$ belongs to a finite set determined by $C$ and $\eta$. By
Theorem~\ref{qr:thm:MSall} the statement $\mathrm{MS}^*(K,(1-\eta)\kappa_K)$ holds. Let
$n_1^*$ be the largest of the numbers $n_1(K,[\cO_K],\delta',(1-\eta)\kappa_K)$ over
these finitely many pairs, and let $n\ge2n_1^*$, so that $|S|\ge n_1^*$. Distances are
preserved up to a common factor by $\varphi$, so $D(S)=D(\varphi(S))$. Suppose that
$K\in\mathcal K'$. The function $t\mapsto t/\sqrt{\log t}$ increases for $t\ge2$, and
$|S|\ge(1-\eta)n$, so
\[
  D(P)\ \ge\ D(S)\ \ge\ (1-\eta)\kappa_K\frac{|S|}{\sqrt{\log|S|}}\ \ge\
  (1-\eta)^2\kappa_K\,\frac{n}{\sqrt{\log n}}\ >\ c\,\frac{n}{\sqrt{\log 2n}}\ \ge\ D(P),
\]
which is absurd. Hence $K\notin\mathcal K'$, that is, $\kappa_K\le c$; and $K=K(P)$ by
Step 1.
\end{proof}

The threshold $n_0(c)$ depends on the unspecified thresholds and constants of
Hypothesis~\ref{qr:hyp:G} and on the thresholds of Theorem~\ref{qr:thm:MSall}, which are
not effective. The proof uses from \cite{Goel} only the statement quoted as
Hypothesis~\ref{qr:hyp:G}; that every point of $P$ lies in the field, which is his
Theorem~5.2, came from Theorem~\ref{qr:thm:robust}.

\begin{theorem}[Theorem D]\label{qr:thm:goelmain}
Assume Hypothesis~\ref{qr:hyp:G}, and let $c<\csq=0.97303\ldots$\,. There is $n_0=n_0(c)$
such that every planar set $P$ with $n\ge n_0$ points and
\[
   D(P)\ \le\ c\,\frac{n}{\sqrt{\log 2n}}
\]
has $K(P)=\Q(\sqrt{-3})$; equivalently, $P$ is similar to a subset of the triangular
lattice $\Z[\omega]$. Moreover, for every $\varepsilon\in(0,\frac12]$ there are
$C=C(c,\varepsilon)$ and $n_0(c,\varepsilon)$ such that for $n\ge n_0(c,\varepsilon)$
there is a direct similarity $\varphi$ with $\varphi(P)\subset\Q(\omega)$ that maps all
but at most $\varepsilon n$ points of $P$ into a disc of $\Z[\omega]$ containing at most
$C\,n$ lattice points. The constant $\csq$ cannot be replaced by a larger one: for every
$c>\csq$ the sets $P_\varrho=\{z\in\Z[i]:|z|\le\varrho\}$ satisfy
$D(P_\varrho)\le c\,n/\sqrt{\log 2n}$ for all large $\varrho$, and $K(P_\varrho)=\Q(i)$.
The thresholds are not effective.
\end{theorem}

\begin{proof}
We may assume $c>0$. By Theorem~\ref{qr:thm:spectrum}, for $n\ge n_0(c)$ the field
$K(P)$ is a number field, stable under conjugation and not real, with
$\kappa_{K(P)}\le c<\csq$. By Theorem~\ref{qr:thm:gap} every such field other than
$\Q(\sqrt{-3})$ has $\kappa_K\ge\csq$: this is the value for $\Q(i)$, the bound
$1.066$ for the other CM fields, and the bound $1.143$ for the fields that are not CM.
Hence $K(P)=\Q(\sqrt{-3})$, and $P$ is similar to a subset of $\Z[\omega]$ by
Proposition~\ref{qr:prop:quadratic}.

Let $\varepsilon\in(0,\frac12]$. By the last sentence of
Theorem~\ref{qr:thm:spectrum}, for $n\ge n_0(c,\varepsilon)$ the field of
Hypothesis~\ref{qr:hyp:G} for $P$ and $\varepsilon$ is $K=K(P)=\Q(\omega)$, of degree
$d=2$ and with $\cO_K=\Z[\omega]$, and $\varphi(P)\subset\Q(\omega)$. So at least
$(1-\varepsilon)n$ points $z$ of $P$ have $\varphi(z)\in\Z[\omega]$ and
$|\varphi(z)|\le M_\varepsilon\sqrt n$. A disc of radius $\varrho\ge1$ contains at most
$9\varrho^2$ points of $\Z[\omega]$ (the open discs of radius $\frac12$ about them are
disjoint and lie in the disc of radius $\varrho+\frac12\le\frac32\varrho$; compare
areas), so $C=9M_\varepsilon^2$ serves, with
$M_\varepsilon=M_\varepsilon(\max(c,1))$, which we may assume to be at least $1$.

\emph{Sharpness.} The set $P_\varrho$ has $n=\pi\varrho^2+O(\varrho)$ points, and its
squared distances are the positive integers up to $4\varrho^2$ that are sums of two
squares and occur as $|z-w|^2$; there are at most $(b+o(1))\,4\varrho^2/
\sqrt{\log(4\varrho^2)}$ of them by the theorem of Landau, so
$D(P_\varrho)\le(\frac4\pi b+o(1))\,n/\sqrt{\log n}=(\csq+o(1))\,n/\sqrt{\log n}$. (There
is equality, by Theorem~\ref{qr:thm:B}(a); only the upper bound is needed.) The set
$P_\varrho$ contains $0,1,i$, so $K(P_\varrho)=\Q(i)$, and $P_\varrho$ is not similar to
a subset of $\Z[\omega]$ by Proposition~\ref{qr:prop:quadratic}.
\end{proof}

\begin{corollary}[The sharp constant in the distinct distances problem]
\label{qr:cor:sharpconstant}
Assume Hypothesis~\ref{qr:hyp:G}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item For every $c<1.066$ there is $n_0(c)$ such that every planar set $P$ with
$n\ge n_0(c)$ points and $D(P)\le c\,n/\sqrt{\log 2n}$ has $K(P)=\Q(\sqrt{-3})$ or
$K(P)=\Q(i)$; so $P$ is similar to a subset of $\Z[\omega]$ or to a subset of a lattice
$\frac1m\Z[i]$.
\item As $n\to\infty$,
\[
   \min_{|P|=n}D(P)\ =\ (\ctri+o(1))\,\frac{n}{\sqrt{\log n}} ,
\]
where the minimum is over all planar sets with $n$ points.
\item As $k\to\infty$,
\[
   g(k)=\Bigl(\frac1{\ctri}+o(1)\Bigr)\,k\sqrt{\log k}\qquad\text{and}\qquad
   g_=(k)=\Bigl(\frac1{\ctri}+o(1)\Bigr)\,k\sqrt{\log k} .
\]
\end{enumerate}
The upper bound in \textup{(b)} and the lower bounds in \textup{(c)} are unconditional.
\end{corollary}

\begin{proof}
(a) By Theorem~\ref{qr:thm:spectrum}, $\kappa_{K(P)}\le c<1.066$, and by
Theorem~\ref{qr:thm:gap} this leaves the two fields. If $K(P)=\Q(i)$, then $P$ is
similar to a subset of $\Q(i)$ by Proposition~\ref{qr:prop:quadratic}, and a finite
subset of $\Q(i)$ lies in $\frac1m\Z[i]$ for a suitable integer $m$.

(b) \emph{Lower bound.} Let $\varepsilon>0$ and $c=\ctri-\varepsilon$. If a set $P$ with
$n\ge n_0(c)$ points had $D(P)\le c\,n/\sqrt{\log 2n}$, then
$\kappa_{K(P)}\le c<\ctri$ by Theorem~\ref{qr:thm:spectrum}, which contradicts the last
sentence of Theorem~\ref{qr:thm:gap}. So $D(P)>(\ctri-\varepsilon)\,n/\sqrt{\log 2n}\ge
(\ctri-2\varepsilon)\,n/\sqrt{\log n}$ for all large $n$.

\emph{Upper bound.} Let $N(\varrho)=(2\pi/\sqrt3)\varrho^2+O(\varrho)$ be the number of
points of $\Z[\omega]$ in the disc $|z|\le\varrho$. Given $n$, let $\varrho$ be the
smallest radius with $N(\varrho)\ge n$; then $(2\pi/\sqrt3)\varrho^2=n+O(\sqrt n)$. Let
$P$ consist of $n$ points of that disc. The squared distances of $P$ are integers of the
form $a^2+ab+b^2$ not exceeding $4\varrho^2$, so by Bernays's theorem
\[
   D(P)\ \le\ B(4\varrho^2)=(C_3+o(1))\,\frac{4\varrho^2}{\sqrt{\log(4\varrho^2)}}
   =\Bigl(C_3\,\frac{2\sqrt3}{\pi}+o(1)\Bigr)\frac{n}{\sqrt{\log n}}
   =(\ctri+o(1))\,\frac{n}{\sqrt{\log n}} .
\]

(c) The lower bounds are Proposition~\ref{qr:prop:applies}(a) and
Lemma~\ref{qr:lem:exactk} below, which do not depend on this corollary, and
$g_=(k)\le g(k)$. For the upper bound let $P$ have $n=g(k)$ points and at most $k$
distances; $n\ge k+1\to\infty$. By (b), $k\ge D(P)\ge(\ctri-\varepsilon)\,
n/\sqrt{\log n}$ for large $k$. Hence $n\le C\,k\sqrt{\log n}$, so
$\log n\le\log k+O(\log\log n)$ and $\log n\sim\log k$, and then
$n\le(1/(\ctri-\varepsilon)+o(1))\,k\sqrt{\log k}$.
\end{proof}

Part (b) is the conjecture of Balaji et al.\ \cite[Conjecture~4.1]{balaji}. It is a
statement about constants, and it is as conditional as Hypothesis~\ref{qr:hyp:G}.

\begin{remark}[The spectrum of constants]\label{qr:rem:spectrum}
Theorem~\ref{qr:thm:spectrum} attaches to a sequence of sets $P_j$ with
$|P_j|\to\infty$ and $D(P_j)\le C\,|P_j|/\sqrt{\log|P_j|}$ a sequence of fields from a
finite list, and bounds $\liminf D(P_j)\sqrt{\log|P_j|}/|P_j|$ from below by the
smallest constant $\kappa_K$ of a field that occurs infinitely often. Every value is
attained: by Theorem~\ref{qr:thm:introA}, for every $K$ there are sets with field $K$
and $D\sim\kappa_K\,n/\sqrt{\log n}$ (that the field of a model set or of a diamond
subset of $K$ is $K$ follows from Lemma~\ref{qr:lem:boxfield}). So, on
Hypothesis~\ref{qr:hyp:G}, the numbers $\kappa_K$ are exactly the possible asymptotic
minima of $D(P)\sqrt{\log n}/n$ over the sets with a given field, and the three smallest
levels are $\ctri$, $\csq$ and a number that is at least $1.066$. We do not know the
third level: it is at most $c_{\Q(\sqrt{-7})}=1.2207$ \cite[Table~1]{norms}, and a
smaller value could only belong to a CM field of degree at least $4$ or to a field that
is not CM. Unconditionally we
do not know that the set of fields $K$ with $\kappa_K<c$ is finite for every $c$; on
Hypothesis~\ref{qr:hyp:G} this follows for the fields that occur as $K(P)$ for
arbitrarily large sets with $D(P)\le c\,n/\sqrt{\log 2n}$, which by
Theorem~\ref{qr:thm:introA} are all fields with $\kappa_K<c$. So Goel's finiteness
theorem implies a statement of pure number theory: for every $c$ there are only finitely
many number fields $K\subset\C$, stable under conjugation and not real, with
$\kappa_K<c$.
\end{remark}

\subsection{Extremal sets: the conjectures of Erd\H{o}s and Fishburn}\label{qr:sub:EF}

Let $B(x)$ be the number of integers $1\le m\le x$ of the form $a^2+ab+b^2$; we call
these integers \emph{Loeschian}. They are the squared distances between distinct points
of $\Z[\omega]$. Bernays \cite{bernays} proved $B(x)=(C_3+o(1))\,x/\sqrt{\log x}$; we use
the statement and the value $C_3=0.638909\ldots$ as given by Moree and Osburn
\cite[(2.3) and Theorem~4]{moree-osburn}. Recall $\ctri=C_3\cdot2\sqrt3/\pi$ and
$1/\ctri=1.41944\ldots$\,.

\begin{proposition}[Large sets with at most $k$ distances have few distances]
\label{qr:prop:applies}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item $g_\le(k)\ge(1/\ctri-o(1))\,k\sqrt{\log k}$ as $k\to\infty$.
\item Fix $\vartheta>0$, and let $\gamma(k)$ be a function with
$k+1\le\gamma(k)$ and $\gamma(k)\ge(1/\ctri-o(1))\,k\sqrt{\log k}$, for instance
$\gamma=g_\le$. Every planar set $P$ with $D(P)\le k$ and
$n=|P|\ge\vartheta\,\gamma(k)$ points satisfies
\[
   D(P)\ \le\ \Bigl(\frac{\ctri}{\vartheta}+o(1)\Bigr)\frac{n}{\sqrt{\log 2n}},
\]
where $o(1)$ tends to $0$ as $k\to\infty$, uniformly in $P$; and
$n\ge\vartheta(k+1)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Let $x_k$ be the largest integer with $B(x_k)\le k$ and $\varrho=\sqrt{x_k}/2$. The
disc $\{z\in\Z[\omega]:|z|\le\varrho\}$ has $(2\pi/\sqrt3)\varrho^2+O(\varrho)$ points,
and its squared distances are Loeschian numbers not exceeding $4\varrho^2=x_k$. So it
has at most $k$ distances, and $g_\le(k)\ge(\pi/(2\sqrt3))\,x_k(1+o(1))$. Since
$B(x_k+1)>k$, Bernays's theorem gives $x_k\ge(1/C_3-o(1))\,k\sqrt{\log x_k}$ and
$\log x_k\sim\log k$. (The construction and the constant are those of
\cite[Section~4.3]{balaji}.)

(b) First $g_\le(k)\ge k+1$, because $k+1$ equally spaced points on a line have $k$
distances; so $\gamma=g_\le$ is admissible by (a), and $n\ge\vartheta(k+1)$ for every
admissible $\gamma$. The function $t\mapsto\sqrt{\log(2t)}/t$ is decreasing for
$t\ge1$, hence
\[
   \frac{D(P)\sqrt{\log 2n}}{n}\ \le\ \frac{k\sqrt{\log 2n}}{n}\ \le\
   \frac{k\sqrt{\log(2m)}}{m}\qquad\text{for every real }m\text{ with }1\le m\le n .
\]
By the hypothesis on $\gamma$ there are numbers $\epsilon_k\to0$, depending on $\gamma$
and $\vartheta$ only, such that $n\ge\vartheta\,\gamma(k)\ge m(k):=
(\vartheta/\ctri-\epsilon_k)\,k\sqrt{\log k}$, and $m(k)\ge1$ for large $k$. Take
$m=m(k)$. Then $\log(2m)=\log k+O(\log\log k)$, and the right-hand side is
$(\ctri/\vartheta+o(1))\sqrt{\log(2m)/\log k}=\ctri/\vartheta+o(1)$. The bound depends
on $k$, $\gamma$ and $\vartheta$ only, so it is uniform in $P$. \textup{(}An earlier form of this
proof bounded $n$ from above by the theorem of Guth and Katz; as the referee report
\cite{chatgpt-report} observed, the monotonicity makes this unnecessary.\textup{)}
\end{proof}

The convergence in (a) is slow. For discs of $\Z[\omega]$ the ratio
$D\sqrt{\log n}/n$ is $0.795$, $0.789$, $0.772$, $0.766$ at $n=367$, $1075$, $3259$,
$5815$, and $0.738$ at $n=10^6$, against the limit $\ctri=0.70449\ldots$\,; for discs of
$\Z[i]$ the limit is $\csq=0.97303\ldots$ and the value at $n=10^6$ is $1.014$.

\begin{corollary}[Large sets with $g_\le(k)$ points]\label{qr:cor:extremizers}
Assume Hypothesis~\ref{qr:hyp:G} and let $\vartheta>\ctri/\csq=0.72401\ldots$\,; or
assume Hypothesis~\ref{qr:hyp:P} and let
$\vartheta>\ctri/(0.9\,\csq)=0.80446\ldots$\,, for instance $\vartheta\ge0.805$. There is
$k_0=k_0(\vartheta)$ such that for every $k\ge k_0$ every planar set $P$ with at most $k$
distinct distances and at least $\vartheta\,g_\le(k)$ points has $K(P)=\Q(\sqrt{-3})$,
that is, is similar to a subset of the triangular lattice $\Z[\omega]$. In particular
this holds for the sets with at most $k$ distances and $g_\le(k)$ points, and
$g_\le(k)$ is attained by a subset of $\Z[\omega]$. The threshold is not effective.
\end{corollary}
\begin{proof}
On Hypothesis~\ref{qr:hyp:G} fix $c$ with $\ctri/\vartheta<c<\csq$; on
Hypothesis~\ref{qr:hyp:P} fix $c$ with $\ctri/\vartheta<c<0.9\,\csq$ \textup{(}for
$\vartheta\ge0.805$ one can take $c=0.8755$, since by \eqref{qr:eq:enclosures}
$\ctri/0.805<0.87516$ and $0.9\,\csq>0.87573$\textup{)}. By
Proposition~\ref{qr:prop:applies}(b) with $\gamma=g_\le$ there is $k_1$ such that
for $k\ge k_1$ every such $P$ has $D(P)\le c\,n/\sqrt{\log 2n}$. Let $n_0=n_0(c)$ be the
threshold of Theorem~\ref{qr:thm:goelmain}, respectively of
Theorem~\ref{qr:thm:headline}, and let $k_0\ge k_1$ be such that
$\vartheta(k_0+1)\ge n_0$. For $k\ge k_0$ the set $P$ has $n\ge\vartheta(k+1)\ge n_0$
points, and that theorem gives $K(P)=\Q(\sqrt{-3})$. A set with at most $k$ distances
and $g_\le(k)$ points exists, and it is similar to a subset of $\Z[\omega]$, with the same
number of points and of distances.
\end{proof}

Erd\H{o}s and Fishburn consider sets with exactly $k$ distances. We do not know that
$g_\le$ is strictly increasing, so $g_=(k)$ could be smaller than $g_\le(k)$ for some
$k$, and
then Corollary~\ref{qr:cor:extremizers} would not cover the sets with exactly $k$
distances and $g_=(k)$ points. The next lemma closes this gap. It is unconditional. Let
$g^\Lambda_=(k)$ be the largest size of a subset of $\Z[\omega]$ with exactly $k$
distinct distances. Both $g_=(k)$ and $g^\Lambda_=(k)$ are defined for every $k\ge1$,
since $k+1$ equally spaced points on a line of the lattice have exactly $k$ distances;
so $g_\le(k)\ge g_=(k)\ge g^\Lambda_=(k)\ge k+1$.

\begin{lemma}[Subsets of the triangular lattice with exactly $k$ distances]
\label{qr:lem:exactk}
As $k\to\infty$,
\[
   g_=(k)\ \ge\ g^\Lambda_=(k)\ \ge\ \Big(\frac1{\ctri}-o(1)\Big)\,k\sqrt{\log k} .
\]
The sets that show this are of the following kind: for $\varepsilon\in(0,\frac14]$ and
$k\ge k(\varepsilon)$, a set $Q^*\subset\Z[\omega]$ with exactly $k$ distinct distances
that consists of the points of $\Z[\omega]$ in a disc $\{|z|\le r\}$ with
$|\operatorname{Re}z|\le(1-\varepsilon)r$, of some further points of the disc
$\{|z|\le r+1\}$, and of at most $104\sqrt{r+1}+1$ points outside it.
\end{lemma}

\begin{proof}
Fix $\varepsilon\in(0,\frac14]$. For $\rho>0$ let
$\Omega_\rho=\{z\in\C:|z|\le\rho,\ |\operatorname{Re}z|\le(1-\varepsilon)\rho\}$, a convex
set symmetric about $0$, and $V_\rho=\Omega_\rho\cap\Z[\omega]$. These sets increase with
$\rho$. For a finite set $Q\subset\Z[\omega]$ let $\Delta(Q)$ be the set of the squared
distances $|p-q|^2$, $p\ne q$ in $Q$; its elements are Loeschian numbers, and
$D(Q)=|\Delta(Q)|$.

\emph{Step 1: all small Loeschian numbers occur.} Let $\rho\ge3$. Then every Loeschian
number $m\le(2\rho-2)^2$ lies in $\Delta(V_\rho)$. Indeed, $m=|d|^2$ for some
$d\in\Z[\omega]$. The six numbers $\pm d$, $\pm\omega d$, $\pm\omega^2d$ have the same
absolute value and their arguments differ by multiples of $60^\circ$, so we may assume
that the argument of $d$ lies in $[60^\circ,120^\circ]$; then
$|\operatorname{Re}d|\le|d|/2$. Every point of the plane is within $1/\sqrt3$ of a point
of $\Z[\omega]$. Choose $z\in\Z[\omega]$ with $|z+d/2|\le1/\sqrt3$. Then $z$ and $z+d$
are at distance at most $1/\sqrt3$ from $-d/2$ and $d/2$, so both have absolute value at
most $|d|/2+1/\sqrt3\le\rho-1+0.58<\rho$ and real part of absolute value at most
$|d|/4+0.58\le\rho/2+0.58\le\frac34\rho\le(1-\varepsilon)\rho$. So $z,z+d\in V_\rho$, and
$|(z+d)-z|^2=m$.

\emph{Step 2: one more point gives few new distances.} Let $r\ge7$ be an integer,
$R=r+1$, and let $V_r\subseteq Q\subseteq V_R$ and $p\in V_R\setminus Q$. Then
\[
   D(Q\cup\{p\})-D(Q)\ \le\ 104\sqrt R .
\]
Indeed, a new squared distance is $|p-q|^2$ for some $q\in Q$, it is a Loeschian number,
and by Step 1 it is larger than $(2r-2)^2=(2R-4)^2$. We count the points
$q\in\Z[\omega]$ with $|q|\le R$ and $|q-p|>2R-4$. Since $|q-p|\le|q|+|p|$ and $R\ge8$,
we have $p\ne0$. Write $q=-s\,e+u\,ie$ with $e=p/|p|$ and real $s,u$, so that
$s^2+u^2\le R^2$ and $|q-p|^2=(|p|+s)^2+u^2$. If $s<0$ then $(|p|+s)^2\le R^2$ and
$|q-p|^2\le2R^2<(2R-4)^2$, which is excluded. So $s\ge0$, and
\[
   (2R-4)^2<(R+s)^2+R^2-s^2=2R^2+2Rs,\qquad\text{hence}\qquad s>R-8+\frac8R>R-8 .
\]
Then $u^2\le R^2-s^2<R^2-(R-8)^2<16R$. So $q$ lies in a rectangle with sides $8$ and
$8\sqrt R$. The open discs of radius $\frac12$ about the points of $\Z[\omega]$ are
disjoint, so a rectangle with sides $a$ and $b$ contains at most $4(a+1)(b+1)/\pi$ of
these points; here this is at most $\frac{36}\pi(8\sqrt R+1)<104\sqrt R$.

\emph{Step 3: a chain of sets.} Let $r_0\ge7$ be an integer, to be chosen in Step 4 in
terms of $\varepsilon$. List the points of $\Z[\omega]\setminus V_{r_0}$ so that the
points of $V_{r+1}\setminus V_r$ come before those of $V_{r+2}\setminus V_{r+1}$, for
every integer $r\ge r_0$, and let $Q_0=V_{r_0}\subset Q_1\subset Q_2\subset\cdots$ be
obtained by adding the points one at a time in this order. The numbers $D(Q_i)$ do not
decrease, and they tend to infinity by Step 1. Let $k\ge D(Q_0)$ and let $i$ be the
largest index with $D(Q_i)\le k$. There is an integer $r\ge r_0$ with
$V_r\subseteq Q_i\subset Q_{i+1}\subseteq V_{r+1}$, and by Step 2 the number
$g:=k-D(Q_i)$ satisfies
\[
    0\ \le\ g\ <\ D(Q_{i+1})-D(Q_i)\ \le\ 104\sqrt{r+1} .
\]
Put $Q=Q_i$.

\emph{Step 4: exactly $g$ more distances.} Let $R=r+1$ as before, and consider the
points
\[
   y=r+2,\qquad w_t=-(r+2)+t\,(1+2\omega)=-(r+2)+t\sqrt3\,i\quad(0\le t\le g-1)
\]
of $\Z[\omega]$. They lie outside the disc $\{|z|\le R\}$, hence outside $Q$. We claim
that for $r\ge r_0(\varepsilon)$ the set $Q^*=Q\cup\{y,w_0,\dots,w_{g-1}\}$ (and $Q^*=Q$
if $g=0$) has exactly $D(Q)+g=k$ distinct distances.

The largest distance from the point $Y>R$ of the real axis to a point of $\Omega_R$ is
attained on the boundary of $\Omega_R$. On the two arcs of the circle $|z|=R$ the squared
distance is $Y^2+R^2-2Y\operatorname{Re}z$ with
$|\operatorname{Re}z|\le(1-\varepsilon)R$, and on the two vertical segments it is largest
at the end points, which lie on the arcs. So the largest squared distance is
$Y^2+R^2+2YR(1-\varepsilon)$. For $Y\le(1+\frac\varepsilon4)R$ this is at most
\[
   R^2\Big(\big(1+\tfrac\varepsilon4\big)^2+1+2\big(1+\tfrac\varepsilon4\big)(1-\varepsilon)\Big)
   =R^2\big(4-\varepsilon-\tfrac7{16}\varepsilon^2\big)\ \le\
   \Big(2R\big(1-\tfrac\varepsilon8\big)\Big)^2 .
\]
Let $r_0=r_0(\varepsilon)$ be so large that for $R\ge r_0+1$ one has $\varepsilon R\ge4$
and $\frac\varepsilon4R\ge4+104\sqrt{3R}$. Then $Y=r+2=R+1\le(1+\frac\varepsilon4)R$, so
every point of $\Omega_R$ is at distance at most $2R-\frac\varepsilon4R\le2R-4=2r-2$
from $y$. By the symmetry of $\Omega_R$ the same holds for $w_0=-y$, and since
$|w_t-w_0|=\sqrt3\,t<104\sqrt{3R}$, every point of $\Omega_R$ is at distance at most
$2R-\frac\varepsilon4R+104\sqrt{3R}\le2r-2$ from $w_t$. Moreover
$|w_t-w_{t'}|=\sqrt3\,|t-t'|<104\sqrt{3R}\le2r-2$. Therefore all the squared distances
between two points of $Q^*$, other than the numbers $|y-w_t|^2$, are Loeschian numbers
that are at most $(2R)^2=(2r+2)^2$ if both points are in $Q$ and at most $(2r-2)^2$
otherwise; those of the second kind lie in $\Delta(V_r)\subseteq\Delta(Q)$ by Step 1.
The remaining $g$ numbers are
\[
   |y-w_t|^2=(2r+4)^2+3t^2\qquad(0\le t\le g-1),
\]
which are distinct and larger than $(2r+2)^2$, hence not in $\Delta(Q)$. So
$\Delta(Q^*)$ is $\Delta(Q)$ together with these $g$ numbers, and $D(Q^*)=D(Q)+g=k$.

\emph{Step 5: the size.} The set $Q^*$ contains $V_r$. The region $\Omega_r$ is the disc
of radius $r$ without two caps, each contained in a rectangle with sides
$\varepsilon r$ and $2r\sqrt{2\varepsilon}$; so its area is at least
$\pi r^2(1-2\varepsilon^{3/2})$, and since it is convex with perimeter at most $2\pi r$,
\[
   |Q^*|\ \ge\ |V_r|\ \ge\ \frac{2}{\sqrt3}\,\pi r^2\big(1-2\varepsilon^{3/2}\big)-O(r) .
\]
On the other hand $k<D(Q_{i+1})\le D(V_{r+1})\le B(4(r+1)^2)$, because the squared
distances of $V_{r+1}$ are Loeschian numbers not exceeding $4(r+1)^2$. In particular
$r\to\infty$ as $k\to\infty$, and $\log k\le\log(4(r+1)^2)$. By Bernays's theorem,
$k\le(C_3+o(1))\,4r^2/\sqrt{\log(4(r+1)^2)}\le(C_3+o(1))\,4r^2/\sqrt{\log k}$, that is,
$4r^2\ge(1/C_3-o(1))\,k\sqrt{\log k}$. With $\ctri=C_3\cdot2\sqrt3/\pi$ this gives
\[
   g^\Lambda_=(k)\ \ge\ |Q^*|\ \ge\ \big(1-2\varepsilon^{3/2}-o(1)\big)\,
   \frac{\pi}{2\sqrt3}\cdot4r^2\ \ge\
   \big(1-2\varepsilon^{3/2}-o(1)\big)\,\frac{k\sqrt{\log k}}{\ctri} .
\]
Since $\varepsilon$ is arbitrary, the lemma follows.
\end{proof}

The truncation of the disc in the direction of the real axis is what makes Step 4
possible: a point just outside a full disc is far from many points near the opposite
end of the disc, and adding it creates up to about $\sqrt r$ new distances at once; a
point on the real axis outside the truncated disc is far from none of its points. The
lemma does not show that $g_\le$ or $g_=$ is strictly increasing, and it does not show
that $g_=(k)=g_\le(k)$; it bridges the two extremal problems only to first order, which
is what Corollary~\ref{qr:cor:exactk} needs. No eventual strict increase of either
function is used.

\begin{corollary}[Corollary E]\label{qr:cor:exactk}
Assume Hypothesis~\ref{qr:hyp:G} and let $\vartheta>\ctri/\csq=0.72401\ldots$\,; or
assume Hypothesis~\ref{qr:hyp:P} and let
$\vartheta>\ctri/(0.9\,\csq)=0.80446\ldots$\,, for instance $\vartheta\ge0.805$. There is
$k_0=k_0(\vartheta)$ such that for every $k\ge k_0$ every planar set $P$ with at most $k$
distinct distances and at least $\vartheta\,g_=(k)$ points has $K(P)=\Q(\sqrt{-3})$, that
is, is similar to a subset of the triangular lattice $\Z[\omega]$. In particular, for
every $k\ge k_0$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item every planar set with exactly $k$ distinct distances and $g_=(k)$ points is
similar to a subset of the triangular lattice;
\item every planar set with at most $k$ distinct distances and $g_\le(k)$ points is
similar to a subset of the triangular lattice;
\item $g_\le(k)$ and $g_=(k)$ are attained by subsets of the triangular lattice, and
$g_=(k)=g^\Lambda_=(k)$.
\end{enumerate}
On Hypothesis~\ref{qr:hyp:G} the proportion $\ctri/\csq$ cannot be replaced by a smaller
one: for every $\vartheta<\ctri/\csq$ and every large $k$ there is a subset of $\Z[i]$
with at most $k$ distinct distances and at least
$\vartheta\,g_\le(k)\ge\vartheta\,g_=(k)$
points that contains $0$, $1$ and $i$, and so is not similar to a subset of $\Z[\omega]$.
The threshold $k_0$ is not effective.
\end{corollary}

\begin{proof}
The statement for a number $\vartheta>1$ is contained in the statement for
$\vartheta=1$, so we assume $\vartheta\le1$. Let $P$ have at most $k$ distances and
$n=|P|\ge\vartheta\,g_=(k)$ points. By Lemma~\ref{qr:lem:exactk},
$g_=(k)\ge(1/\ctri-o(1))\,k\sqrt{\log k}$, and $g_=(k)\ge k+1$. So
Proposition~\ref{qr:prop:applies}(b) applies with $\gamma=g_=$ and gives
$D(P)\le(\ctri/\vartheta+o(1))\,n/\sqrt{\log 2n}$, uniformly in $P$, and
$n\ge\vartheta(k+1)$. The theorem of Guth and Katz is not needed.
From here the proof is that of Corollary~\ref{qr:cor:extremizers}, with the same choice
of $c$: for $k\ge k_0$ the set $P$ satisfies the hypothesis of
Theorem~\ref{qr:thm:goelmain}, respectively of Theorem~\ref{qr:thm:headline}, and
$K(P)=\Q(\sqrt{-3})$.

(i) Such a set has at most $k$ distances and $g_=(k)\ge\vartheta\,g_=(k)$ points.
(ii) Such a set has $g_\le(k)\ge g_=(k)$ points. (iii) Sets as in (i)
and (ii) exist, and their similar copies in $\Z[\omega]$ have the same numbers of points
and of distances; so $g^\Lambda_=(k)\ge g_=(k)$, and the reverse inequality is trivial.

\emph{Sharpness.} Let $r_2(x)$ be the number of integers $1\le m\le x$ that are sums of
two squares, so that $r_2(x)=(b+o(1))\,x/\sqrt{\log x}$ by Landau's theorem. Let $y_k$ be
the largest integer with $r_2(y_k)\le k$ and $\varrho=\sqrt{y_k}/2$. As in the proof of
Proposition~\ref{qr:prop:applies}(a), the disc $\{z\in\Z[i]:|z|\le\varrho\}$ has at most
$k$ distances and $(\pi/4)\,y_k(1+o(1))=(\pi/(4b)+o(1))\,k\sqrt{\log k}=
(1/\csq+o(1))\,k\sqrt{\log k}$ points. On Hypothesis~\ref{qr:hyp:G},
$g_\le(k)=(1/\ctri+o(1))\,k\sqrt{\log k}$ by
Corollary~\ref{qr:cor:sharpconstant}(c). So the
number of points of this disc is $(\ctri/\csq+o(1))\,g_\le(k)$, which exceeds
$\vartheta\,g_\le(k)$ for large $k$ if $\vartheta<\ctri/\csq$.
\end{proof}

Corollary~\ref{qr:cor:exactk} is Corollary~\ref{qr:cor:introE}. Since
$g_=(k)\le g_\le(k)$,
it contains Corollary~\ref{qr:cor:extremizers}. In \cite{erdos-fishburn} the function
$g(k)$ is the maximum number of points in the plane that determine exactly $k$ distances,
which is $g_=$, and Conjecture~1 there has two parts: for every $k\ge3$ some $g(k)$-point
subset of the triangular lattice has exactly $k$ distances, and for $k\ge7$ every
$g(k)$-point planar set that determines $k$ distances is similar to a subset of the
triangular lattice. Statement (i) is the second part
for every $k\ge k_0$, and the first part follows for these $k$, since such sets exist.
Among the questions at the end of \cite{erdos-fishburn}, our results do not address
whether $g(k)=g(k+1)$ for some $k$, whether $g(k+1)-g(k)\to\infty$, or whether in every
maximum set some point has all $k$ distances to the others. They also ask whether the
regular hexagonal pieces of the triangular lattice are maximum sets; we have not examined
this.

\begin{remark}[The proportions]\label{qr:rem:proportions}
(1) On Hypothesis~\ref{qr:hyp:G} the picture is complete at the level of proportions: a
set with at most $k$ distances and more than the proportion $\ctri/\csq$ (about
$72.4\%$) of the maximal number
of points lies in the triangular lattice, and below that proportion sets in the square
lattice appear. By Corollary~\ref{qr:cor:sharpconstant}(a) and the same argument, a set
with at most $k$ distances and at least $\vartheta\,g_\le(k)$ points, where
$\vartheta>\ctri/1.066=0.6608\ldots$\,, lies in the triangular lattice or in a square
lattice. We do not know what happens at the proportion $\ctri/\csq$ itself.

(2) On Hypothesis~\ref{qr:hyp:P} the proportion is $\ctri/(0.9\,\csq)=0.80446\ldots$\,,
so every $\vartheta\ge0.805$ is allowed. For the corollary to hold on that hypothesis
for the sets with $g_=(k)$ points one needs $\ctri<0.9\,\csq$; more generally a
retention $c_0$ in \textup{(P2)} with a strict margin over $\ctri/\csq=0.72401\ldots$
would suffice for these sets, and the claim for $\vartheta=0.805$ needs retention above
$\ctri/(0.805\,\csq)=0.8994\ldots$\,, together with $\theta$ close enough to $1$.

(3) The asymptotic value of $g_\le(k)$ and of $g_=(k)$ is determined on
Hypothesis~\ref{qr:hyp:G} (Corollary~\ref{qr:cor:sharpconstant}); on
Hypothesis~\ref{qr:hyp:P}, Remark~\ref{qr:rem:lower} gives
$g_\le(k)\le(1/(0.9\,\ctri)+o(1))\,k\sqrt{\log k}$, so $g_\le(k)/(k\sqrt{\log k})$ and
$g_=(k)/(k\sqrt{\log k})$ lie between $1.419$ and $1.578$ for large $k$.
\end{remark}

\subsection{What the theorems do not say}\label{qr:sub:gap}

Theorems~\ref{qr:thm:headline} and~\ref{qr:thm:goelmain} concern all sets with
$D(P)\le c\,n/\sqrt{\log 2n}$ for a constant $c$ below a threshold. This is a wide class:
it contains the extremal sets for large $k$, and it also contains every subset of
proportion $0.73$ of a large disc of the triangular lattice. The theorems put every such
set in the triangular lattice. They should not be read as a description of extremal
sets.
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \emph{No finite $k$, and no explicit threshold.} The results give no explicit
value of $n_0$ or $k_0$, and no conclusion for every $k\ge7$. The thresholds are not
effective, for several independent
reasons: the dense-subset theorem of Section~\ref{nc:sec:dense} is proved through a limit object;
the thresholds of Hypothesis~\ref{qr:hyp:G} are not specified; and in \cite{Price} the
first box is obtained by a compactness argument, and the thresholds that are explicit
there are beyond $\exp\exp(10^{42})$. The theorems say nothing about any particular $k$.
For small $k$ the extremal sets are known, and for $k=2,3,4,6$ some of them are not in
any lattice.
\item \emph{No exact extremal sets.} Even for large $k$ the results do not determine
$g_=(k)$ or $g_\le(k)$ beyond the asymptotic of Corollary~\ref{qr:cor:sharpconstant},
do not classify the extremal sets inside the triangular lattice, and do not say that
they resemble discs. They reduce the determination of $g_=(k)$ and $g_\le(k)$ to a
problem inside one lattice, which is open.
\item \emph{No equality $g_=(k)=g_\le(k)$.} The two rigidity statements of
Corollary~\ref{qr:cor:exactk}, for exactly $k$ and for at most $k$ distances, do not by
themselves prove that $g_=(k)=g_\le(k)$ for large $k$, nor that either function is
strictly increasing. Lemma~\ref{qr:lem:exactk} compares the two functions only to first
order.
\item \emph{The threshold constant itself.} Square discs show that rigidity fails for
every $c>\csq$. The case $c=\csq$ is not decided by the leading asymptotic.
\item \emph{No bounded structure for all points.} In Theorem~\ref{qr:thm:headline} the
points outside $S$ may have denominators up to $Cn^2$ relative to the lattice of $S$,
and in Theorem~\ref{qr:thm:goelmain} nothing is said about the position of the
exceptional $\varepsilon n$ points beyond $\varphi(P)\subset\Q(\omega)$.
\item \emph{Nothing unconditional about planar sets.} Without
Hypothesis~\ref{qr:hyp:G} or Hypothesis~\ref{qr:hyp:P} the results of this paper concern
sets that are already known to lie in a box of a number field. What is unconditional is
this: if a positive proportion $\lambda n$ of an $n$-point set $P$ lies in a box of
bounded parameter of a field $K$, then
$D(P)\ge(\lambda\kappa_K-o(1))\,n/\sqrt{\log n}$ (Lemma~\ref{qr:lem:boxMS} and
Theorem~\ref{qr:thm:MSall}).
\end{itemize}
\section{Earlier work and open problems}\label{qr:sec:lit}

\subsection{Earlier work}

Earlier work on the counts of norms that this paper uses, among them Odoni's theorems
\cite{odoni3} and the theorems of Bernays, Moree and Osburn, is discussed in
\cite{norms}, and earlier work on lattice points on circles in \cite{circles}. Here we
discuss what concerns distances.

\paragraph{The two manuscripts.} The lower bound $D(P)\ge c\,n/\sqrt{\log n}$, the
passage from few distances to number fields, and the boxes are due to Price
\cite{Price}. The structure theorem for sets with $D(P)\le C\,n/\sqrt{\log n}$ (a field
from a finite list, all but $\varepsilon n$ points in a bounded box of its integers,
every point in the field, rich lines, line covers, and the converse for boxes) is due to
Goel \cite{Goel}. Our Theorem~\ref{qr:thm:B2} is a weaker statement of the same kind,
obtained from three assertions read from \cite{Price}; it is superseded by Goel's
Theorem~6.1, and we claim nothing for it. Our
field robustness theorem (Theorem~\ref{qr:thm:robust}) gives another proof of the
statement of Goel's Theorem~5.2 that all points lie in the field, once most of them do.
Neither manuscript contains sharp constants, a comparison of fields, or a statement
about the triangular lattice; Goel's Example~7.5 points out that windows of
$\Z[\zeta_5]$ are near-optimal, and our results add that their constant is $1.8085$
against $\ctri=0.70449\ldots$\,.

\paragraph{Published, and not claimed here.}
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \emph{The constants $\ctri$ and $\csq$, and the conjecture that $\ctri$ is
optimal.} Balaji, Edwards, Loftin, Mcharo, Phillips, Rice and Tsegaye \cite{balaji}
compute the number of distances of discs of the triangular and the square lattice and
conjecture (their Conjecture~4.1) that the minimum number of distances of $n$ points in
the plane is $(\ctri+o(1))\,n/\sqrt{\log n}$. Our
Corollary~\ref{qr:cor:sharpconstant}(b) is their conjecture, conditionally on
\cite{Goel}.
\item \emph{The constant $c_K$ for imaginary quadratic fields, and the optimality of the
hexagonal lattice among lattices.} Bernays \cite{bernays}; Moree and Osburn
\cite{moree-osburn}, whose ``Erd\H{o}s number'' $E$ of a planar lattice satisfies
$c=(4/\pi)E$, with $E(-3)=0.5533$, $E(-4)=0.7642$, $E(-7)=0.9587$, and whose Theorem~1
says that the hexagonal lattice has the least. So for imaginary quadratic fields and
their orders the formula for $c_K$, the ranking of the fields and the statement that
only the discriminants $-3$ and $-4$ give a constant below $1$ are known.
\item \emph{Rational squared distances and quadratic fields.} The statement that a planar
point set with rational ratios of squared distances lies, up to similarity, in
$\Q\times\sqrt{-m}\,\Q$ (part of Proposition~\ref{qr:prop:quadratic}) is classical in the
theory of integral point sets, where it is attributed to Kemnitz \cite{kemnitz}. We read
it only as quoted in a later paper.
\item \emph{Angular equidistribution on circles.} That the lattice points on almost all
circles are equidistributed in angle goes back to K\'atai and K\"ornyei
\cite{katai-kornyei} and to Erd\H{o}s and Hall \cite{erdos-hall}; Fainsilber, Kurlberg
and Wennberg \cite{fkw} bound the mean of angular exponential sums by a method similar
to the minor arc estimates of \cite{circles}.
\end{itemize}

\paragraph{Nearest results that we found.}
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item Croot, Mao, Pohoata, Sheffer and Yip \cite{croot} bound the size of sets
$A\subset[N]^2$ on whose difference set a positive definite form, or a norm form, takes
no value too often, using the residues of $A$ modulo primes and a large sieve. This
concerns multiplicities of distances and has no sharp constant, but it is the nearest
published use of the idea that residues of a set control the norms of its differences.
\item Distance sets and values of forms on difference sets of subsets of positive
density of $\Z^d$: Magyar \cite{magyar} ($d\ge5$), Bj\"orklund and Bulinski
\cite{bjorklund-bulinski} (indefinite forms in at least three variables), Fish
\cite{fish}, Goswami and Liu \cite{goswami-liu} and Skinner \cite{skinner} (the form
$xy$ and forms rationally equivalent to $x_1x_2+Q'$). The form $x^2+y^2$ in two variables
is outside every result found. Palsson and Wang \cite{palsson-wang} work at the level of
exponents. Cilleruelo, Sharir and Sheffer \cite{css} and Sheffer's survey \cite{sheffer}
treat full lattices and upper bounds.
\end{itemize}

\paragraph{Not found.} We are not aware of an earlier lower bound of order
$|S|/\sqrt{\log|S|}$, sharp or not, for the number of distances of every subset of
positive density of a lattice disc (the theorem of Guth and Katz gives $|S|/\log|S|$),
of earlier statements of the constants $\kappa_K$ of fields that are not CM, or of field
robustness for sets with few distances.

\paragraph{On the function $g$.} Erd\H{o}s and Fishburn define their function with
exactly $k$ distances \textup{(}p.~115 of \cite{erdos-fishburn}\textup{)}, so that
Corollary~\ref{qr:cor:introE}(i) addresses their conjecture directly.

\subsection{Open problems}\label{qr:sec:open}

\begin{enumerate}[leftmargin=2.2em,itemsep=3pt]
\item \emph{Remove the dependence on unrefereed work.} Theorems~\ref{qr:thm:introC}
and~\ref{qr:thm:introD} and Corollary~\ref{qr:cor:introE} are as reliable as
\cite{Price} and \cite{Goel}. The first task is the verification of these two
manuscripts by the community. From the present paper they need exactly one statement:
Hypothesis~\ref{qr:hyp:G}, or the three assertions of Hypothesis~\ref{qr:hyp:P}. A
direct proof of a statement of the following kind would make the rigidity theorems
independent of the rest of both manuscripts: every $n$-point set with
$D(P)\le C\,n/\sqrt{\log n}$ has a subset of $(1-\varepsilon)n$ points in a box of
bounded parameter.
\item \emph{Effectivity.} No threshold in this paper is effective. On our side the
obstruction is the compactness argument in the dense-subset theorem of Section~\ref{nc:sec:dense},
which passes to a limit object; an effective form would need a quantitative inverse
theorem for the norm Kneser inequality. On the side of the structure theorems, the
thresholds of \cite{Price} that are explicit are beyond $\exp\exp(10^{42})$. So the
conjecture of Erd\H{o}s and Fishburn for any particular $k\ge7$ is untouched; the known
values end at small $k$.
\item \emph{The exact extremal sets inside the lattice.} For large $k$ the determination
of $g_=(k)$, of $g_\le(k)$ and of the extremal sets is reduced, conditionally, to a
question about subsets of $\Z[\omega]$: which subsets with exactly, or with at most, $k$
distances have the most points?
Corollary~\ref{qr:cor:sharpconstant} gives $g_\le(k)\sim k\sqrt{\log k}/\ctri$, which
discs attain to first order. We do not know whether extremal sets are close to discs in
any sense, whether $g_\le$ is strictly increasing, whether $g_==g_\le$ for large $k$, or
the second term of $g_\le(k)$. Theorem~\ref{qr:thm:introA} bounds the number of distances of dense subsets of a disc
from below and shows that dense subsets cannot beat the disc to first order; a stability
version (a subset with nearly the minimal number of distances is nearly a disc of a
sublattice) is open.
\item \emph{The equality $\vartheta=\ctri/\csq$, and the next levels.} What are the sets
with at most $k$ distances and about $(\ctri/\csq)\,g_\le(k)$ points? Does rigidity hold
at $c=\csq$ in Theorem~\ref{qr:thm:introD}? What is the third smallest
value of $\kappa_K$ (Remark~\ref{qr:rem:spectrum})? Is $c_{\Q(\zeta_{12})}=1.5513\ldots$ the
least constant of a CM field of degree at least $4$?
\item \emph{An unconditional finiteness statement.} Prove without
Hypothesis~\ref{qr:hyp:G} that for every $c$ only finitely many fields have
$\kappa_K<c$ (Remark~\ref{qr:rem:spectrum}). The bounds of the gap theorem \cite[Theorem~7.1]{norms} are uniform lower bounds; we have not examined whether their proofs give bounds
that tend to infinity with the discriminant.
\item \emph{Higher dimensions and other norms.} The method attaches a constant to a
field through the relative norm of a quadratic extension. We have not considered
distances in $\R^3$ or other norm forms.
\end{enumerate}
\section{AI Provenance}\label{qr:sec:produced}\label{qr:sec:provenance}

This section says who produced what, and lets the reader judge how much weight the
paper can bear.

\emph{The solution.} The solution presented in this paper, meaning the statements, the
proofs, the computations and the text, was produced by Claude
Fable~5.2, an AI model of Anthropic. The model is the author of the solution.

\emph{The human contribution.} Alon Amit proposed the problem and the plan: to study
Price's manuscript \cite{Price} as a statement about arithmetic rigidity, and to aim at
the conjectures of Erd\H{o}s and Fishburn. He directed the work, supplied the
manuscripts \cite{Price} and \cite{Goel}, the note \cite{astra} and the referee report
\cite{chatgpt-report}, and takes responsibility for posting the paper. He did not write or
verify the proofs.

\emph{When.} The work was done on 18 and 19 December 2026; the formalization in Lean
followed on 19 to 21 December. On 21 December the paper was divided into three: the
results on norms went to \cite{norms}, the estimate for lattice points on circles to
\cite{circles}, and the present paper keeps the dense-subset theorem and the rigidity
theorems. The division was carried out by Claude Opus~5.5, which rearranged and
re-edited the text; it changed no statement.

\emph{Checks.} The checks were made by further sessions of the same model, which had
not written the proof in question and derived the statements again independently, and
by numerical tests. These readings found and repaired mistakes.
The proofs of Theorem~D, of Theorem~\ref{qr:thm:spectrum}, of
Corollary~\ref{qr:cor:sharpconstant} and of the part of Corollary~E that assumes Goel's
theorem were re-derived line by line by a second session, which also compared
Hypothesis~\ref{qr:hyp:G} with the text of Theorems~4.10 and~6.1 of \cite{Goel} and
recomputed the constants $\ctri$, $\csq$ and their ratio; no error was found.
Independent sessions of one model can
share the same blind spots, so this checking is weaker than a reading by a
mathematician. \emph{No human has verified the proofs.}

\emph{Contributions of ChatGPT \textup{(}OpenAI\textup{)}.} A referee report on earlier
drafts, dated 19 December 2026 \cite{chatgpt-report}. It recommended a major revision and
found no obstruction to the main conditional theorems. Its corrections are incorporated;
in the present paper these are the following.
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item Thresholds are stated with the constants $\ctri$ and $\csq$ themselves, and not
with rounded decimals \textup{(}an earlier draft used $0.97304$, which is slightly
larger than $\csq$\textup{)}; the enclosures \eqref{qr:eq:enclosures} are certified by
the integer computation that the report proposed.
\item The dependence on \cite{Price} is one self-contained statement,
Hypothesis~\ref{qr:hyp:P}, and Remark~\ref{qr:rem:readings} says that the stated
assertions of \cite{Price} do not imply it and where its constants come from, including
the passage from retained pairs to points.
\item The order of the choices in the proofs of Theorems~\ref{qr:thm:B2},
\ref{qr:thm:main} and~\ref{qr:thm:headline} is explicit: constants, then $T_*$ and the
finite list of fields, then $n$. The second paragraph of Theorem~\ref{qr:thm:headline}
is stated for every $c'<0.9$.
\item The lower bound for dense subsets is proved for all signatures at once
\textup{(}Theorem~\ref{nc:thm:main}\textup{)}, from the count of norms by type of
\cite{norms}.
\item The functions $g_=$ and $g_\le$ are distinguished from the start; the theorem of
Guth and Katz is no longer used in Section~\ref{qr:sub:EF}; and
Section~\ref{qr:sub:gap} says that the results do not prove $g_==g_\le$, give no
explicit threshold and do not classify the extremal sets inside the lattice.
\end{itemize}
The report also proposed a retuning of the first box in \cite{Price}
\textup{(}Remark~\ref{qr:rem:readings}\textup{)}, which is its author's and is not used
here. The report did not verify the proof in \cite{Price}.

\emph{Formalization in Lean.} The model formalized the paper and its two companions in
Lean~4 with Mathlib; the files are in the folder \gdir{arithmetic-rigidity/lean/}{lean} of the repository named
below, whose \gfile{arithmetic-rigidity/lean/README.md}{README} lists exactly what is checked and what is assumed. In
summary: \textup{(a)} the lower bound of Theorem~\ref{qr:thm:introA} and the gap of
Theorem~\ref{qr:thm:introB} are machine-checked as deductions from classical theorems
alone, with no step of the paper left as a hypothesis; the classical theorems enter as
hypotheses, and each was compared with a printed source (the file
\gfile{arithmetic-rigidity/lean/LITERATURE-CHECK.md}{lean/LITERATURE-CHECK.md}). \textup{(b)} The deductions of the rigidity
statements of Theorems C and D and of the main statement and \textup{(i)} of
Corollary~E from Hypotheses~\ref{qr:hyp:P} and~\ref{qr:hyp:G} are machine-checked.
The sharpness statements, the asymptotics for the minimum number of distances, and the
form of Corollary~E on Hypothesis~\ref{qr:hyp:P} are not formalized. The formalization
found no false theorem, proposition or lemma; it found some slips in quotations and in
proofs, which were corrected and none of which changed a statement. The Lean files
follow the numbering of the earlier, undivided version of the paper.

\emph{Computations.} The constants $\ctri$ and $\csq$ can be certified with the
ancillary file \gfile{arithmetic-rigidity/v3/anc/constants.py}{anc/constants.py} and from the programs and data at
\begin{center}
\url{https://github.com/alonamit1729/planar-distance-sets/tree/main/arithmetic-rigidity}
\end{center}
No proof in this paper depends on a computation other than these enclosures.

\emph{Conditional results.} Theorems~\ref{qr:thm:introC} and~\ref{qr:thm:introD} and
Corollary~\ref{qr:cor:introE} rest on the manuscripts \cite{Price} and \cite{Goel},
which were posted on 18 December 2026 and are not refereed. Sessions of the model read
\cite{Price} in full and recorded gaps that they could not close; this is not a
verification, and the referee report \cite{chatgpt-report} did not verify \cite{Price}
either. Of \cite{Goel}
we use one statement, quoted as Hypothesis~\ref{qr:hyp:G}; we
read its statements and not its proofs. The constants in
Hypothesis~\ref{qr:hyp:P} are our readings of proofs in \cite{Price}
(Remark~\ref{qr:rem:readings}) and are not statements of its author.

\emph{What we ask of the reader.} The unconditional results
(Theorems~\ref{qr:thm:introA} and~\ref{qr:thm:introB}) should be treated as announced
and unverified until a human reader has checked Section~\ref{nc:sec:dense} and the
companion papers \cite{norms} and \cite{circles}. The deductions in Section~\ref{qr:sec:main} are short
and can be checked in an hour, given the unconditional results and the hypotheses.
Corrections are welcome at the repository above.


\begin{thebibliography}{99}
% Generated by tools/make_bib.py; do not edit.
\bibitem{amit-g7} A.~Amit and Claude (Anthropic), \emph{The largest planar seven-distance
sets}, Hexagon 2610.00534v3, 6 December 2026, \url{https://hexagonmath.org/2610.00534v3}.
\bibitem{astra} ChatGPT-Astra, \emph{Products of local norm maps: two-set inequalities and
the equality cases with split primes}, research note produced by ChatGPT (OpenAI),
19 December 2026. Unrefereed.
\bibitem{balaji} V.~Balaji, O.~Edwards, A.~M.~Loftin, S.~Mcharo, L.~Phillips, A.~Rice and
B.~Tsegaye, \emph{Lattice configurations determining few distances}, arXiv:1911.11688v3,
2023.
\bibitem{bao-yu} L.-R.~Bao and W.-H.~Yu, \emph{Constructions of large $m$-distance sets on
triangular lattice}, arXiv:2509.00880v1, 2025. Unrefereed.
\bibitem{bernays} P.~Bernays, \emph{\"Uber die Darstellung von positiven, ganzen Zahlen
durch die primitiven, bin\"aren quadratischen Formen einer nicht-quadratischen
Diskriminante}, Dissertation, G\"ottingen, 1912.
\bibitem{bjorklund-bulinski} M.~Bj\"orklund and K.~Bulinski, \emph{Twisted patterns in
large subsets of $\Z^N$}, Comment. Math. Helv. 92 (2017), 621--640.
\bibitem{chatgpt-report} ChatGPT (OpenAI), \emph{Referee report on ``Toward quadratic arithmetic
rigidity of extremal planar distance sets'' and three manuscripts on dense subsets},
19 December 2026, 10 pages. Unpublished; a copy is in the repository named in
Section~\ref{qr:sec:provenance}, folder \texttt{sources}.
\bibitem{circles} A.~Amit, \emph{Lattice points on almost all circles against additive
characters}, Hexagon 2612.05389v1, 21 December 2026, \url{https://hexagonmath.org/2612.05389v1}.
\bibitem{croot} E.~Croot, J.~Mao, C.~Pohoata, A.~Sheffer and C.~H.~Yip, \emph{A
combinatorial large sieve for Sidon sets, distances, and norm forms}, arXiv:2606.17487,
2026.
\bibitem{css} J.~Cilleruelo, M.~Sharir and A.~Sheffer, \emph{On lattices, distinct
distances, and the Elekes--Sharir framework}, arXiv:1306.0242.
\bibitem{erdos-fishburn} P.~Erd\H{o}s and P.~Fishburn, \emph{Maximum planar sets that
determine $k$ distances}, Discrete Math. 160 (1996), 115--125.
\bibitem{erdos-hall} P.~Erd\H{o}s and R.~R.~Hall, \emph{On the angular distribution of
Gaussian integers with fixed norm}, Discrete Math. 200 (1999), 87--94.
\bibitem{erdos46} P.~Erd\H{o}s, \emph{On sets of distances of $n$ points}, Amer. Math.
Monthly 53 (1946), 248--250.
\bibitem{fish} A.~Fish, \emph{On product of difference sets for sets of positive
density}, Proc. Amer. Math. Soc. 146 (2018), 3449--3453.
\bibitem{fkw} L.~Fainsilber, P.~Kurlberg and B.~Wennberg, \emph{Lattice points on circles
and discrete velocity models for the Boltzmann equation}, SIAM J. Math. Anal. 37 (2006),
1903--1922. arXiv:math/0405171.
\bibitem{Goel} D.~Goel, \emph{Planar sets with few distinct distances have number-field
structure, rich lines and sharp line covers}, Hexagon 2612.04101v1, December 2026,
\url{https://hexagonmath.org/2612.04101v1}. Unrefereed.
\bibitem{goswami-liu} S.~Goswami and C.~Liu, \emph{A uniform product-difference theorem
for dense subsets of $\Z^2$}, arXiv:2609.06782, 2026.
\bibitem{guth-katz} L.~Guth and N.~H.~Katz, \emph{On the Erd\H{o}s distinct distances
problem in the plane}, Ann. of Math. (2) 181 (2015), 155--190.
\bibitem{katai-kornyei} I.~K\'atai and I.~K\"ornyei, \emph{On the distribution of lattice
points on circles}, Ann. Univ. Sci. Budapest. E\"otv\"os Sect. Math. 19 (1976), 87--91.
\bibitem{kemnitz} A.~Kemnitz, \emph{Punktmengen mit ganzzahligen Abst\"anden},
Habilitationsschrift, Technische Universit\"at Braunschweig, 1988.
\bibitem{lang-ant} S.~Lang, \emph{Algebraic Number Theory}, 2nd edition, Springer, 1994.
\bibitem{magyar} \'A.~Magyar, \emph{On distance sets of large sets of integer points},
Israel J. Math. 164 (2008), 251--263.
\bibitem{moree-osburn} P.~Moree and R.~Osburn, \emph{Two-dimensional lattices with few
distances}, Enseign. Math. (2) 52 (2006), 361--380. arXiv:math/0604163.
\bibitem{neukirch} J.~Neukirch, \emph{Algebraic Number Theory}, Springer, 1999.
\bibitem{norms} A.~Amit, \emph{Norms in number fields}, Hexagon 2612.05376v1, 21 December
2026, \url{https://hexagonmath.org/2612.05376v1}.
\bibitem{odoni3} R.~W.~K.~Odoni, \emph{Representations of algebraic integers by binary
quadratic forms and norm forms from full modules of extension fields}, J. Number Theory
10 (1978), 324--333.
\bibitem{palsson-wang} E.~A.~Palsson and J.-A.~Wang, \emph{On densities in the
Erd\H{o}s--Falconer distance problems over the integers}, arXiv:2610.10665v2.
Unrefereed.
\bibitem{Price} L.~Price (GPT-6.3 Astra), \emph{A proof of the planar Erd\H{o}s distinct
distances conjecture}, Hexagon 2612.03581v1, 18 December 2026,
\url{https://hexagonmath.org/2612.03581v1}. Unrefereed.
\bibitem{rosser-schoenfeld} J.~B.~Rosser and L.~Schoenfeld, \emph{Approximate formulas
for some functions of prime numbers}, Illinois J. Math. 6 (1962), 64--94.
\bibitem{sheffer} A.~Sheffer, \emph{Distinct distances: open problems and current
bounds}, arXiv:1406.1949v3.
\bibitem{shinohara} M.~Shinohara, \emph{Uniqueness of maximum planar five-distance
sets}, Discrete Math. 308 (2008), 3048--3055.
\bibitem{skinner} S.~Skinner, \emph{On polynomial images of difference sets of large
subsets of $\Z^d$}, arXiv:2612.23845, 2026.
\bibitem{wei} X.~Wei, \emph{A proof of Erd\H{o}s--Fishburn's conjecture for $g(6)=13$},
Electron. J. Combin. 19(4) (2012), P38.
\end{thebibliography}
\end{document}